\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[letterpaper,left=0.94in,right=0.94in,top=0.96in,bottom=0.90in,headheight=15pt,headsep=14pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx,array,microtype,fancyhdr,graphicx,xcolor}
\usepackage[unicode,bookmarksopen,bookmarksopenlevel=0]{hyperref}
\definecolor{ink}{HTML}{152F40}
\definecolor{teal}{HTML}{006D64}
\definecolor{rust}{HTML}{A34424}
\definecolor{blue}{HTML}{335486}
\definecolor{grey}{HTML}{48606B}
\definecolor{pale}{HTML}{EAF4F0}
\definecolor{rulegray}{HTML}{A8BAC0}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={Mechanical refocusing and the forces a ring can hide},
pdfauthor={Michael Reale},pdflang={en},
pdfkeywords={inverse problems, spring networks, mechanical refocusing, kinetic budgets, Lean},
pdfsubject={Inverse mechanics of smoothed spring networks from kinetic budgets and endpoints without time labels}}
\renewcommand{\arraystretch}{1.17}
\newcommand{\leaf}[3]{\clearpage\phantomsection\pdfbookmark[1]{#3}{#1}\label{#1}%
  {\sffamily\small\bfseries\color{teal}#2\par}\vspace{4pt}%
  {\fontsize{17.28}{21.5}\selectfont\bfseries\color{ink}#3\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\smallskip{\large\bfseries\color{ink}#1\par}\nobreak}
\newcommand{\captionline}[2]{\par{\small\color{grey}\textbf{\color{teal}#1}\enspace #2\par}}
\newcommand{\claim}[1]{\par\smallskip\noindent\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\vspace{3pt}\leftskip=7pt\rightskip=7pt\color{ink}#1\par\vspace{3pt}}}\par}
\newcommand{\result}[2]{\par\textbf{\color{teal}#1}\enspace\textbf{#2.}\enspace}
\newcommand{\pf}{\textit{Proof.}\enspace}
\newcommand{\rr}{\mathbb R}
\newcommand{\nat}{\mathbb N}
\newcommand{\zz}{\mathbb Z}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\obs}{\mathcal O}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\go}[2]{\hyperref[#1]{#2}\nobreak\hfill\pageref{#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\front}{\pdfbookmark[0]{Mechanical refocusing and the forces a ring can hide}{article}%
\pdfbookmark[1]{Abstract}{abstract}%
\begin{flushleft}\vspace*{-10pt}
{\sffamily\bfseries\small\color{teal} RESEARCH PREPRINT \quad / \quad 22 DECEMBER 2026}\par\vspace{6pt}
{\fontsize{24.88}{30}\selectfont\bfseries Mechanical refocusing and the\\forces a ring can hide\par}\vspace{4pt}
{\large\color{grey} Recovering bond laws from endpoints and budgets without time labels}\par\vspace{6pt}
{\large Michael Reale, Ph.D.}\quad\href{https://www.graviterra.org/}{Graviterra}\hfill
{\small\href{https://orcid.org/0009-0003-7377-4541}{ORCID 0009-0003-7377-4541}}
\end{flushleft}}
\begin{document}
\color{ink}
\front
\sub{Abstract}
A report records that some launch from \(x\) reaches \(y\) within an initial kinetic budget. We keep the closed set of all such reports, with sites labelled and paths, velocities and time labels discarded. How many derivatives of the final position decide equality of these data?

For smoothed central springs with a symmetric linear background, the sharp order is \(\boldsymbol{4r+3}\) if each reference pair has at most \(r\ge1\) active smoothing scales. The rival may have any finite number. We use a common schedule containing a nonzero time and at most three velocity inputs per derivative at the resting origin. Four-site rings inequivalent under every relabelling attain the bound even against full phase measurements. Only one sampled time needs higher derivatives. First differentials at finitely many other times suffice. Lean proofs cover these assertions and sharpness for every \(r\).

The order depends on how the weights change across scales. If a monic polynomial of degree \(n\ge1\) with real roots follows the signs of the weight changes on each pair, the sharp order is \(2n+3\). With \(r\) scales allowed on both sides, generic effective stiffnesses on any connected simple graph need only \(4r+1\) and one velocity input. This lower order is possible even at complete internal refocusing. At fixed linearization a rank test gives quantitative stability in transport distance.

The possible force differences span exactly the returning modes that leave every nonlinear displacement fixed. For a common schedule the entire survey is determined by accumulated directional costs on routes from zero and zero-budget destinations at a basis of the invisible space. One active bond also identifies the closed set of absolute durations when that set is compact with empty interior. These conclusions concern exact deterministic data.

\begin{center}
\includegraphics{front.pdf}
\end{center}
\vspace{-9pt}
\captionline{Figure 1.}{One positive-rest edge, shown in teal, has different consequences on different graphs. The outer examples admit distinct dynamics with identical phase maps at time \(\pi\). At right only the four colored edges away from the active bond change. Crossings are unconnected.}

{\footnotesize\color{grey}\sffamily INVERSE PROBLEMS \quad / \quad HAMILTONIAN DYNAMICS \quad / \quad SPRING NETWORKS \quad / \quad LEAN 4\par}
\leaf{question}{01 \quad / \quad THE INVERSE QUESTION}{What can a snapshot fail to distinguish?}

A unit oscillator has position \(x\cos t+p\sin t\) after time \(t\). At \(t=\pi\) every launch from \(x\) ends at \(-x\), regardless of its velocity. Replacing its frequency by any positive odd integer leaves the entire sampled phase map unchanged. The stiffness can change by an arbitrarily large factor.

Now replace the oscillator by a closed chain of springs. One might blame any failure to identify bond laws on a mode of the chain that returns in this way. That inference fails twice. A linearized return can disappear in the nonlinear motion. Even an exact nonlinear return can admit a different conservative force while excluding \emph{every} competing assignment of springs on the prescribed ring.

\claim{\textbf{The question is which directions can carry a change of force.}
The answer requires both a dynamical test, which identifies the allowed directions, and a mechanical test, which asks whether the proposed bonds can produce such a change.}

\sub{The observation}
Let \(X\) be a finite-dimensional real inner product space. A launch \(z=(x,p)\) solves
\[
   \dot q=v,\qquad \dot v=F(q)=-\nabla U(q),\qquad(q(0),v(0))=(x,p).
\]
Write \(\Phi^F_t=(Q^F_t,V^F_t)\) for the phase map when the flow is complete and unique. Put \(K(p)=\norm p^2/2\). Given any set \(L\subseteq\rr\) of sampling times, define
\begin{equation}
 \obs_L(F)=\overline{\{(x,y,b)\mid
    \exists\,p,\ t\in L,\quad Q^F_t(x,p)=y,\quad K(p)<b\}} .
 \label{eq:survey}
\end{equation}
The closure is joint in the two positions and the budget. For a rival without a unique complete flow, the set inside the closure uses all its classical solutions defined on the entire real line. We write \(G=-\nabla V\) for the rival force and use \(M\) for its schedule. All position coordinates and their labels are retained. No velocities, time labels, probabilities or trajectory segments occur in \eqref{eq:survey}.

The experiment is an ideal family of threshold questions. It includes arbitrarily large launch speeds unless we explicitly restrict the data. A single budget at one start is a smaller object. A germ at \((x_*,x_*,0)\) means agreement of membership on some open neighborhood in \(X\times X\times\rr\). Both endpoints and the budget vary there.

Time reversal at launch replaces \(t\) by \(-t\) without affecting \eqref{eq:survey}. Except where stated, \(L\) contains a nonzero time. Sampling only at zero tests no force.

\leaf{model}{01 \quad / \quad MODEL AND CONVENTIONS}{A rest parameter and a bond length}

For sites \(i\) of masses \(m_i>0\) with physical positions \(r_i\in Y\), write \(x_i=\sqrt{m_i}\,r_i\). The squared norm in \(X=Y^{\mathcal V}\) is the sum of the squared site norms. Thus \(K(\dot x)\) is the physical kinetic energy. An oriented pair \(e=(i,j)\) has displacement
\[
       J_e x=x_i/\sqrt{m_i}-x_j/\sqrt{m_j}=r_i-r_j .
\]
Most of the analysis permits any finite collection of linear maps \(J_e:X\to Y\). The pair and cycle results state where the incidence assumption enters.

For stiffness \(k_e>0\), rest parameter \(\ell_e\ge0\) and smoothing scale \(a_e>0\), take
\begin{equation}
 U_e(z)=\frac{k_e}{2}\left(\sqrt{a_e^2+\norm z^2}-\ell_e\right)^2,
 \qquad f_e(z)=-k_e z+\frac{k_e\ell_e}{\sqrt{a_e^2+\norm z^2}}z .
 \label{eq:spring}
\end{equation}
The preferred separation of this single spring is \(\sqrt{\max(0,\ell_e^2-a_e^2)}\). The parameter \(\ell_e\) refers to the effective length inside the square. A positive value activates a nonlinear term, even when the preferred separation remains zero. We call the edges with \(\ell_e>0\) \emph{active} and put \(b_e=k_e\ell_e\). The scalar law occurs in the geometry of an inclined spring pair \cite{cao}. Setting \(\ell_e=0\) gives a harmonic force independent of \(a_e\).

\sub{Two symmetric operators}
Collect all harmonic forces, including zero-rest edges, in a self-adjoint linear map \(H\). Unless we specify the complete spring graph, \(H\) is arbitrary. With sums over active edges define
\begin{align}
 T&=-\sum_e k_e J_e^*J_e, & A&=H+T,\nonumber\\
 F(x)&=Ax+R(x), & R(x)&=\sum_e\frac{b_e J_e^*J_e x}{\sqrt{a_e^2+\norm{J_e x}^2}} .
 \label{eq:split}
\end{align}
\(A\) controls high-speed motion since \(R\) is bounded. Small launches about zero see a different operator
\begin{equation}
   P=DF(0)=A+\sum_e(b_e/a_e)J_e^*J_e .
   \label{eq:near}
\end{equation}
On \(\ker T=\bigcap_e\ker J_e\), the operators \(P,A,H\) coincide. Moreover \(R(x+d)=R(x)\) and \(R(x)\perp d\) for \(d\in\ker T\). This equality of three descriptions on one subspace will connect large launches and tiny ones.

The potential is \(-\ip{x}{Hx}/2+\sum_e U_e(J_ex)\) up to an additive constant. The force is analytic on all of \(X\) and grows at most linearly. Solutions exist uniquely for all positive and negative times. Neither confinement nor a thermal equilibrium measure is required.

\leaf{map}{01 \quad / \quad MAIN RESULTS}{The information retained by the experiment}

A unit vector \(d\) is a \emph{resonant mode invisible to the active bonds} if for some \(\omega>0\)
\begin{equation}
  Ad=-\omega^2d,\qquad J_ed=0\quad(e\text{ active}),\qquad
            \sin(\omega t)=0\quad(t\in L).
  \label{eq:dark}
\end{equation}
Write \(W\) for the span of these modes and \(W_-\) for the span of those that reverse sign at least once, so \(\cos(\omega t)=-1\) at some sampled time. Either space may be zero. Denote orthogonal projection onto \(W\) by \(\Pi_W\). Each of the following assertions has a different data requirement.

\result{A}{Which force values can change}
For the reference \eqref{eq:split}, collect the vectors \(F(x)-G(x)\) over all points \(x\) and all differentiable rival potentials and schedules reproducing the survey. The resulting \emph{set} is \(W\). One rival on the original schedule already attains this whole set as \(x\) varies.

\result{B}{What the pooled times determine}
On a common schedule, equality of reports against a complete \(C^1\) conservative rival is equivalent to equality of \(\Phi_t\) for every \(t\) in the closed additive subgroup generated by \(L\). For two models \eqref{eq:split} a complete invariant is
\[
                     \boxed{\big(W,\ W_-,\ (I-\Pi_W)F\big).}
\]
The third entry is a function on \(X\). At a common equilibrium a germ suffices for complete analytic fields. With an active \(J_e\ne0\), even an unknown finite set of absolute durations is determined.

\result{C}{How much of the observation is needed}
One start and any positive budget determine \(W\) from the scalar projections of the set of destinations. An existential certificate uses at most \(2\dim X\) actual destinations. This identifies the ambiguity space alone.

\result{D}{Which bonds can change}
In a simple spring dictionary D1 recovers active \(a_e,b_e\). On a prescribed labelled cycle of at least four sites without background forces, one active edge identifies all centered laws, even against general conservative edge assemblies using different schedules.

\result{E}{How far a Taylor expansion must go}
With at most \(r\ge1\) distinct active scales per reference pair, the sharp order is \(4r+3\) on a shared schedule. Only final positions are needed, with at most three velocity inputs. With both sides capped, a graph rank test lowers the order to \(4r+1\) and one velocity input.

\result{F}{What repeated launches can reach}
For a single duration \(h>0\), the force is unique against unrestricted conservative rivals exactly when new velocities chosen after each leg can take any start to every target in finitely many legs.
\medskip

{\small\sffamily\color{grey}
\begin{tabularx}{\linewidth}{@{}X@{\hspace{22pt}}X@{}}
\go{cost}{A \quad Reversal and hidden forces}&\go{pairs}{D \quad Pair and cycle recovery}\\
\go{phase}{B \quad Labels and stationary germs}&\go{third}{E \quad The sharp seventh order}\\
\go{read}{C \quad A single destination set}&\go{refresh}{F \quad Repeated launches}\\
\go{mixtures}{E2 \quad Arbitrarily many rival scales}&\go{clock}{B5 \quad Unknown durations}\\
\go{crossings}{E4 \quad Changes of sign}&\go{modalgraph}{E5a \quad A rank test on any graph}\\
\go{transport}{E6 \quad Errors in scale weights}&\go{isofrequency}{Equal frequencies, different orders}\\
\go{forest}{D8 \quad Recovery by cuts}&\go{compression}{G \quad Two sets determine the survey}\\
\go{precedent}{Precedent and priority}&\go{ledger}{Verification guide}\\
\go{sources}{References}&\go{supplement}{Supplementary proofs}\\
\end{tabularx}}\par
\leaf{cost}{02 \quad / \quad IDENTIFICATION FROM REVERSAL}{The potential difference on a reported pair}

For any ordered pair with a nonempty budget section, let \(c_F(x,y)\) be the infimum of its reported budgets in \(\obs_L(F)\). Nonnegativity gives a finite lower bound. Infima here include limits of nearby endpoints. Restricting the raw trials to exactly \(x,y\) before taking a limit would define a different problem.

\result{Lemma 1}{Reversal}
Every reported pair has its reverse, and
\begin{equation}
   c_F(x,y)-c_F(y,x)=U(y)-U(x).
   \label{eq:cost}
\end{equation}
\pf An actual trip of duration \(t\) has initial and final kinetic energies \(k,k'\) with \(k'=k+U(x)-U(y)\). The trip \(s\mapsto q(t-s)\) has the same duration and starts at \(y\). The map
\[
     (x,y,b)\longmapsto (y,x,b+U(x)-U(y))
\]
is a continuous involution of the ambient space. It takes feasible triples to feasible triples, preserving the strict budget margin. It therefore takes the joint closure onto itself. Taking section infima proves \eqref{eq:cost}. \hfill\(\square\)

If \(\obs_L(F)=\obs_M(G)\), apply the lemma twice. For \(D=F-G\) and \(\psi=U-V\), we have \(D=-\nabla\psi\) and
\begin{equation}
        \psi(Q^F_t(x,p))=\psi(x)\qquad(t\in\overline L).
        \label{eq:potential}
\end{equation}
The limit in time uses the reference flow only. In particular, observing a high-budget trip constrains the potential even if the same destination can be reached with a lower budget.

\result{Lemma 2}{A line of launches}
For every \(t\in\overline L\), if \(\Phi^F_t(x,p)=(y,v)\) then, for every real \(s\),
\begin{equation}
      \Phi^F_t(x,p+sD(x))=(y,v+sD(y)).
      \label{eq:shear}
\end{equation}
\pf The reference time map is symplectic. Indeed the linearized position fields \(\xi,\eta\) satisfy \(\xi''=DF(q)\xi\) and likewise for \(\eta\). Symmetry of \(DF\) makes \(\ip{\xi}{\eta'}-\ip{\xi'}{\eta}\) constant. Differentiate \eqref{eq:potential} on phase space and use this pairing. It gives
\[
     D\Phi^F_t(x,p)[0,D(x)]=(0,D(y)).
\]
Here \(D\Phi\) denotes the differential. On the line \(p+sD(x)\) the position derivative is zero everywhere. The arrival position is constant, so the velocity derivative is constant as well. Integration gives \eqref{eq:shear} without differentiating the rival force. \hfill\(\square\)

The invariant \eqref{eq:potential} constrains how a rival can reverse the data. On its own it does not assert that the rival generates those data.

\leaf{probe}{02 \quad / \quad THE RESONANT OBSTRUCTION}{What opposite launches reveal}

Fix \(h>0\). Let \(S(t)\) solve \(S''=AS,\ S(0)=0,\ S'(0)=I\) and put \(C(t)=S'(t)\). These operators are symmetric by diagonalization of \(A\). Given an impulse \(d\), put \(w=S(\cdot)d\). For \(q_s(t)=Q^F_t(x,p+sd)\), variation of constants gives
\[
 q_s(t)=s w(t)+C(t)x+S(t)p+\int_0^t S(t-u)R(q_s(u))\dd u .
\]
Boundedness of \(R\) gives \(q_s(t)=s w(t)+O(1)\), uniformly for \(0\le t\le h\) and all \(s\). A constant endpoint on this launch line forces \(w(h)=0\). It is tempting to stop at this necessary condition. The bounded correction still carries information.

\result{Lemma 3}{Opposite launches}
There are constants \(\sigma,K_0\ge0\) depending only on the network such that
\begin{equation}
      \norm{Tz}\le \sigma\ip{z}{R(z)}+K_0 .
      \label{eq:signal}
\end{equation}
If \(w(h)=0\), then for positive \(s\)
\begin{equation}
 \sigma\ip{w'(h)}{q_{-s}(h)-q_s(h)}
   \ \ge\ 2\int_0^h\norm{Tw(t)}\dd t-C_0/s .
 \label{eq:gap}
\end{equation}
The constant \(C_0\) may depend on the launch and \(h\).

\pf Put \(r_e=\norm{J_e z}\). Since \(r^2/\sqrt{r^2+a^2}\ge r-a\), the pairing in \eqref{eq:signal} dominates \(\sum_e b_e(r_e-a_e)\). Also \(\norm{Tz}\le\sum_e k_e\norm{J_e}r_e\). Choose \(\sigma\) with \(\sigma b_e\ge k_e\norm{J_e}\) for each active edge. This proves \eqref{eq:signal}, including the empty sum. Substitute \(q_{\pm s}=\pm sw+O(1)\). Boundedness gives
\[
 \norm{Tw}\le \pm\sigma\ip w{R(q_{\pm s})}+O(1/s).
\]
The derivative of \(\ip w{q_s'}-\ip{w'}{q_s}\) equals \(\ip w{R(q_s)}\). Its integral is \(\ip d x-\ip{w'(h)}{q_s(h)}\). Add the two inequalities and integrate to obtain \eqref{eq:gap}. \hfill\(\square\)

Consequently a constant endpoint forces \(Tw(t)=0\) throughout the interval. Indeed the right-hand side would eventually be strictly positive if the continuous, nonnegative integrand were positive anywhere. This argument tests all intermediate linear displacements using only a terminal reading. For negative \(t\), reverse launch velocity to work at \(h=|t|\).

\leaf{space}{02 \quad / \quad THE EXACT AMBIGUITY SPACE}{Every surviving direction can occur}

\result{Theorem A}{Exact range}
For \eqref{eq:split} and a schedule containing a nonzero lag, let
\[
 \mathcal D_L(F)=\{F(x)-G(x)\mid x\in X,\ G=-\nabla V,\
        V\text{ differentiable},\ \exists M,\ \obs_L(F)=\obs_M(G)\}.
\]
Then \(\mathcal D_L(F)=W\), where \(W\) is defined by \eqref{eq:dark}. A single complete rival attains this range and preserves the individual sampled phase maps.

\pf Let \(W^0\) consist of the \(d\) satisfying \(S(|t|)d=0\) and \(TS(u)d=0\) on \(0\le u\le |t|\), for every \(t\in L\). Lemmas 2 and 3 give \(\mathcal D_L(F)\subseteq W^0\). We identify \(W^0\) by diagonalizing \(A\). At a positive time a zero or positive eigenvalue has nonzero impulse response \(t\) or \(\sinh(\lambda t)/\lambda\), respectively, where the positive eigenvalue is \(\lambda^2\). Only eigenvalues \(-\omega^2\) with \(\sin(\omega t)=0\) at \emph{all} surveyed times can contribute. For these,
\[
    TS(u)d=\sum_{\omega}\frac{\sin(\omega u)}{\omega}\,T d_\omega ,
\]
where \(d_\omega\) is the whole orthogonal component at that frequency. Distinct positive frequencies give linearly independent functions on any interval of positive length. For example the odd derivatives at zero give a Vandermonde system in the squared frequencies. Thus every \(Td_\omega=0\). Conversely \eqref{eq:dark} implies both tests. This proves \(W^0=W\). The Lean proof takes an equivalent route by proving \(A\)-invariance of \(W^0\) before diagonalizing on it.

Because \(W\subseteq\ker T\), the full nonlinear motion separates into the motion on \(W^\perp\) and independent oscillators on \(W\). Write \(\Pi_\omega\) for the projections onto the surviving frequency spaces inside \(W\). Define
\[
        G(x)=F(x)-8\sum_\omega\omega^2\Pi_\omega x.
\]
This adds a positive semidefinite quadratic term to the potential. It multiplies each selected frequency by three. At a sampled time the sine still vanishes and the cosine is unchanged. All positions and velocities therefore agree for the same launches at those times. The displayed linear correction has range exactly \(W\). \hfill\(\square\)

\claim{The evaluation point is allowed to vary. The construction need not respect the original graph. In particular it does not give an arbitrary discrepancy at a prescribed geometry.}
\leaf{phase}{03 \quad / \quad THE INFORMATION IN POOLED TIMES}{Recovering the missing time labels}

\result{Theorem B1}{Phase recovery}
Let \(F\) be given by \eqref{eq:split} and let \(G\) be any complete \(C^1\) gradient force. Write \(\Gamma_L\) for the closed additive subgroup generated by \(L\). Then
\begin{equation}
    \obs_L(F)=\obs_L(G)
    \quad\Longleftrightarrow\quad
    \Phi_t^F=\Phi_t^G \ \ \text{for each } t\in\Gamma_L .
    \label{eq:phase}
\end{equation}
This is an equivalence of information within the stated class. No algorithm for reading off a velocity from a single report is implied.

\pf The reverse implication follows from the definition. For necessity assume equality. By Theorem A the projection of \(G\) onto \(W^\perp\) equals the corresponding projection of \(F\). That projection depends only on the coordinates in \(W^\perp\). The two projected flows therefore agree at all times. It remains to compare the motions on \(W\).

Fix a mode \(d,\omega\) of \eqref{eq:dark}. At each \(t\in L\) the reference satisfies
\[
    \ip d{Q_t^F(x,p)}=\cos(\omega t)\ip d x .
\]
Consequently every reported pair satisfies \(\ip d y^2=\ip d x^2\), where the squares apply to the scalars. This closed condition transfers to \(G\). At each individual time the sign on \(\ip d x>0\) is constant by continuity and connectedness, and likewise on \(\ip d x<0\). If either sign is negative then reversing such a trip supplies a negative sign on the other half-space. Thus one sign \(\epsilon_t\) works for every launch. Shifting a trajectory in time shows that integer multiples of \(t\) give powers of \(\epsilon_t\).

If all reference signs are positive, the unsigned condition can be replaced throughout by equality. Otherwise choose \(u\in L\) with \(\omega u=m\pi\) for an odd integer \(m\). Write \(\omega t=n\pi\). Since \(mt=nu\),
\[
               \epsilon_t=\epsilon_t^m=\epsilon_u^n.
\]
A positive \(\epsilon_u\) would make all rival readings positive in sign. Their closure would then exclude the flipped reference pair from \(x=d\) at \(u\). Hence \(\epsilon_u=-1\), giving the correct sign at \emph{every} time.

The position identity holds along time shifts of every trajectory. Differentiate in the shift to obtain the same reading for velocity. An orthonormal basis of resonant modes finishes the comparison on \(W\). Composition, inversion and continuity yield \eqref{eq:phase}. \hfill\(\square\)

When \(\Gamma_L=\rr\), differentiating at time zero identifies the force. A single isolated nonzero lag need not identify it.

\leaf{static}{03 \quad / \quad A STATIC TEST}{Which sampled motions are identical?}

\result{Theorem B2}{Complete invariant}
For two models of the form \eqref{eq:split} with a common schedule \(L\) containing a nonzero time,
\begin{equation}
 \obs_L(F)=\obs_L(G)\quad\Longleftrightarrow\quad
 \begin{cases}
 W_F=W_G=W,\\
 W_{F,-}=W_{G,-},\\
 (I-\Pi_W)F=(I-\Pi_W)G .
 \end{cases}
 \label{eq:triple}
\end{equation}
No commutation of the two linear operators is assumed.

\pf Equal surveys imply equal spaces by Theorem A. Indeed \(\mathcal D_L(F)\) is an intrinsic set in the following sense. Given \(G\) with the same survey, every difference from \(G\) is the difference of two vectors in \(W_F\). Hence \(W_G\subseteq W_F\), and conversely. Equality of the projected fields also follows from Theorem A.

At each \(t\) the map on the resonant position space is a self-adjoint involution, and likewise for velocities. By Theorem B1 the two involutions for that time agree. The span of all their negative eigenspaces over \(t\in L\) is \(W_-\). This proves necessity.

Conversely the projected dynamics agree. If \(W=0\), this finishes the proof. Otherwise \(L\) lies on a half-period grid by \eqref{eq:dark}, so \(\Gamma_L=\tau\zz\) for some \(\tau>0\). Each surviving frequency has \(\omega\tau/\pi\in\zz\). At least one sampled multiple of \(\tau\) is odd, since otherwise \(\tau\) would fail to generate the smallest closed subgroup containing \(L\). At \(t=j\tau\) all modes in \(W_-\) have sign \((-1)^j\). All others have sign \(+1\). Therefore the two systems agree on the whole of \(W\) at the sampled times. \hfill\(\square\)

\sub{Two useful consequences}
In any pair of orthonormal resonant bases, equality on \(W\) is equivalent to matching the sampled cosines on every pair of nonorthogonal basis vectors. Eigenfrequencies can change, and the two bases can rotate. For instance a common nonlinear bond on the third coordinate leaves the first two directions harmonic. Starting from unit frequencies in that plane, retune the direction \((1,0)\) to frequency 3 in one system, and \((3/5,4/5)\) to frequency 5 in the other. At \(\pi\) both give the negative identity in that plane although the two stiffness operators do not commute. Frequency 2 in the second model separates the reports.

Membership of \emph{each} lag in some resonant frequency grid is insufficient. The same frequency must pass the test for \emph{every} lag. The common-schedule hypothesis matters for sufficiency in \eqref{eq:triple}. With free motion, changes in duration change the radius of the attainable ball even though all three entries agree.

\leaf{germ}{03 \quad / \quad LOCAL REPORTS}{A stationary germ and the return test}

Let \(F(x_*)=0\). Write \(\obs_L(F)\sim_*\obs_M(G)\) when the reports agree on an open neighborhood of \((x_*,x_*,0)\). The size of this neighborhood is unspecified.

\result{Theorem B3}{Minimum return condition given the germ}
Let the reference be \eqref{eq:split}, and \(G\) be a complete analytic gradient force. For a common schedule,
\begin{equation}
 \obs_L(F)=\obs_L(G)\quad\Longleftrightarrow\quad
 \begin{cases}
  \obs_L(F)\sim_*\obs_L(G),\\
  Q_t^G(x_*,0)=x_* \quad(t\in L).
 \end{cases}
 \label{eq:germ}
\end{equation}
The return condition is automatic at a common equilibrium. Given the germ, it is also automatic at a single absolute duration, without a common equilibrium.

\sub{First step. A local constraint on the force}
Replace the lags by their absolute values, preserving the reports and \(W\). Fix \(h>0\) in the closure of these durations. Near the stationary launch, both endpoints lie in the germ and both endpoint kinetic energies are strictly below its cap. The reversal calculation still gives \eqref{eq:potential} on an open set of launches. To see why, take a ball \(D\) and cap \(b>0\) so the reports agree on \(D\times D\) for budgets below \(b\). Negative budgets are impossible. The two section infima on a pair and its reverse can be read within this window whenever both lie strictly below \(b\).

Write \(B_h(z)=D_pQ_h^F(z)\) and \(\iota(x,p)=(x,-p)\). The symplectic pairing and time reversal give
\[
                B_h(\iota\Phi_h^F z)=B_h(z)^* .
\]
Indeed \(D\Phi_h^F(\iota\Phi_h^F z)=\iota(D\Phi_h^F(z))^{-1}\iota\). The upper-right block of the inverse of a symplectic matrix is \(-B_h(z)^*\). Differentiate \eqref{eq:potential} vertically at the reversed launch. This gives \(B_h(z)(F(x)-G(x))=0\), for \(z=(x,p)\) near the initial launch. At fixed nearby \(x\) the endpoint is consequently constant on a short segment in that velocity direction. Analyticity of the reference flow extends constancy to the whole line. Lemma 3 gives
\begin{equation}
                 F(x)-G(x)\in W_{\{h\}} \quad\text{for nearby }x.
                 \label{eq:local}
\end{equation}
The reference flow depends analytically on launch data by the analytic ODE theorem, also formalized in the proof package. If \(G\) is analytic, project \eqref{eq:local} onto the orthogonal complement and continue the identity on all of \(X\). Reversing negative launch times and intersecting these constraints gives \(F(x)-G(x)\in W_F\) globally. This step allows different schedules.

\leaf{transfer}{03 \quad / \quad LOCAL REPORTS}{Why the return test is necessary}

\sub{Second step. Transferring endpoint equations}
Suppose a real analytic function \(f(x,y)\) vanishes on all reference endpoint pairs. It vanishes on their reported limits. If the resting launch of \(G\) returns at a sampled time \(t\) of that system, nearby launches produce triples near \((x_*,x_*,0)\). For the budget one can take \(K(p)\) itself by closure from above. The germ therefore implies
\[
                      f(x,Q_t^G(x,p))=0
\]
on an open set of phase points. This analytic identity extends to every launch at that time. No uniform neighborhood in \(t\) is required.

Apply the transfer to the linear and squared readings used in Theorem B1. The reference resting launch returns at each time, so the transfer also works in the reverse direction. The same sign proof now applies. Together with \eqref{eq:local} and uniqueness on \(W^\perp\), this gives all sampled phase maps. Conversely global equality gives each resting return by Theorem B1. This proves \eqref{eq:germ}.

For one lag \(h\), the zero-budget section of a continuous complete flow consists exactly of \((x,Q_h(x,0),0)\). Indeed a sequence with budgets tending to zero must have initial velocities tending to zero. Conversely launch at rest and take budgets decreasing to zero. The argument also covers a pair of opposite times by velocity reversal. \hfill\(\square\)

\result{Example 1}{Two durations suffice for failure}
On the line use \(F(x)=-4x\), \(G(x)=1-x\) and \(L=\{\pi,2\pi\}\). Both are analytic complete conservative systems. The reference equilibrium is \(x_*=0\). Their phase maps are

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Time & Reference & Rival\\
\midrule
\(\pi\) & \((x,p)\) & \((2-x,-p)\)\\
\(2\pi\) & \((x,p)\) & \((x,p)\)\\
\bottomrule
\end{tabular}
\end{center}

For nonnegative budgets the reference reports only \(y=x\), while the rival adds \(y=2-x\). This extra branch misses a neighborhood of \((0,0,0)\). The germs agree there, yet only the rival reports \((0,2,0)\). Two distinct absolute durations are thus the smallest number permitting failure in this class.

The minimum here concerns whether the condition can be dropped altogether. It does not count independent checks within a redundant schedule. For models of the form \eqref{eq:split}, \(F(0)=G(0)=0\), so no separate return test is needed at the origin.
\leaf{pointwise}{03 \quad / \quad POINTWISE RECOVERY}{Which forces can change at a given position?}

Fix \(x\) in Theorem A and let \(\mathcal D(x)\) collect the differences \(F(x)-G(x)\) over its matching rivals. Put \(W_+=W\cap W_-^\perp\) and \(x_\pm=\Pi_{W_\pm}x\).

\result{Corollary B4}{Pointwise recovery}
For arbitrary rival schedules,
\[
 x_-=0\ \Longrightarrow\ \mathcal D(x)=W_+,\qquad
 x_-\ne0\ \Longrightarrow\ \Span\mathcal D(x)=W .
\]
Thus the force at \(x\) is unique exactly when \(W_+=0\) and \(x_-=0\).

\pf By A the gradient of \(\psi=U-V\) lies in \(W\). Integration along lines makes \(\psi\) a function of \((x_+,x_-)\) alone. If \(W_-\ne0\), a sampled time flips all of \(W_-\) together by the parity argument in B2. Equation \eqref{eq:potential} then gives \(\psi(x_+,x_-)=\psi(x_+,-x_-)\). Its derivative along \(W_-\) vanishes at \(x_-=0\). Every constant change in \(W_+\) is possible since translating the centers of full-period oscillators preserves their sampled maps.

For \(x_-\ne0\), assign one flipping frequency \(\omega\) to all of \(W_-\), leaving its complement unchanged. In a second rival, triple this frequency along any unit \(d\in W_-\). Both preserve every sampled map. Their discrepancies differ by \(8\omega^2\ip d{x_-}d\) up to sign. These vectors span \(W_-\). \hfill\(\square\)

\sub{The exact set for two spring models}
Restrict both systems to \eqref{eq:split} with arbitrary symmetric backgrounds and the same schedule. Assume \(W\ne0\) and write \(\Gamma_L=\tau\zz\). Work independently on each block \(E=W_+\) or \(W_-\). Put \(u=\Pi_E x\), \(D=-A|_E\). By B2 the possible differences on \(E\) are exactly \(v-Du\) with \(v=Bu\), where \(B\) is symmetric with eigenvalues \(\lambda=(j\pi/\tau)^2\) for positive \(j\), even on \(W_+\) and odd on \(W_-\). Any such replacement is realized by changing \(H\) on \(E\) alone.

If \(u=0\) then \(v=0\). Otherwise the exact test is
\[
 \left(\frac{\ip u v}{\norm u^2},\frac{\norm v^2}{\norm u^2}\right)
 =\sum_{i=1}^{\dim E} w_i(\lambda_i,\lambda_i^2),\qquad
 w_i\ge0,\quad\sum_i w_i=1 .
\]
Use the squared coordinates of \(u/\norm u\) in an eigenbasis. Conversely the vectors \((\sqrt{w_i})_i,(\lambda_i\sqrt{w_i})_i\) have the same Gram matrix as \(u/\norm u,v/\norm u\). An orthogonal identification carrying one pair to the other transports the diagonal operator to the required \(B\).

\textbf{Application to Theorem D2.} On that cycle, the possible laws are exactly \(g_i=f_i+c_i\) with \(\sum_i J_i^*c_i\in W_+\). Indeed D2 gives constant offsets and B4 at zero restricts their sum after assembly. Every such force shift works on the original schedule.

\leaf{simultaneous}{03 \quad / \quad POINTWISE RECOVERY}{Every ambiguous reading can diverge at once}

A force reading can be a component, a projection onto a particular bond direction, or the full vector. Consider finitely many positions \(x_i\) and linear detectors \(J_i:X\to Y\) with values in a normed space. Here the detectors need not belong to the spring dictionary.

\result{Corollary B4a}{A simultaneous alternative}
If each \(J_iF(x_i)\) can be changed by some matching gradient rival, then for every \(C>0\) a \emph{single} complete \(C^1\) gradient rival \(G\) on the original schedule satisfies
\[
           \obs_L(F)=\obs_L(G),\qquad
           \norm{J_i(F(x_i)-G(x_i))}>C\quad\text{for every }i.
\]
The hypotheses allow a different rival and a different schedule for each reading. In particular, a bound on just one reading over complete smooth rivals on the original schedule implies exact equality of that reading for all matching gradient rivals on arbitrary schedules.

\pf Partition the readings according to whether \(J_i\) kills \(W_+\). For each detector that does, B4 implies \(x_{i,-}\ne0\) and \(J_i\) does not kill \(W_-\). Choose a unit \(e\in W_-\) with
\[
                        \ip e{x_i}\ne0,\qquad J_i e\ne0
\]
for all such indices. This excludes a finite union of proper subspaces. If this group is empty, take \(e=0\) and omit the frequency change below.

Assign one common flipping frequency \(\omega\) on \(W_-\), then multiply that frequency by \(3^k\) along \(e\) alone. Every sampled sign is unchanged. On \(W_+\) apply a constant force shift, possible by B4. The resulting discrepancy at every position is
\[
        F(x)-G_k(x)=B(x)+(9^k-1)\big(\omega^2\ip e x e+b\big),
          \qquad b\in W_+,
\]
where \(B\) is fixed by the common frequency choice. The change in squared frequency gives the factor \(9^k\). For every remaining detector, vanishing of the slope after applying \(J_i\) excludes a proper affine subspace of \(W_+\). Choose \(b\) outside their finite union. All the measured slopes are now nonzero. A sufficiently large \(k\) works simultaneously. \hfill\(\square\)

\claim{The rival class is essential. The construction can rotate a hidden oscillator and shift its center. A prescribed list of centered springs may forbid both operations.}
\leaf{clock}{03 \quad / \quad UNKNOWN SAMPLING TIMES}{A nonlinear bond can tell time}

Every report has lost its time label. Can we recover the set of times itself? Write \(K_L=\overline{\{|t|:t\in L\}}\). A closed set of durations can have infinitely many points and still contain no interval of positive length.

\result{Theorem B5}{Recovering a set of durations}
Suppose some active \(J_e\ne0\) and \(K_L\) is compact with empty interior. If a rival as in Theorem A gives the same reports, then \(K_M=K_L\). In particular a finite set of absolute durations is identifiable even against an arbitrary rival schedule. For a complete \(C^1\) rival, the phase maps then agree on \(\Gamma_L\).

\sub{The information in a launch from rest}
Let \(Z=W^\perp\). By A and decoupling, every rival trajectory projects onto a reference trajectory in \(Z\). For \(x\in Z\) put \(r_t(x)=Q_t^F(x,0)\). We first show that its Taylor coefficients through degree five distinguish all \(t\ge0\).

Write \(F(x)=Px-N_3(x)+O(\norm x^5)\) as on page \pageref{quartic}. Choose an orthonormal eigenbasis of \(P|_Z\). Call an axis active if it stretches an active edge. At least one does. For an active unit vector \(z\) of eigenvalue \(w\), put \(b=\ip z{N_3(z)}>0\). Define \(S''=wS\), \(S(0)=0\), \(S'(0)=1\), \(C=S'\).

Launch at \((\epsilon z,0)\). The linear position coefficient is \(C(u)z\) at time \(u\). The cubic coefficient along \(z\) solves the same scalar equation with forcing \(-bC^3\) and zero initial data. Its value is
\[
 b\left(C(u)\int_0^u SC^3 - S(u)\int_0^u C^4\right)
   =-\tfrac b8\big(3uS(u)+S(u)^2 C(u)\big),
\]
as differentiation verifies using \(C^2-wS^2=1\). Suppose \(t>s\ge0\) give equal jets through five. For \(w=0\) the cubic term \(-bu^2/2\) excludes this. Otherwise equal values of \(C\) imply equal squares of \(S\). The cubic terms give \(tS(t)=sS(s)\). Thus \(S(t)=S(s)=0\) on every active axis, forcing \(w<0\).

At either time \(u=t,s\) the linear velocity vanishes. For an active basis vector \(e\) of eigenvalue \(j\), the cubic velocity component is
\[
 -C_j(u)\,\ip e{N_3(z)}
       \int_0^u C_j C^3
 =-\tfrac u8 C_j(u)\,\ip e{N_3(z)}
   \big(3\mathbf1_{j=w}+\mathbf1_{j=9w}\big).
\]
Here \(C_j\) uses eigenvalue \(j\). Indeed \(4C^3-3C=C_{9w}\), and the cosines are orthogonal on the common half-period grid. Inactive components vanish by decoupling. Since \(|C_j(u)|=1\) and the \(z\)-term is nonzero for \(u>0\), the cubic velocity norms differ. Energy conservation contradicts this at degree six, where the stationary potential uses only position terms through degree five. Five is sharp. For a scalar active oscillator with \(P=-1\), times \(2\pi,4\pi\) agree through order four by the cubic formula and oddness.

\leaf{clockproof}{03 \quad / \quad UNKNOWN SAMPLING TIMES}{Why the gaps between times matter}

\sub{From a pooled relation to individual durations}
Time reversal and continuity along each whole trajectory allow both schedules to be replaced by their closed sets of durations. For every \(s\in K_M\) and \(x\in Z\),
\[
                   r_s(x)\in\{r_t(x):t\in K_L\}.
\]
Indeed a reference rest trip from \(x\) gives a zero-budget report. Actual rival trials approaching it have initial positions tending to \(x\) and speeds tending to zero. Resample those same trajectories at \(s\). Their projected arrivals tend to \(r_s(x)\) by continuity of the reference flow on \(Z\). Approximate each resampled report by a reference trial to within \(1/n\). A subsequence of its durations converges in \(K_L\), proving the assertion.

Call \(t\) a hit at \(x\) if \(r_t(x)=r_s(x)\). We need a nonempty open region where hits are locally unique in time, uniformly for nearby launches. Write \(v_u(x)=\partial_u r_u(x)\). Energy gives \(\norm{v_t(x)}=\norm{v_s(x)}\) at a hit. Wherever \(v_s(x)\ne0\), a component of the position is strictly monotone near each hit and remains so for nearby launches. If \(v_s\) vanishes identically, all hits have zero velocity. Use instead a component of velocity where \(F(r_s(x))\ne0\). Such points exist, since otherwise every rest trajectory would be stationary from \(s\) onward, contradicting the preceding page.

For every closed interval \(I\) with rational endpoints the points admitting a hit in \(I\cap K_L\) form a closed set by compactness. By Baire, choose a point in the region above off all their boundaries. Around one hit there, choose such an interval inside a window of local uniqueness, with the hit in its interior. On a small open ball every point now has exactly one hit in \(I\cap K_L\). The selected time is continuous by compactness and uniqueness, hence constant because \(K_L\) contains no interval. Analytic continuation in \(x\) gives equality of the two rest maps everywhere. Thus \(s\in K_L\).

Now \(K_M\subseteq K_L\) is compact with empty interior. Every reference rest pair is a limit of rival trials with known projected motion. The same subsequence and selection arguments give the reverse inclusion. For complete \(C^1\) rivals apply B1 on the common closed schedule. \hfill\(\square\)

\sub{Both restrictions have content}
Take two unit masses on a line with \(k=a=1,\ \ell=1/2\). Up to a constant the internal potential is \(V(z)=z^2-\sqrt{1+2z^2}/2\) for \(z=(x_1-x_2)/\sqrt2\). Since \(z\le V'(z)\le2z\) for \(z\ge0\), the period \(4\int_0^A [2(V(A)-V(z))]^{-1/2}\dd z\) at amplitude \(A>0\) lies in \([\sqrt2\pi,2\pi]\). For any \(s>0\) the interval \(s+[\sqrt2\pi,2\pi]\) already reproduces every \(s\)-trip. Add one internal period (any allowed period at rest) and reduce the center speed in inverse proportion to duration. For an unbounded example, the integers from two onward already reproduce time one in closure. Take a convergent subsequence of integer phases modulo the period. Positive differences of successive indices approach phase zero. Add these increments to one and reduce the center speed.
\leaf{read}{04 \quad / \quad ONE STARTING POSITION}{Finding the invisible space in a single cloud}

For a starting position \(x\) and a budget \(B>0\) write
\[
 C_B(x)=\{y\mid (x,y,B)\in\obs_L(F)\},\qquad
 E_d(C)=\{\ip d{y-x}\mid y\in C\}.
\]
A scalar reading uses the starting position as its zero. We call the test \(E_d(C)\subseteq\{0,a\}\) the \emph{anchored test}. The point \(x\) need not be in \(C\).

\result{Theorem C1}{Dichotomy of projections}
For any \(x\), any \(B>0\) and any schedule with a nonzero lag,
\begin{equation}
 d\in W\quad\Longleftrightarrow\quad
 \exists a\in\rr,\quad E_d(C_B(x))\subseteq\{0,a\}
 \quad\Longleftrightarrow\quad E_d(C_B(x))\text{ is finite}.
 \label{eq:binary}
\end{equation}
For every \(d\notin W\) the readings contain a nondegenerate interval. At a stationary position \(x_*\), for every neighborhood \(D\) of \(x_*\),
\[
              \Span\{y-x_*\mid y\in C_B(x_*)\cap D\}=W^\perp .
\]

\pf By the simultaneous signs in Theorem B2, every reported pair satisfies
\begin{equation}
             \Pi_W(y-x)\in\{0,-2\Pi_{W_-}x\}.
             \label{eq:flip}
\end{equation}
This proves the forward implications, including closure. Now suppose that the readings contain no nondegenerate interval. At any one time \(h=|t|>0\), \(t\in L\), actual launches with \(K(p)<B\) form a connected open ball of velocities. The continuous scalar \(\ip d{Q^F_h(x,p)}\) must be constant there. Analyticity makes it constant for every velocity.

Scale an arbitrary velocity by \(s\) and let \(s\to\infty\) in the expansion on page \pageref{probe}. It gives \(\ip d{S(h)p}=0\) for every \(p\), hence \(S(h)d=0\). To apply Lemma 3 to an \emph{output} direction, use the reversed linear solution
\[
        \widetilde w(u)=S(h-u)d,\qquad
        \widetilde w(0)=\widetilde w(h)=0,\qquad \widetilde w'(h)=-d .
\]
The left side of \eqref{eq:gap} vanishes for opposite launches along \(\widetilde w'(0)\). It follows that \(TS(u)d=0\) throughout the interval. This holds at each lag, proving \(d\in W\) by Theorem A.

At equilibrium the equation projected onto \(W\) gives \(\Pi_Wx_*=0\), so \eqref{eq:flip} gives one inclusion. For the other, every lag admits a small ball of velocities with destinations in \(D\). A direction normal to the displayed span is constant on each such ball, which is all the argument used. \hfill\(\square\)

One cloud identifies the entire space of possible force differences. Only the much larger observation in \eqref{eq:survey} has been shown to determine the sampled phase maps.

\leaf{finite}{04 \quad / \quad FINITE CERTIFICATES}{How many destinations suffice?}

Let \(n=\dim X,\ m=\dim W^\perp\). For the same \(x,B\), take the \emph{actual} destinations
\[
       Y_B=\{Q_t^F(x,p)\mid t\in L,\ K(p)<B\},\qquad
       r=\dim\Span(Y_B-x).
\]
These points use the specified times and strict budget before any closure.

\result{Theorem C2}{A simultaneous certificate}
There exists a finite \(S_0\subseteq Y_B\) such that
\begin{equation}
 \begin{gathered}
     |S_0|\le r+m\le\min\{2n,2m+1\},\\
     E_d(S_0)\subseteq\{0,a\}\quad\Longleftrightarrow\quad
     E_d(C_{B'}(x))\subseteq\{0,a\}
 \end{gathered}
 \label{eq:sample}
\end{equation}
simultaneously for every direction \(d\), every real \(a\) and every comparison budget \(B'>0\). The drawing budget \(B\) remains fixed.

\pf Consider the differences \(Q_t^F(x,p)-Q_t^F(x,0)\) at the same time for \(K(p)<B\). Their span is \(W^\perp\). Indeed a normal gives a constant reading at each time, and the preceding proof identifies those normals as exactly \(W\). The span of \(Y_B-x\) contains this span and by \eqref{eq:flip} adds at most the line of \(\Pi_{W_-}x\). If that vector is nonzero, some sampled time realizes the flip even at rest. Thus the displacement span contains all the closed clouds' displacements, independently of budget.

Choose \(r\) destinations whose displacements are a basis of this span. If \(a=0\) the basis alone decides the test. For \(a\ne0\), divide the linear functional by \(a\). Its values on the basis must lie in \(\{0,1\}\), leaving at most \(2^r\) restrictions to the span. For each restriction choose a linear extension to \(X\).

Next choose \(m\) same-time differences forming a basis of \(W^\perp\). For each corresponding time, one more destination defeats every one of the finitely many restrictions that varies with the launch at that time. Indeed the readings are analytic on the open velocity ball. The level sets at 0 and 1 of a nonconstant reading are closed relative to that ball and have empty interior. Their finite union cannot fill it.

Any passing functional therefore annihilates the \(m\) differences and belongs to \(W\). In that space \eqref{eq:flip} applies. If the possible nonzero reading occurs, at least one of the \(r\) basis displacements realizes it. This proves sufficiency. Conversely a functional passing on the comparison cloud belongs to \(W\) by C1, and all the possible readings on \(W\) already occur at rest for every positive budget. \hfill\(\square\)

The choice is existential. The theorem does not certify an arbitrary set of \(2n\) points or supply a lower bound on separation in noisy data.

\leaf{lower}{04 \quad / \quad AN EXTREMAL EXAMPLE}{When every axis needs two witnesses}

\result{Theorem C3}{Sharpness of the anchored test}
For every integer \(n\ge1\) a single harmonic system and a schedule of \(n\) lags require \(2n\) destinations to recognize \(W\) by \eqref{eq:binary}, for every start and every positive budget. Even allowing points in the closed cloud gives no saving.

\pf Choose distinct odd primes \(p_1,\ldots,p_n\) and set
\[
       k_i=\prod_{j\ne i}p_j,\qquad t_i=2\pi/p_i,\qquad
       F(e_i)=-k_i^2 e_i
\]
in an orthonormal basis, extending \(F\) linearly. At \(t_i\) every other coordinate returns exactly to its initial position. The \(i\)-th coordinate has nonzero sine because \(p_i\) does not divide \(2k_i\). Thus \(W=0\). The closed cloud consists of \(n\) nondegenerate line segments of the form
\[
 x+\left[(\cos(k_it_i)-1)\ip{e_i}x+
               \frac{\sin(k_it_i)}{k_i}\,u\right]e_i,\qquad
                  -\sqrt{2B}\le u\le\sqrt{2B}.
\]
For closure, pass to a subsequence of one lag and a convergent subsequence of the bounded velocities. Conversely each point at equality of the budget is a limit from above in the budget coordinate.

On each line take two distinct destinations different from \(x\). The two nonzero displacement coefficients force \(\ip d{e_i}=0\) for every direction passing the anchored test. Conversely if a line has at most one such point, \(e_i\) passes by taking \(a\) equal to its one possible nonzero reading. Only \(x\) can lie on two of the lines. This proves the lower bound and its attainment. \hfill\(\square\)

\sub{Why the qualifier matters}
The \(2n\) bound counts destinations used by a specific projective test with an unknown second value. The observer receives neither a lag label nor the impulse that produced each destination. At a known equilibrium the zero displacement reading alone characterizes the annihilator of a span by C1. In that setting \(m\) independent displacements suffice for the span test. There is no contradiction even when \(x=0\) in this example.

\claim{Two quite different finite questions arise. The anchored test asks for points certifying the possible directions of error. The derivative test on page \pageref{third} asks when two mechanical systems give identical reports for \emph{every} start and budget.}
\leaf{pairs}{05 \quad / \quad IDENTIFICATION OF BOND LAWS}{An unknown set of active bonds}

We now restrict both competitors to \eqref{eq:split}. Fix a common dictionary of labelled linear displacements \(J_i:X\to Y\), with \(Y\ne0\). Each potential can have its own finite active subset, with one profile \eqref{eq:spring} per active label, and its own symmetric background. The dictionary admits \emph{pair tests} if for every \(i\) and \(z\in Y\) one can find \(x,y\in X\) with
\begin{equation}
 J_i x=J_i y=z,\qquad
        J_jx=0\ \ \text{or}\ \ J_jy=0\quad(j\ne i).
 \label{eq:pair}
\end{equation}
Distinct unordered site pairs with fixed orientations and known positive masses have this property. For \(i=(u,v)\), move only \(u\) to physical position \(z\) in the first configuration and only \(v\) to \(-z\) in the second, keeping all other positions zero. No other pair involves both sites.

\result{Theorem D1}{Active profiles}
Assume the dictionary admits the pair tests \eqref{eq:pair}. If the reports agree and each schedule contains a nonzero lag, the active labels and their \(a_i,b_i\) agree. The schedules may differ. The same conclusion holds from a report germ at a common equilibrium with a positive lag in the closure of each schedule.

For a common schedule containing a nonzero lag, each of the following is equivalent to the others.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item The global reports agree.
\item The report germs at \((0,0,0)\) agree.
\item The active labels and their \(a_i,b_i\) agree, the two \(W\)'s and the two \(W_-\)'s agree, and \(\im(A_F-A_G)\subseteq W\).
\end{enumerate}

\pf First we recover the entire bounded term. Under global equality Theorem A applied in each direction gives
\[
       F(x)-G(x)\in E:=W_F\cap W_G\qquad(x\in X),
\]
with each space computed on its own schedule. Under the local hypothesis use \eqref{eq:local} in both directions and analytic continuation. For this version take \(E\) to be the intersection for just the chosen positive lags. It suffices that both sets of active displacements annihilate \(E\).

Apply the inclusion to \(s x\), divide by \(s\) and let \(s\to+\infty\). Boundedness gives \((A_F-A_G)x\in E\). Subtraction puts \(R_F(x)-R_G(x)\) in \(E\). But each residual lies in \(E^\perp\), as every summand is in the image of an active adjoint. Hence
\begin{equation}
                        R_F=R_G.
                        \label{eq:residual}
\end{equation}

\leaf{profile}{05 \quad / \quad IDENTIFICATION OF BOND LAWS}{Separating a nonlinear profile from stiffness}

\sub{Isolating the label}
In \eqref{eq:pair} take \(z\ne0\) with \(r=\norm z\). Direct substitution in \eqref{eq:split} gives
\begin{equation}
  M_i(r):=\frac{\ip{R_F(x)}y}{r^2}
    =\begin{cases}
        b_i/\sqrt{a_i^2+r^2},& i\text{ active},\\
        0,&\text{otherwise}.
      \end{cases}
  \label{eq:isolated}
\end{equation}
Every other term has a zero factor in the inner product. For an active label, \(M_i(r)^{-2}\) is an affine function of \(r^2\) with slope \(b_i^{-2}\) and intercept \(a_i^2/b_i^2\). Two distinct positive radii determine both parameters by positivity. Conversely identical profiles give identical residuals. This proves the first assertion of D1.

On a common schedule, Theorem B3 identifies the germ with global equality since both resting origins are fixed. Theorem B2 and \eqref{eq:residual} now reduce the remaining force test to the inclusion on \(A_F-A_G\). Conversely that inclusion and the stated data imply all three parts of \eqref{eq:triple}. \hfill\(\square\)

\sub{What has been forgotten?}
Consider a single displacement \(J=\id\) on the line with \(a=1\). Use the following two decompositions.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
 & \(k\)&\(\ell\)&\(H\)&\(A=H-k\)&\(b=k\ell\)\\
\midrule
First & 1 & 2 & \(-2\)&\(-3\)& 2\\
Second & 2 & 1 & \(-1\)&\(-3\)& 2\\
\bottomrule
\end{tabular}
\end{center}
The two total forces are identical at all positions. The background absorbs the change in the linear term. In particular, even exact continuous trajectories cannot identify the two different rest parameters from the total field under this convention.

The theorem identifies the active support relative to the prescribed dictionary. No inference about a decomposition of \(H\) into passive edges follows without further restrictions. Parallel profiles invalidate single-profile isolation. Theorem E2 recovers distinct scales. Two copies with the same scale contribute only the sum of their weights to \eqref{eq:isolated}.

\claim{On a prescribed simple cycle there is additional information. The linear forces must themselves be produced by the edge laws. Cycle closure prevents those forces from exploiting many of the invisible directions allowed by the dynamics.}
\leaf{loop}{05 \quad / \quad THE SINGLE CYCLE}{One active edge fixes all the centered laws}

Number the \(n\) sites cyclically and orient edge \(i\) from \(i\) to \(i+1\). Use the known mass-weighted displacements on page \pageref{model}. For vector laws \(f_i:Y\to Y\) the force is
\[
       F(x)=\sum_i J_i^* f_i(J_i x).
\]
In physical coordinates the acceleration at site \(i\) is the difference of the two adjacent edge forces, divided by \(m_i\). No extra linear background is allowed in this section.

\result{Theorem D2}{Cycle recovery}
Let \(n\ge4\). All reference laws have the form \eqref{eq:spring} with positive stiffness. Some edge \(a\) has \(\ell_a>0\). Suppose the rival uses the same displacements, and the total force assembled from its vector laws \(g_i\) is the negative gradient of a differentiable potential. If \(\obs_L(F)=\obs_M(G)\) for a reference schedule with a nonzero time, then
\begin{equation}
               g_i(z)-g_i(0)=f_i(z)\qquad\text{for every }i,z .
               \label{eq:laws}
\end{equation}
No smoothness of the individual \(g_i\) is assumed. For rival springs and \(Y\ne0\), every \(k_i,\ell_i\) and every active \(a_i\) is determined. The two schedules may differ.

\pf Set \(A=-\sum_i k_i J_i^*J_i\), summing over \emph{all} edges. We use only three properties of \(W\). It contains every force discrepancy by Theorem A, it is invariant under \(A\), and \(J_aW=0\). Let \(P_W=\Pi_W\). Self-adjointness gives \(P_WA=AP_W\).

Cycle geometry supplies two identities. The first is \(\sum_i J_i=0\), by telescoping. The second is that for \(i\ne a\) and \(z\in Y\) there is a displacement \(x_i(z)\), linear in \(z\), with
\begin{equation}
 J_i x_i(z)=z,\qquad J_a x_i(z)=-z,\qquad
                 J_j x_i(z)=0\quad(j\notin\{i,a\}).
 \label{eq:arc}
\end{equation}
Translate all physical sites from \(a+1\) through \(i\) by \(z\). Convert this translation back to mass-weighted coordinates.

Let \(\delta_j=f_j-g_j\). Subtract the total discrepancy at zero from the discrepancy at \(x_i(z)\). The result belongs to \(W\) and is exactly
\begin{equation}
   J_i^*(\delta_i(z)-\delta_i(0))+
   J_a^*(\delta_a(-z)-\delta_a(0)).
 \label{eq:two}
\end{equation}

\leaf{cut}{05 \quad / \quad THE SINGLE CYCLE}{Why an isolated edge load cannot hide}

Choose \(i\) disjoint from the anchor \(a\). This is where \(n\ge4\) enters. Apply \(J_a\) to \eqref{eq:two}. The result is zero, \(J_aJ_i^*=0\) by disjointness, and \(J_aJ_a^*\) is a positive multiple of the identity. Thus \(\delta_a\) is constant. For every \(i\ne a\) it remains to exclude a nonzero isolated load in \(W\).

\result{Lemma 4}{Isolated load}
If \(J_i^*z\in W\) and \(i\ne a\), then \(z=0\).

\pf Let \(x=x_i(z)\) and \(w=P_W x\). Since \(P_WJ_a^*=0\),
\[
          Aw=P_WAx=-k_iJ_i^*z.
\]
For each \(j\notin\{a,i\}\) pair this equality with \(x_j(y)\) for arbitrary \(y\). The right side gives zero, while the left gives \(-k_j\ip{J_j w}y\) since \(J_a w=0\). This proves \(J_jw=0\). The closure relation forces \(J_iw=0\) as well. But then
\[
      0=\ip{J_i^*z}w=\ip{P_WJ_i^*z}x=\ip{J_i^*z}x=\norm z^2 .
\]
This proves the lemma. \hfill\(\square\)

Returning to \eqref{eq:two} and applying Lemma 4 gives constancy of all \(\delta_i\). The reference laws vanish at zero, proving \eqref{eq:laws}. For a rival spring the centered law is the actual law. Its slope along any ray at infinity is \(-k_i\). After subtracting the linear part, the test at two radii in \eqref{eq:isolated} recovers \(b_i,a_i\) if active. Division by \(k_i\) recovers \(\ell_i\), including zero. A passive smoothing scale never appears in the force. \hfill\(\square\)

\sub{An unavoidable constant}
For general laws, adding the same fixed vector \(c\) to every \(g_i\) changes the force by \((\sum_i J_i)^*c=0\). This explains the centering in D2. Conversely, if the two assembled forces coincide at just one point in addition to \eqref{eq:laws}, the constants must all agree. At each site the incoming and outgoing offsets cancel, so they propagate unchanged around the cycle.

\claim{The proof needs no nonresonance assumption. Even if \(W\) contains a genuine refocusing oscillator, a change of law localized to one edge cannot lie in \(W\).}

\leaf{localring}{05 \quad / \quad THE SINGLE CYCLE}{A result at separated sites}

\result{Corollary D3}{Local laws}
Under the structural hypotheses of D2, a report germ at \((x_*,x_*,0)\) with \(F(x_*)=0\) and a positive reference lag in the closure gives, for every edge and all \(z\) close to \(b=J_i x_*\),
\begin{equation}
                     g_i(z)-g_i(b)=f_i(z)-f_i(b).
                     \label{eq:local_law}
\end{equation}
The same local law holds at a start \(x\) if the reports agree on \(D\times D\) at all budgets below \(B\) and a reference trip at \(h>0\) in \(\overline L\) has both endpoints in the interior of \(D\) and both endpoint kinetic energies below \(B\). For a rival spring network, even the germ identifies the global parameters listed in D2.

\pf Use \eqref{eq:local} at that one lag and replace the base point zero in the proof of D2 by the starting position. All sufficiently small increments from \eqref{eq:arc} stay in the open set on which the force difference is confined. The disjoint edge first makes the offset on \(a\) constant near its observed displacement. Every remaining arc uses only sufficiently small changes on \(a\). Lemma 4 then gives \eqref{eq:local_law}. For spring laws analyticity extends a constant difference to the entire edge space, and evaluation at zero removes it. \hfill\(\square\)

\sub{An explicit equilibrium}
Take four unit masses on a line with bonds in cyclic order \(01,12,23,30\). On \(01\) use \(k=5/6,\ \ell=6,\ a=4\). The other three bonds are harmonic with \(k=1/2\). Consider
\[
                x_*=(3,0,1,2),\qquad d=(1,1,-1,-1).
\]
The bond displacements at \(x_*\) are \(3,-1,-1,-1\). Each force law returns \(1/2\), so the net force at each of the four distinct sites is zero. The active bond alone would prefer separation \(\sqrt{20}\). Its actual separation is three.

Direct substitution gives \(J_{01}d=0\) and \(Ad=-d\). For the single time \(\pi\), \(d\in W\). There is therefore an unrestricted rival with the same observations and a different force, by Theorem A. Yet even the local survey at \(x_*\) excludes any change in a spring law on this labelled cycle. This holds with an unknown rival schedule.

This example separates a model restriction from a dynamical property. It also shows that the local recovery result applies away from coincidence. The model has neither excluded volume nor angular constraints. The four numbers describe positions in a one-dimensional mechanical equilibrium.
\leaf{graphstress}{05 \quad / \quad GENERAL GRAPHS}{A linear test for arbitrary edge laws}

Keep the hypotheses of D2 except for the graph and the active edge. Take any connected simple graph on \(n\ge2\) sites with \(Y\ne0\). For an oriented edge \(e=ij\) write \(d_e=\mathbf e_i/\sqrt{m_i}-\mathbf e_j/\sqrt{m_j}\) in the standard site basis. Define
\[
    \mathsf L(c)=\sum_e c_e d_e d_e^\top,\qquad
    \mathsf K=\mathsf L(k),\qquad \theta=(\sqrt{m_i})_i .
\]
Thus \(A=-\mathsf K\otimes I_Y\), and \(W=\mathcal U\otimes Y\) for the scalar mode space \(\mathcal U\) from \eqref{eq:dark}. Write \(P_0\) for projection onto \(\mathcal U^\perp\). We call a signed edge vector \(c\) a \emph{stress} here if
\begin{equation}
                       P_0\mathsf L(c)=0 .
                       \label{eq:stress}
\end{equation}

\result{Theorem D4}{A sufficient rank condition}
If the only stress is zero, the global conclusion of D2 holds. The local conclusion of D3 holds with the test computed at its one reference lag.

\pf Fix a base configuration \(y\) and set
\(h_e(z)=(f_e-g_e)(J_e y+z)-(f_e-g_e)(J_e y)\).
By A, or locally by \eqref{eq:local}, the projected force discrepancy vanishes. Move the physical sites \(i,j\) by \(s,-t\), respectively. Subtract the two individual changes from the joint change. Only \(e=ij\) sees both moves, giving
\[
        P_0d_e\otimes\big(h_e(s+t)-h_e(s)-h_e(t)\big)=0 .
\]
In particular the projected response is odd. Now move just site \(v\) by \(z\). Apply any linear functional \(\lambda\) on \(Y\) to the response and divide by \(\sqrt{m_v}\). Oddness supplies the incidence sign at \(v\), giving
\[
       \sum_e P_0d_e\,(d_e)_v\,\lambda(h_e(z))=0 .
\]
These are the columns of \eqref{eq:stress} with \(c_e=\lambda(h_e(z))\). Hence every \(h_e(z)=0\). Globally take \(y=0\). Locally all moves may be taken sufficiently small. \hfill\(\square\)

Every stress gives a change \(k\mapsto k+\varepsilon c\) with force discrepancy in \(W\), retaining \(a_e,k_e\ell_e\) and taking \(\varepsilon\) small. Matching the survey still requires a dynamical test. A test on the untouched subgraph appears on page \pageref{forest}.

\leaf{graphpatterns}{05 \quad / \quad ACTIVE EDGE PATTERNS}{Which active patterns always suffice?}

Fix the masses and the set of active edges. Call a vertex \emph{untouched} if no active edge meets it. Uniform recovery means that D2 holds for every choice of the remaining spring parameters and every reference schedule containing a nonzero time.

\result{Theorem D5}{Two exact classifications}
On a complete graph, uniform recovery holds precisely when the active subgraph is connected, counting all vertices. On a complete bipartite graph with at least one active edge, it holds precisely when \emph{at least one side has at most one untouched vertex}. In both failure cases, distinct spring assignments can agree at any prescribed single duration \(h>0\).

\sub{Complete graphs}
If the active subgraph is connected, its unstretched motions are translations, excluded from \(\mathcal U\) by their zero frequency. Otherwise choose a unit \(u\perp\theta\) with \(u_i/\sqrt{m_i}\) constant on each active component. Set
\[
     \omega=(2N+1)\pi/h,\qquad
     k_{ij}=\omega^2 m_i m_j/\norm\theta^2 .
\]
Then \(\mathsf K\) is \(\omega^2\) times projection off \(\theta\). Add \(\Delta uu^\top\) to it, where \(\Delta=(\omega+2\pi/h)^2-\omega^2\). The corresponding increments are \(-\Delta\sqrt{m_i m_j}\,u_i u_j\), by the off-diagonal entries and the common null vector \(\theta\). Stiffnesses stay positive for large \(N\). Retain all \(a_e,k_e\ell_e\). Only the isolated oscillator along \(u\) changes, and its phase sign at \(h\) remains negative.

\sub{Complete bipartite graphs}
For a stress and an active edge \(a\), symmetry and invariance give
\[
      \mathsf L(c)d_a=\mathsf L(c)\mathsf Kd_a=0 .
\]
Indeed \(d_a,\mathsf Kd_a\in\mathcal U^\perp\). In the first equation any site outside \(a\) is adjacent to exactly one endpoint, so its row kills that incident coefficient. This leaves \(c_a=0\) as well. Thus only edges between untouched sites remain.

Suppose only \(i\) is untouched on the left. At \(i\) and any untouched right site \(j\), the entries of \(\mathsf Kd_a\) have opposite strict signs. Row \(j\) of the second equation now kills its only possible coefficient \(c_{ij}\). The same reasoning works with sides reversed. If one side has no untouched sites, there are no coefficients left to test. D4 proves recovery.

\leaf{graphexchange}{05 \quad / \quad ACTIVE EDGE PATTERNS}{An exchange for arbitrary masses}

To finish D5, choose untouched sites \(1,2\) on the left and \(3,4\) on the right. There are other vertices on both sides because some edge is active. Let \(M_L=m_1+m_2\), \(M_R=m_3+m_4\) and put
\[
    u=\mathbf e_1/\sqrt{m_1}-\mathbf e_2/\sqrt{m_2},\qquad
    v=\mathbf e_3/\sqrt{m_3}-\mathbf e_4/\sqrt{m_4}.
\]
All active displacements annihilate both directions. We first make them independent oscillators of a common frequency \(\omega\).

\sub{Balancing the four sites}
Put \(t=\omega^2/(2\max(M_L,M_R))\). For \(i\in\{1,2\}\), \(j\in\{3,4\}\), other left sites \(p\) and other right sites \(q\), use
\[
    k_{ij}=t m_i m_j,\qquad k_{iq}=m_i\alpha_q,\qquad k_{pj}=m_j\beta_p ,
\]
where all coefficients are positive and
\(\sum_q\alpha_q=\omega^2-t M_R\),
\(\sum_p\beta_p=\omega^2-t M_L\).
The remaining springs can be chosen freely within the active pattern. The four diagonal entries of \(\mathsf K\) are \(\omega^2\). At every opposite site the contributions from the two entries of \(u\) cancel, and likewise for \(v\). This gives the required eigenspace.

\sub{Splitting the frequency}
With \(s=\pi/h\) and a large even integer \(N\), take
\[
    \omega=s(N^2+1),\qquad
    \omega_\pm=s(N^2-1\pm2N),\qquad
    \Delta=4s^2 N(N^2-1).
\]
Then \(\omega_\pm^2=\omega^2\pm\Delta\). Add to the four cross stiffnesses the array
\[
        \begin{pmatrix}\delta&-\delta\\-\delta&\delta\end{pmatrix},
        \qquad \delta=\Delta/(\norm u\,\norm v).
\]
Its row and column sums vanish. The change in \(\mathsf K\) is \(-\delta(uv^\top+vu^\top)\), giving precisely the two new squared frequencies. Since \(\Delta/\omega^2\to0\), every stiffness stays positive for large \(N\). All three frequencies are odd multiples of \(s\). At \(h\) both phase maps act by minus the identity on the plane, and its orthogonal complement has identical dynamics. This proves D5. \hfill\(\square\)

\leaf{graphspectral}{05 \quad / \quad FIXED DURATION}{A finite test on any bipartite graph}

\result{Theorem D6}{Exact criterion}
On a connected bipartite graph as in D4, assume an active edge and a common schedule containing a nonzero time. If \(W=0\), D4 gives recovery. Otherwise \(\Gamma_L=h\zz\), \(h>0\). A rival on the graph changing a centered law exists exactly when there are symmetric operators \(C_e\) on \(Y\), some nonzero, such that
\[
   C=\sum_e d_ed_e^\top\otimes C_e,\quad \im C\subseteq W,\qquad
   K'=\mathsf K\otimes I_Y+C
\]
preserves \(W_-,W_+\) and has there eigenvalues \((j\pi/h)^2\) with \(j\ge1\) odd on the negative space and even on the positive space. Only finitely many \(j\) need be considered.

\pf Orient edges left to right. For active \(a\), put \(y=(I+\mathsf K)^n d_a\in\mathcal U^\perp\). Changing signs on the right conjugates \(I+\mathsf K\) to a nonnegative matrix with positive diagonal and connected graph. Thus \(y\) is strictly positive on the left and strictly negative on the right. No \(d_e\) lies in \(\mathcal U\).

At zero the mixed differences on page \pageref{graphstress} now give additivity of each \(h_e\). Set \(R_0=F-G,\ d=R_0(0),\ Cx=R_0(x)-d\), so \(C\) is additive. For a potential \(\psi\) of \(R_0\), the gradient in \(v\) of \(\psi(u+v)-\psi(v)\) equals \(-Cu\). Hence
\[
 \psi(u+v)-\psi(v)-\psi(u)+\psi(0)=-\ip{Cu}v .
\]
Interchanging \(u,v\) proves symmetry. Moving opposite endpoints isolates \(\ip{h_e(s)}t=\ip{h_e(t)}s\). This forces real linearity by testing scalar multiples against every \(t\). Thus \(h_e(z)=C_ez\) with \(C_e\) symmetric. A gives \(D(0)\in W,\ \im C\subseteq W\).

The rival is now smooth and complete. By B1 on the closed group generated by the schedule, the time-\(h\) maps agree. On \(W\), the rival solves \(q''=-K'q-d\). Differentiating in the launch removes the offset. The velocity-to-position block vanishes, so diagonalization gives exactly the stated frequencies and signs. Conversely \(g_e(z)=f_e(z)-C_e z\) realizes any solution at \(h\) and hence at all sampled multiples.

Put \(D=\operatorname{diag}(\theta_i |y_i|)\otimes I_Y\). Compressing \(C\) to any one spatial coordinate gives a stress matrix \(H\), so \(Hy=H\theta=0\). Since the two within-side blocks are diagonal, multiplying \(Hy=0\) by \(\theta\) restricted to the left gives \(\sum_i\theta_i|y_i|H_{ii}=0\). As \(K'\) is positive on \(W\) and unchanged on \(W^\perp\),
\[
    \min_i(\theta_i |y_i|)(j\pi/h)^2
         \le \operatorname{tr}(DK')=\operatorname{tr}\big(D(\mathsf K\otimes I_Y)\big).
\]
Thus a finite list of polynomial conditions suffices, using the product of the allowed linear factors on each sign space. The matrix entries remain real unknowns. \hfill\(\square\)

\leaf{graphgeneric}{05 \quad / \quad GENERIC STIFFNESSES}{How exceptional are the ambiguous rings?}

\result{Theorem D7}{Almost every assignment, simultaneously in time}
Fix a connected simple graph and its masses. Draw the positive stiffnesses independently from arbitrary atomless laws. With probability one the following hold for \emph{all} schedules containing a nonzero time. The same statements hold for Lebesgue almost every positive stiffness vector.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item With at least one active edge, \(W=0\), giving unrestricted force recovery.
\item Even with no active edges, on a noncomplete graph D2 still holds.
\end{itemize}

\pf Freeze all stiffnesses except the coefficient \(t\) of \(dd^\top\), writing \(\mathsf K=A+tdd^\top\). Suppose an eigenvector sees \(d\) but misses \(v\), with \(v^\top d\ne0\). Normalize it so that
\[
 Ax+td=\lambda x,\qquad d^\top x=1,\qquad v^\top x=0 .
\]
Projecting along \(d\) onto \(v^\perp\) shows that \(\lambda\) is an eigenvalue of a fixed compression. Each possible \(\lambda\) gives at most one \(t\). Indeed, pairing two such equations with the opposite vectors and subtracting gives \(t_1=t_2\).

The exceptional slice is finite. These events are measurable, for example by restricting parameters, eigenvalues and normalized witnesses to closed bounded boxes, projecting compact sets and taking countable unions. Fubini now applies. Every nonzero mode sees some edge, and incident edge vectors have nonzero inner product. Propagating along the connected graph shows that every such mode sees every edge, and then every site by taking \(v=\mathbf e_i\). This excludes repeated nonzero eigenvalues and proves the first assertion.

For the second, fix \(\rho>0,\ \rho\ne1\). If modes \(x,y\) have eigenvalues \(\lambda,\rho\lambda\), normalize both against \(d\). Apply the same projection to
\[
  A\oplus \rho^{-1}A,\qquad (d,\rho^{-1}d),\qquad v=(d,-d).
\]
The projection removes the single parameter and the first equation again gives uniqueness of \(t\). Exclude the squares of all nonunit positive rational numbers at once. Thus \(\dim\mathcal U\le1\). A nonzero stress would be a multiple of \(ww^\top\) for a mode with no zero entry, impossible at a missing edge. Apply D4. Compare \cite{poignard} for ordinary Laplacians. \hfill\(\square\)

\sub{A test that permits several resonant modes}
Even without genericity, suppose no edge joins disjoint vertex sets \(S,T\), and restriction to either set is injective on \(\mathcal U\). Then D4 applies. Indeed the \(S\times T\) block of any stress matrix vanishes. Every column indexed by \(T\) belongs to \(\mathcal U\) and vanishes on \(S\), hence is zero. Symmetry now makes every column vanish on \(T\). Thus the whole matrix is zero, and off-diagonal entries recover its edge weights. One missing pair suffices for a line whose generator is nonzero at both ends.

\leaf{forest}{05 \quad / \quad RECOVERY BY CUTS}{Only cycles among untouched sites can carry stress}

\result{Theorem D8}{A bound by the cycle rank}
Take any connected simple bipartite graph with an active edge. Delete the vertices incident to active edges and let \(H\) be the induced graph on the remaining vertices. Fix any spanning forest of \(H\). A scalar stress in \eqref{eq:stress} is supported on \(H\) and determined by its coefficients outside this forest. In particular
\[
    \dim\{c:P_0\mathsf L(c)=0\}\le |E(H)|-|V(H)|+\#\{\text{components of }H\}.
\]
If \(H\) is a forest, D4 gives global and local recovery for every choice of positive masses and stiffnesses and every admissible reference time. No upper bound on the schedule is required.

\sub{The framework selected by the experiment}
Place point \(p_i=P_0\mathbf e_i/\sqrt{m_i}\) at vertex \(i\). The edge vector \(p_i-p_j=P_0d_e\) is nonzero by the alternating-sign vector in D6. Reading column \(i\) of \eqref{eq:stress} and multiplying by \(\sqrt{m_i}\) gives exactly
\[
                   \sum_{j\sim i} c_{ij}(p_i-p_j)=0 .
\]
Thus these coefficients are equilibrium stresses in the sense of framework rigidity \cite{stress}. The points are determined by the modes visible to the survey. Each coordinate of the vector current \(c_{ij}(p_i-p_j)\) has zero sum at every vertex.

\pf For an active edge \(a\), \(\mathsf L(c)d_a=0\). Any other vertex is adjacent to at most one end of \(a\), so its row forces the coefficient of that incident edge to vanish if present. This leaves \(c_a=0\) as well. Repeat for every active edge. This proves support on \(H\).

Subtract two stresses agreeing outside the forest. For each forest edge \(ij\), remove it and sum the vector equations over the component of \(i\) in the remaining forest. Internal contributions cancel. The only possible surviving term is \(c_{ij}(p_i-p_j)\), forcing \(c_{ij}=0\). Restriction to the omitted edges is therefore injective. Their number gives the bound. \hfill\(\square\)

\claim{The bound improves on degree-two chains in \(H\). A nonzero current propagates unchanged along such a chain, so all its projected edge vectors must be parallel. Each omitted edge on a chain violating this condition can be removed from the count, simultaneously. An isolated cycle with two nonparallel projected edges carries no stress.}
\leaf{third}{06 \quad / \quad THE SHARP DERIVATIVE ORDER}{Final positions suffice}

For a fixed lag \(h\) write \(Q=Q^F_h\). An input to the multilinear derivative \(D^jQ(0,0)\) may vary an initial position, an initial velocity or both. By symmetry and multilinearity we can specify the required entries by two integers. Define
\begin{equation}
  \mathcal J(Q)=
    \big\{ D_x^i D_p^j Q(0,0)\ :\ i+j\le 7,\quad 0\le j\le 3\big\},
    \label{eq:slots}
\end{equation}
as an indexed family retaining all directions in the specified slots, including the value for \(i=j=0\). Both kinds of derivative refer to the initial data. None is a derivative in time.

\result{Theorem E}{Seventh order}
Let \(F,G\) be networks of the form \eqref{eq:split} on a common dictionary admitting \eqref{eq:pair}, with \(Y\ne0\). The active subsets and symmetric backgrounds may differ. Let \(L\) contain a nonzero time. Then
\begin{equation}
 \boxed{\,
 \obs_L(F)=\obs_L(G)
 \quad\Longleftrightarrow\quad
 \mathcal J(Q^F_{|t|})=\mathcal J(Q^G_{|t|})\quad(t\in L).\ }
 \label{eq:seven}
\end{equation}
The same equivalence holds if one retains all derivatives of the full phase map through order seven. Through order six even that larger family fails on a labelled four-cycle with all four rest parameters positive.

\begin{center}
\includegraphics{slots.pdf}
\end{center}
\vspace{-6pt}
\captionline{Figure 2.}{Each block denotes a tensor, possibly with many scalar entries. Its number is the count of velocity inputs. The bound on total order is optimal. The minimum at order seven is open. \hyperref[sup-inputs]{Supplementary Theorem S1} trades two extra position orders for a single velocity input.}

The left side of \eqref{eq:seven} gives the right side immediately by Theorem B1. The main difficulty is the converse at a time when the map \(p\mapsto Q(0,p)\) has singular or even zero derivative. We will use two properties of the dynamics. The first is a positive quartic integral that detects motion across an active edge. The second is an identity expressing the symplectic form in terms of the position observation and the force.

For a singleton schedule this is a finite derivative test. For an infinite schedule the quantifier over the times remains. These are two equivalent comparisons of systems. The theorem does not presume that one can estimate a seventh derivative from finitely many threshold reports.

\leaf{quartic}{06 \quad / \quad THE SHARP DERIVATIVE ORDER}{A positive sign at the first nonlinear order}

In this section the launch is near the coincident resting state. Write \(P=DF(0)\) as in \eqref{eq:near}. Taylor expansion of the spring gives
\begin{align}
 F(x)&=Px-N_3(x)+N_5(x)+O(\norm x^7),\nonumber\\
 N_3(x)&=\sum_e \frac{b_e}{2a_e^3}\norm{J_ex}^2 J_e^*J_e x,\qquad
 N_5(x)=\sum_e\frac{3b_e}{8a_e^5}\norm{J_ex}^4 J_e^*J_e x.
 \label{eq:forcejet}
\end{align}
Only active edges enter the sums. All the even terms vanish by oddness.

\result{Lemma 5}{Cubic detection}
A vector \(d\) belongs to \(W\) if and only if for every \(h=|t|,\ t\in L\),
\begin{equation}
         D_pQ_h(0,0)d=0,\qquad D_p^3Q_h(0,0)[d,d,d]=0 .
         \label{eq:cubictest}
\end{equation}
In that case \(D_p Q_h(x,p)d=0\) at \emph{every} launch.

\pf For \(d\in W\) this follows from the separated oscillators. Conversely consider the linear launch \(w''=Pw,\ w(0)=0,\ w'(0)=d\). Analyticity of the flow on each compact time interval gives
\[
       Q_u(0,s d)=s w(u)+s^3 r(u)+O(s^5),\qquad
       r''=Pr-N_3(w),\quad r(0)=r'(0)=0.
\]
Suppose \(w(h)=0\) for a positive \(h\). Differentiate \(\ip{w'}r-\ip w{r'}\) and integrate. Symmetry of \(P\) gives the identity
\begin{equation}
    \boxed{\quad \ip{w'(h)}{r(h)}
          =\int_0^h\sum_e\frac{b_e}{2a_e^3}\norm{J_e w(u)}^4\dd u .\quad}
    \label{eq:quartic}
\end{equation}
The two tests in \eqref{eq:cubictest} say \(w(h)=r(h)=0\). Thus every active displacement \(J_e w(u)\) vanishes throughout the interval. The linear path also solves \(w''=Aw\) there, since \(P=A\) on \(\ker T\). Apply the characterization of \(W^0\) in Theorem A over all tested times. \hfill\(\square\)

For the rest of the converse proof assume the position derivatives in \eqref{eq:seven} agree at every tested lag. Lemma 5 gives the same \(W\) for both systems. On \(W\) the first position derivatives \(D_xQ_h(0,0)\) give the sampled sign operators directly, so \(W_-\) agrees too. For either system each term in \(N_3,N_5\) belongs to \(W^\perp\).

\leaf{pullback}{06 \quad / \quad THE SHARP DERIVATIVE ORDER}{Eliminating the unmeasured velocities}

Fix one of the tested times \(h=|t|\). Suppress \(h\), write \(Q=Q^F_h,\ \widehat Q=Q^G_h\), and set \(X_F(x,p)=(p,F(x))\). Use \(z=(x,p)\) and two constant launch increments \(u,v\). The identity \(D\Phi^F_h X_F=X_F\circ\Phi^F_h\) follows by shifting time. Its position component gives
\[
             V^F_h=DQ\,X_F .
\]
This is the embedding equation for an autonomous time map \cite{zhang}. It would suffice to subtract this equation for the two systems if terminal velocities were measured. Instead, substitute it into the symplectic identity in Lemma 2. For a map \(Q\) and a vector field \(Y\) put
\begin{equation}
 \Omega(Q,Y)(u,v)=\ip{DQ\,u}{D(DQ\,Y)v}-
                        \ip{DQ\,v}{D(DQ\,Y)u}.
 \label{eq:omega}
\end{equation}
This expression is linear in \(Y\). Both \(\Omega(Q,X_F)\) and \(\Omega(\widehat Q,X_G)\) equal the same constant \(\ip{u_x}{v_p}-\ip{v_x}{u_p}\). Thus for \(\Delta=F-G\) and \(Y(z)=(0,\Delta(x))\),
\[
        \Omega(Q,Y)=\Omega(\widehat Q,X_G)-\Omega(Q,X_G).
\]

\result{Lemma 6}{Two estimates at a resting launch}
Assume the position data in \eqref{eq:slots} agree. At \(z_s=(sx,0)\), for any fixed \(u\) and vertical \(v=(0,d)\),
\begin{equation}
 \Omega(Q,Y)_{z_s}(u,v)=o(s^6),\qquad
 \partial_v\Omega(Q,Y)_{z_s}(u,v)=o(s^5).
 \label{eq:orders}
\end{equation}
The derivative in the second expression varies the launch, keeping \(u,v\) fixed.

\pf At \(z_s\), the differences in \(DQ,D^2Q,D^3Q\) are respectively \(o(s^6),o(s^5),o(s^4)\) in operator norm. This follows by Taylor expansion along the position ray. The unrestricted slots number at most three. In \eqref{eq:omega},
\[
       D(DQ\,X_G)u=D^2Q[u,X_G]+DQ\,DX_G u.
\]
The highest derivative is multiplied by \(X_G(z_s)=O(s)\). After one vertical derivative the third derivative is again multiplied by that field. All other terms have at most second derivatives of \(Q\), and the other factors are bounded. Subtracting gives \eqref{eq:orders}. \hfill\(\square\)

The extra power of \(s\) is essential at the last step. It comes from stationarity of the launch and requires no positive lower bound on the singular values of \(D_p Q\).

\leaf{extraction}{06 \quad / \quad THE SHARP DERIVATIVE ORDER}{What a force difference must satisfy}

\result{Lemma 7}{Removing one coefficient}
Under this agreement of position derivatives, suppose \(j\in\{1,3,5\}\) and each Taylor coefficient of \(F-G\) below degree \(j\) takes values in \(W\). Then its degree-\(j\) homogeneous term \(D_j\) takes values in \(W\) as well.

\pf Remove the lower coefficients from the force difference and call the remainder \(E(x)\). For any removed term \(D_i\) the function \(DQ(z)(0,D_i(x))\) vanishes identically by Lemma 5. Its derivatives vanish too. Thus \eqref{eq:orders} holds with \(Y=(0,E)\).

Write \(E(sx)=s^j a_s(x)\), using the analytic extension to \(s=0\) with \(a_0=D_j\). Differentiation in \(x\) gives \(DE(sx)=s^{j-1} Da_s(x)\) for \(s\ne0\). At fixed \(x,u\) put
\[
   r_s=(0,a_s(x)),\quad b_s=(0,Da_s(x)u_x),\qquad
   J_s=DQ(z_s),\quad B_s=D^2Q(z_s),\quad C_s=D^3Q(z_s).
\]
In particular \(J_s\) denotes a phase derivative on this page, distinct from an edge map. For vertical \(v=(0,d)\), divide the first equation in \eqref{eq:orders} by \(s^{j-1}\) to get
\[
     \ip{J_s u}{s B_s[v,r_s]}-
     \ip{J_s v}{s B_s[u,r_s]+J_s b_s}\ \longrightarrow\ 0 .
\]
Taking \(v=b_0\) gives \(J_0 b_0=0\). Since \(x\) and \(u_x\) were arbitrary, the function \(x\mapsto J_0(0,D_j(x))\) has zero derivative everywhere and is zero at zero. Hence
\begin{equation}
                 J_0(0,D_j(x))=0\qquad\text{for all }x .
                 \label{eq:first}
\end{equation}

\sub{Why the first identity cannot suffice}
If the linearized flow refocuses every velocity at time \(h\), then \(D_pQ(0,0)=0\), and \eqref{eq:first} permits every proposed coefficient. The next step differentiates the symplectic identity in the very direction whose detectability is in question. This tests whether the degeneracy extends to cubic order. Positivity in \eqref{eq:quartic} then decides whether it extends to all orders.

\leaf{closing}{06 \quad / \quad THE SHARP DERIVATIVE ORDER}{A cubic test for a quintic coefficient}

Keep \(x\) fixed and now take \(v=r_0=(0,D_j(x))\) as a \emph{constant} increment in phase space. At \(z_s\) the vertical derivative in \eqref{eq:orders}, divided by \(s^j\), equals
\begin{align}
 &\ip{B_s[v,u]}{B_s[v,r_s]}+\ip{J_su}{C_s[v,v,r_s]}
                  -\ip{B_s[v,v]}{B_s[u,r_s]} \nonumber\\
 &\hspace{5pt} -\ip{s^{-1}B_s[v,v]}{J_s b_s}
          -\ip{J_s v}{C_s[v,u,r_s]}
          -\ip{s^{-1}J_s v}{B_s[v,b_s]} .
 \label{eq:vertical}
\end{align}
This follows directly by differentiating \eqref{eq:omega}. The field \(Y\) and its differential are independent of the initial velocity. The expression tends to zero since \(j\le5\).

Oddness gives \(B_0=0\). Equation \eqref{eq:first} gives \(J_0v=0\), and we already have \(J_0 b_0=0\). Both quotients in \eqref{eq:vertical} have finite limits by differentiability. All terms vanish in the limit except the second. We obtain
\[
                    \ip{J_0u}{C_0[v,v,v]}=0\qquad\text{for all }u .
\]
The full derivative \(J_0:X\times X\to X\) is onto. It is projection onto the first component after the invertible derivative of a complete time map. Hence \(C_0[v,v,v]=0\). Together with \eqref{eq:first} at every tested lag, Lemma 5 gives \(D_j(x)\in W\). \hfill\(\square\)

\sub{Completion of the upper bound}
Apply Lemma 7 successively for \(j=1,3,5\). By \eqref{eq:forcejet} the individual cubic and quintic terms lie in \(W^\perp\), so their differences vanish. Test them using \eqref{eq:pair} at unit \(z\) to read the two weights
\[
           c_{3,i}=\frac{b_i}{2a_i^3},\qquad c_{5,i}=\frac{3 b_i}{8a_i^5}.
\]
The first is positive exactly on the active labels. There \(c_{5,i}/c_{3,i}=3/(4a_i^2)\) recovers \(a_i\) and then \(b_i\). The active linear corrections in \eqref{eq:near} agree. Hence \(A_F-A_G=P_F-P_G\) has range in \(W\) by the degree-one step. Theorem D1 proves \eqref{eq:seven}. Theorem B1 gives the full-phase version. \hfill\(\square\)

The bound of seven comes from distinguishing two radial weights through degree five and detecting a linear return that fails at cubic order. The latter costs two extra derivatives.

\leaf{exchange}{06 \quad / \quad A SHARP FOUR-SITE EXAMPLE}{Exchanging the two sides of a ring}

Take four unit masses with site indices modulo four and edge \(i\) joining \(i\) to \(i+1\). Each position lies in the same nonzero finite-dimensional Euclidean space. Define two assignments, indexed by \(c=1,3\), by
\begin{equation}
 \begin{gathered}
   (w_0,w_1,w_2,w_3)=(9/2,8,9/2,8),\qquad
   a_i=\begin{cases}2&i=c,\\1&i\ne c,\end{cases}\\
       k_i=w_i+a_i^2,\qquad \ell_i=a_i^3/k_i .
 \end{gathered}
 \label{eq:four}
\end{equation}
Every edge has \(0<\ell_i<a_i\). Thus all four profiles are nonlinear and all four individual energy minima are at coincidence. The site labels are fixed.

\begin{center}
\includegraphics{exchange.pdf}
\end{center}
\vspace{-5pt}
\captionline{Figure 3.}{Site indices are circled. Numbers on edges are the scales \(a_i\). The thicker side has scale 2. The signs on the right are the mode entries in site order \(0,1,2,3\), followed by each mode's multiplier at \(\pi\).}

At one edge the radial expansion is
\[
    f_i(z)=-w_i z-\tfrac12\norm z^2 z+
                     \frac{3}{8a_i^2}\norm z^4 z+O(\norm z^7).
\]
The two forces have the same linear and cubic terms but different quintics. The three internal frequencies of the common linearization are \(3,4,5\), obtained by substituting the displayed sign patterns into the weighted cycle Laplacian. Each pattern may be multiplied by any spatial vector.

Let \(\tau\) be the site permutation \(i\mapsto1-i\), acting on configurations. Its signs on the three modes are precisely \(-,+,-\). Every mode has zero sine at \(\pi\). Write \(\bar p\) for the constant site vector whose entries are the mean velocity. The linear phase map at \(\pi\) is
\begin{equation}
                  S(x,p)=(\tau x+\pi\bar p,\tau p).
                  \label{eq:step}
\end{equation}
This formula retains the free translation. On the full phase space \(S^2\) includes drift by \(2\pi\bar p\). Treating \(S\) as an involution would lose that component.

\leaf{cancel}{06 \quad / \quad A SHARP FOUR-SITE EXAMPLE}{Why degree five disappears at the full step}

Write \(P_1=\Phi^{(1)}_\pi,\ P_3=\Phi^{(3)}_\pi\) for the nonlinear half steps. Reflection exchanges edges \(1,3\) while leaving \(0,2\) fixed as unordered pairs. Edge forces are odd, and the mean velocity is constant because the forces are internal. Therefore reflection followed by the translation in \eqref{eq:step} takes solutions of one system to solutions of the other. We have two exact identities
\[
                     P_1 S=S P_3,\qquad P_3 S=S P_1.
\]
Write \(D=P_1-P_3\) and \(R=P_1-S\). Subtracting gives \(D(Sz)=-S D(z)\).

\result{Lemma 8}{Cancellation}
The two full phase maps at \(2\pi\) have equal derivatives of every order through six.

\pf On the bounded interval \([0,\pi]\) each solution from \(z\) is \(O(\norm z)\) uniformly near zero by smooth dependence and stationarity. The two fields differ by \(O(\norm z^5)\), and their differences from the linearization are \(O(\norm z^3)\). Integrating the difference equations and applying Grönwall gives
\[
        P_i z-Sz=O(\norm z^3),\qquad D(z)=O(\norm z^5).
\]
Analyticity implies \(DR(z)=O(\norm z^2)\) and \(DD(z)=O(\norm z^4)\), where \(DD\) denotes the derivative of the map \(D\). The full steps differ by
\begin{align}
  P_1(P_1 z)-P_3(P_3 z)
  &= S D(z)+R(P_1z)-R(P_3z)+D(P_3z)\nonumber\\
  &= R(P_1z)-R(P_3z)+D(P_3z)-D(Sz).
  \label{eq:cancel}
\end{align}
By the mean value estimate, the first difference is \(O(\norm z^{2+5})\) and the second \(O(\norm z^{4+3})\). Thus all Taylor coefficients through degree six agree, including mixed derivatives. \hfill\(\square\)

\sub{Why the seventh term must survive}
The two assignments have different smoothing scales at edge \(1\). Their surveys at \(2\pi\) differ by D2. The upper bound in Theorem E forces at least one differing entry of \(\mathcal J\). By Lemma 8 it has total order exactly seven. This proves sharpness with no need to estimate a small residual numerically. \hfill\(\square\)

The assignments are isomorphic after a permutation. They provide a lower bound for the labelled inverse problem. They establish no such bound for unlabelled sites.

\leaf{still}{06 \quad / \quad THE ROLE OF LAUNCH VELOCITY}{Why a launch from rest can miss the difference}

The experiment in Theorem E returns only final positions, but it allows the initial velocity to vary. Does that distinction matter when we already have high derivatives in the initial positions?

\result{Corollary E1}{Agreement through order eight at rest}
Let \(Q_1,Q_3\) be the position maps of the two labelled squares at \(2\pi\). They satisfy
\begin{equation}
                  Q_1(x,0)-Q_3(x,0)=O(\norm x^9).
                  \label{eq:rest8}
\end{equation}
In particular all their pure position derivatives through order eight agree at the origin. Any uniform seventh-order test based solely on the final-position jet at this origin needs some initial-velocity variation.

\pf Denote the full-time phase maps by \(P,\widehat P\), their difference by \(\Delta=P-\widehat P\), and their common linearization by \(L_0=S^2\). Let \(\mathcal R(x,p)=(x,-p)\) denote velocity reversal. We have
\[
  P\mathcal R P=\widehat P\mathcal R\widehat P=\mathcal R,\qquad
  L_0(x,p)=(x+2\pi\bar p,p).
\]
Both maps differ from \(L_0\) by terms of order at least three. By Lemma 8, \(\Delta\) starts at order seven. Subtract the reversibility identities and insert \(P(\mathcal R\widehat Pz)\) to obtain
\[
  0=P(\mathcal R Pz)-P(\mathcal R\widehat Pz)+\Delta(\mathcal R\widehat Pz).
\]
The first difference is \(L_0\mathcal R\Delta(z)+O(\norm z^9)\), since the derivative of the nonlinear remainder is \(O(\norm z^2)\). In the last term we can replace \(\widehat Pz\) by \(L_0z\) at cost \(O(\norm z^{6+3})\). Thus
\[
           \Delta(\mathcal R L_0 z)+L_0\mathcal R\Delta(z)=O(\norm z^9).
\]
The velocity component of \(\Delta(z)\) has mean zero because both flows conserve mean velocity. Consequently the position component of \(L_0\mathcal R\Delta(z)\) equals the position component of \(\Delta(z)\). At \(z=(x,0)\) we also have \(\mathcal R L_0 z=z\). Taking the position component and dividing by two yields \eqref{eq:rest8}. \hfill\(\square\)

\claim{Degree seven is sharp when velocities can be varied. The pure position jet at the resting origin misses this pair even at degree eight. Proposition E3 computes the first difference from rest in degree nine.}
\leaf{mixtures}{06 \quad / \quad SEVERAL SCALES ON ONE BOND}{Where the number seven comes from}

Suppose that several springs act in parallel on the same pair. Combine terms with the same smoothing scale by adding their \(b=k\ell\). For each dictionary entry \(i\) write the resulting positive atomic measure as
\begin{equation}
     \mu_i=\sum_{\alpha}\frac{b_{i\alpha}}{a_{i\alpha}^3}
                 \delta_{a_{i\alpha}^{-2}},\qquad
     M_{ij}=\int u^j\dd\mu_i(u).
     \label{eq:scales}
\end{equation}
An empty measure means no active term. There is no way to count identical copies from the force. We ask for distinct scales and their total weights. The linear background is still arbitrary and symmetric.

\result{Theorem E2}{A sharp order with a bound on just one model}
Assume the pair tests of D1 with \(Y\ne0\) and a common schedule containing a nonzero time. Fix an integer \(r\ge1\). Each \emph{reference} pair has at most \(r\) distinct active scales. The rival may have \emph{any finite number} of positive profiles per pair. Then
\begin{equation}
 \boxed{\quad
 \obs_L(F)=\obs_L(G)
 \ \Longleftrightarrow\
 \mathcal J_{4r+3}(Q^F_{|t|})=\mathcal J_{4r+3}(Q^G_{|t|})
 \quad(t\in L).\quad}
 \label{eq:many}
\end{equation}
Here \(\mathcal J_d\) replaces seven by \(d\) in \eqref{eq:slots}, retaining the limit of three velocity inputs. By G3 on page \pageref{finitetimes} one needs the higher orders at just one nonzero lag. Equality identifies all the measures \eqref{eq:scales}. The order \(4r+3\) cannot be lowered, even if both systems satisfy the cap and the entire final phase is observed. The lower examples can be chosen inequivalent under every site permutation.

\sub{Recovering the first \(2r\) moments}
View parallel springs as separate summands in \eqref{eq:split}. Theorems A and B, and the positive test in Lemma 5, apply unchanged. In particular equal reports imply equality of all the indicated jets. Conversely assume these jets agree and put \(d=4r+3\). Lemma 5 gives common \(W,W_-\). Lemmas 6 and 7 work through every odd force degree \(j\le d-2\). Indeed the remainders in \eqref{eq:orders} are now \(o(s^{d-1})\) and \(o(s^{d-2})\), so both divisions in the proof still give zero limits. Start at degree one and proceed by induction. The difference of the linearizations takes values in \(W\). Every higher coefficient compared so far agrees because each lies in \(W^\perp\).

In force degree \(2j+3\) the contribution of pair \(i\) is
\[
       \binom{-1/2}{j+1}M_{ij}\norm{J_i x}^{2j+2} J_i^*J_i x .
\]
This follows by expanding the inverse square root. Testing with \eqref{eq:pair} at a unit displacement now gives equal moments for \(0\le j<2r\).

\leaf{positive}{06 \quad / \quad SEVERAL SCALES ON ONE BOND}{How a rival with extra scales reveals itself}

\sub{Positivity at the first unresolved moment}
On one pair let \(\mu,\nu\) be the reference and rival measures. Let \(p\) be a monic degree-\(r\) polynomial vanishing on the support of \(\mu\), with extra roots at zero if needed. Since the moments below \(2r\) agree,
\begin{equation}
        \eta=\int u^{2r}\dd(\nu-\mu)=\int p(u)^2\dd\nu(u)\ge0 .
        \label{eq:oneway}
\end{equation}
Equality forces \(\nu\) onto the reference nodes, all scales being positive. The Vandermonde system on those nodes then fixes the weights. The classical use of \(2r+1\) samples to certify a positive sparse measure has close precedents \cite{positive}. Here the last moment must be obtained at the very order where it first enters the force. Lemma 7 would require two more derivatives.

\sub{One measured combination has a definite sign}
Restrict to \(Z=W^\perp\), where the linearizations agree. The motion there is independent of the hidden oscillators. Let \(D_d\) be the degree-\(d\) term of \(G-F\). Choose a unit eigenvector \(z\in Z\) of the common linearization with eigenvalue \(\lambda\). Let \(S''=\lambda S\), \(S(0)=0,\ S'(0)=1,\ C=S'\). Set \(a=\ip z{D_d(z)}\).

Launch from \((xz,pz)\) with scalar \(x,p\). Since the lower forces on \(Z\) agree, the degree-\(d\) position difference projected on \(z\) at any tested \(h>0\) is
\[
          a\int_0^h S(h-u)\,[xC(u)+pS(u)]^d\dd u .
\]
Indeed subtract the equations at degree \(d\). Only the common linear term acts on the trajectory difference, and the new forcing is \(D_d\) evaluated on the linear trajectory. Denote the coefficients of \(x^d,x^{d-1}p\) by \(A_0,A_1\). The subtraction formula for \(S\) gives
\begin{equation}
  S(h)A_0-\frac{C(h)}{d}A_1
       =a\int_0^h S(h-u)^2 C(u)^{d-1}\dd u .
  \label{eq:radial}
\end{equation}
The integral is strictly positive, even at a return. Its factors are nonnegative and have only isolated zeros. The two measured coefficients vanish. Thus \(a=0\) on every vector of an orthonormal eigenbasis. But \(a\) is a common nonzero binomial factor times \(\sum_i\eta_i\norm{J_i z}^{d+1}\). Every pair carrying a positive \(\eta_i\) would stretch on some such eigenvector, since it is active in the rival, kills \(W\) and admits a pair test. Hence all \(\eta_i=0\). The measures fix all nonlinear terms and the correction \(P-A\), so B2 finishes the converse. \hfill\(\square\)

\leaf{family}{06 \quad / \quad SHARPNESS AT EVERY ORDER}{A pair of rings that no relabelling identifies}

\result{Construction}{Two positive mixtures}
Set \(m=4r+1\) and \(n=2r-1\). On equally spaced positive nodes \(u_j=u_0+j\delta\), \(0\le j\le n\), \(\delta>0\), put the weights
\[
                 w_j=2^{1-n}\binom n j .
\]
The even and odd indices separately give probability measures \(E,O\) with \(r\) nodes each. Their signed difference annihilates degrees below \(n\) and has nonzero moment \(2^{1-n}(-1)^n n!\delta^n\) at \(n\), by the \(n\)-th forward difference. Translating both measures by the same constant preserves this last difference. Use a translation \(T\) large enough to separate the two grids.

Use the four-cycle of page \pageref{exchange} with the same linear weights \(w_i^{\rm lin}=(9/2,8,9/2,8)_i\). The following table specifies the measures of \eqref{eq:scales}. Here \(T\mu\) means the translated measure.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
 & Edge 0 & Edge 1 & Edge 2 & Edge 3\\ \midrule
First ring & \(\delta_1\) & \(E\) & \(\delta_1\) & \(TO\)\\
Second ring & \(\delta_1\) & \(O\) & \(\delta_1\) & \(TE\)\\
\bottomrule
\end{tabular}
\end{center}
An atom of mass \(w\) at \(u\) is realized by \(a=u^{-1/2},\ b=wa^3,\ k=w(w_i^{\rm lin}+a^2),\ \ell=b/k\). Each \(0<\ell<a\). The linearized edge stiffness is \(w_i^{\rm lin}\) after summing. The multisets of scales differ. After cancelling the two common edges, the two grids on the changing sides assign disjoint node sets to the two systems.

\sub{Cancellation without exact reflection symmetry}
All cubic edge terms are \(-\norm z^2z/2\). The forces agree below degree \(m\). Their degree-\(m\) difference has opposite coefficients on edges 1 and 3, so it changes sign under conjugation by \(\tau\). On the centered space the linear evolution \(U(t)\) satisfies \(U(\pi)=(\tau,\tau)\) and \(U(2\pi)=I\). Write \(Y_m\) for the degree-\(m\) difference of the two phase vector fields. The full-step difference in degree \(m\) is
\[
                   \int_0^{2\pi} U(-t)Y_m(U(t)z)\dd t=0 .
\]
The integrand changes sign after \(\pi\). Translation is identical and decoupled. Oddness gives agreement through \(m+1\). The measures differ, so the upper bound forces a position difference in degree \(m+2=4r+3\). This proves sharpness. \hfill\(\square\)

For \(r=1\), the first ring may use inverse squared scales \(1/4,7/4\) on edges 1 and 3, the second \(1,1\). Here the translated grids share just one endpoint, which leaves the proof intact.

\leaf{twoscales}{06 \quad / \quad A WORKED EXAMPLE}{Two scales delay the answer to order eleven}

Take \(r=2\) on the two changing edges. Place the first four nodes at \(1,2,3,4\) and translate the other four by \(4\). In the figure each stem is a spring. A node at \(u\) means a smoothing scale \(1/\sqrt u\). Heights are the masses \(b/a^3\) in \eqref{eq:scales}, so every choice below gives positive physical parameters by the formula on page \pageref{family}.

\begin{center}
\includegraphics{scales.pdf}
\end{center}
\vspace{-5pt}
\captionline{Figure 4.}{The horizontal coordinate is inverse squared scale. Each side exchanges two atoms. The shift on edge 3 prevents the two rings from being reflections of each other.}

On edge 1 the first three moments of either ring are \(1,5/2,7\). The third powers give \(41/2\) and \(22\). The moment difference of \(-3/2\) at degree three is reversed on edge 3, because translating the nodes adds only lower moments to the difference. Thus the first force discrepancy is in degree nine. Its edge coefficients are \(\mp105/256\), using \(\binom{-1/2}{4}=35/128\). The two halves of the motion cancel that discrepancy. All full-phase terms through ten agree. The next two pages locate the first position difference in degree eleven and the first difference from rest in degree thirteen.

\sub{How much weight could lie far from the reference scales?}
The square in \eqref{eq:oneway} gives a quantitative statement if \emph{moment} errors are known. Let the reference have \(s\ge1\) nodes \(u_i\), set \(p(u)=\prod_i(u-u_i)\), and write \(p^2=\sum_{j=0}^{2s} c_j u^j\). If moment \(j\) differs by at most \(\epsilon_j\), then for any \(\delta>0\)
\[
  \nu\{u:\min_i|u-u_i|\ge\delta\}
        \ \le\ \delta^{-2s}\sum_{j=0}^{2s}|c_j|\epsilon_j .
\]
Indeed \(p^2\) is at least \(\delta^{2s}\) on the indicated set and has zero reference integral. This controls total weight away from the reference nodes. It allows a node to split into several nearby ones. Theorems E6 and E7 treat transport errors and controlled derivatives. Inferring them from noisy endpoint reports remains open.
\leaf{coefficient}{06 \quad / \quad THE FIRST NONZERO TERM}{Which entry actually separates the rings?}

The existence proof does not say where to look. We now compute one mixed entry, then settle the order at rest for the whole family. Work in any unit spatial direction and suppress that factor. Put
\[
 A_4=(1,1,-1,-1),\quad B_5=(1,-1,1,-1),\qquad
 z_\theta=(A_4\cos\theta,-4A_4\sin\theta).
\]
These modes have frequencies 4 and 5. Their span consists of \((s,t,-t,-s)\). Reversing site order and negating positions preserves the equations since the laws on edges 0 and 2 agree. Its fixed space is therefore invariant. Write \(\alpha B_5\) for the degree-\(m\) force difference at \(A_4\), first ring minus second. Opposite edge coefficients and displacements \(2,-2\) give \(\alpha\ne0\). The original reflected example and the last example on page \pageref{family} both have \(m=5,\ \alpha=9\).

\result{Proposition E3}{Two exact orders}
The first position difference in this family has a nonzero entry with just one velocity input in degree \(m+2\). On the slice of zero velocity the first difference occurs in degree \(m+4\). In particular the first difference from rest in E1 is exactly ninth order.

\pf Use homogeneous coefficients including the Taylor factorials. On the centered space write \(L\) for the infinitesimal linear generator, \(C\) for the common cubic full-step correction and \(D\) for the degree-\((m+2)\) phase difference at \(2\pi\). The linear return is \(I\). Subtract \(D\Phi\,X=X\circ\Phi\) for the two generators. Terms in degree \(m+2\) give
\[
              D' (z)Lz-LD(z)=Y_m'(z)C(z)-C'(z)Y_m(z).
\]
The direct force difference of degree \(m+2\) occurs equally on both sides. All lower map differences vanish. For \(f=\cos^m\theta\) we have
\[
  Y_m(z_\theta)=(0,\alpha f B_5),\qquad
  C(z_\theta)=(-\tfrac{3\pi}4\sin\theta\, A_4,-3\pi\cos\theta\, A_4),
  \qquad
  C'(z_\theta)(0,B_5)=(\tfrac{6\pi}{25} B_5,0).
\]
To check these values use \(C(z)=\int_0^{2\pi}U(-t)(0,g((U(t)z)_q))\dd t\) with cubic force \(g\). Substitution gives \(g(A_4)=-4A_4,\ g'(A_4)B_5=-12B_5\). The position derivative integrates \(12\sin^2(5t)\cos^2(4t+\theta)/25\), and the velocity derivative integrates a multiple of \(\sin(5t)\cos(5t)\cos^2(4t+\theta)\).

Write \(u,w\) for the \(B_5\) coordinates of \(D(z_\theta)\) in position and velocity. Since \(Lz_\theta=4z'_\theta\), the two equations are
\[
    4u'-w=-6\alpha\pi f/25,\qquad
    4w'+25u=3\alpha\pi f'/4 .
\]

\leaf{ninth}{06 \quad / \quad THE FIRST NONZERO TERM}{From one velocity input to none}

Eliminating \(w\) gives \(16u''+25u=-21\alpha\pi f'/100\). The \(2\pi\)-periodic solution is unique since \(5/4\) is not an integer. Write \(f=\sum_{k\ {\rm odd}}a_k\cos(k\theta)\), where \(a_k=2^{1-m}\binom{m}{(m-k)/2}\) for \(1\le k\le m\). Then
\[
 u'(0)=\frac{21\alpha\pi}{100} R_m,\qquad
 R_m=\sum_{k\ {\rm odd}}\frac{a_k k^2}{25-16k^2}.
\]
The coefficient of \(x^{m+1}p\) in the \(B_5\) position difference for launch \((xA_4,pA_4)\) is \(-u'(0)/4\). It is nonzero. Indeed \(R_m/a_1\) decreases strictly with odd \(m\). Every term after \(k=1\) is negative, and for \(k=2l+1\) the ratio \(a_k/a_1\) is \(\prod_{i=1}^l(m+1-2i)/(m+1+2i)\), increasing with \(m\) once present. Direct substitution gives
\[
       R_{13}=\frac{339927683}{65236567431}>0,\qquad
       R_{17}=-\frac{202472964753}{66765149746295}<0 .
\]
No admissible \(m=4r+1\) lies strictly between these indices.

\sub{One more step in the reversal identity}
Write \(E\) for the degree-\((m+4)\) phase difference. The argument of E1 with seven replaced by \(m+2\) gives \(D_q(x,0)=0\). At \(z=(A_4,0)\), \(C_q(z)=0\) as well. Expand the difference of the identities \(\Phi\mathcal R\Phi=\mathcal R\) one order further. The terms linear in \(E\) contribute \(2E_q(z)\). The only cross terms use \(C\) and \(D\), giving
\[
 2E_q(z)=\partial_p C_q(z)D_v(z)+\partial_p D_q(z)C_v(z).
\]
Here subscripts \(q,v\) indicate outputs. The cubic correction preserves launches along \(A_4\), so only the \(B_5\) component of \(D_v\) contributes to that output coordinate. Since \(w(0)=4u'(0)+6\alpha\pi/25\), the \(B_5\) coordinate of \(E_q(z)\) is
\[
             \frac{\alpha\pi^2}{2}
            \left(\frac{36}{625}+\frac{171}{100}\frac{21}{100}R_m\right).
\]
The bracket is strictly positive since \(R_m\ge-9/119\) by the nonnegative Fourier weights summing to one. Oddness excludes intermediate even terms. \hfill\(\square\)

\claim{For \(m=5,\ \alpha=9\), the \(B_5\) coefficients are \(-669\pi/34000\) on \(x^6p\) and \(555039\pi^2/1700000\) on \(x^9\). This calculation locates a specific signal at a fixed time. It gives no uniform lower bound on its size across networks.}

\leaf{envelope}{06 \quad / \quad THE FIRST NONZERO TERM}{A sharp bound relative to the force difference}

\result{Corollary to E3}{Two coefficients up to a common factor}
Let \(M_m,N_m\) denote the mixed and resting coefficients just computed, in that order. For \(m=4r+1\) the ratio \(M_m/N_m\) determines \(r\) independently of \(\alpha\ne0\). The normalized resting signal decreases strictly to a sharp lower bound,
\[
     \frac{N_m}{\alpha\pi^2}
         =\frac{9}{512}+\frac{3591}{20000}G_m,\qquad
     G_m=R_m+\frac1{16}.
\]
For every positive odd \(m\) the gap satisfies
\[
    \frac{7}{144\sqrt m}+\frac1{8m}
       \ \le\ G_m\ \le\ \frac{25}{72\sqrt{m+3}} .
\]

\pf Put \(f_m=\cos^m\theta\). Let \(u_m\) be the periodic solution of \(16u_m''+25u_m=-f_m'\), so \(R_m=u_m'(0)\). For \(m\ge3\) write \(D_m=16m^2-25\). Since \(f_m''=m(m-1)f_{m-2}-m^2f_m\), subtracting \(f_m'/D_m\) from \(u_m\) leaves \(q_m u_{m-2}\) by uniqueness, where \(q_m=16m(m-1)/D_m\). Differentiation at zero gives
\[
 R_1=\frac19,\qquad R_m=q_m R_{m-2}-\frac{m}{D_m},
 \qquad G_m=q_m G_{m-2}-\frac{25}{16D_m}.
\]
Set \(H_m=G_m-1/(8m)\). Direct substitution gives \(H_m\ge q_m H_{m-2}\), since
\[
 D_m(H_m-q_m H_{m-2})
       =\frac{2m}{m-2}+\frac{25}{8m}-\frac{25}{16}>0.
\]
Also \((m-2)/m\le q_m^2\le(m+1)/(m+3)\). After clearing denominators both differences have positive coefficients in \(m-3\). Thus \(\sqrt m\,H_m\) increases from \(7/144\) and \(\sqrt{m+3}\,G_m\) decreases from \(25/72\).

Finally \(N_m+(171\pi/50)M_m=18\alpha\pi^2/625\). Dividing \(M_m\) by this combination recovers a known nonzero multiple of \(R_m\), which decreases strictly. \hfill\(\square\)

\sub{The sign of the mixed coefficient changes}
The recurrence gives the following values, rounded to six decimal places. The normalization removes the force amplitude in each example.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
\(r\)& \(m\)&\(M_m/(\alpha\pi)\)&\(N_m/(\alpha\pi^2)\)&\(\pi M_m/N_m\)\\
\midrule
1 & 5 & \(-0.002186\) & 0.036277 & \(-0.060266\)\\
2 & 9 & \(-0.000944\) & 0.032028 & \(-0.029469\)\\
4 & 17 & 0.000159 & 0.028255 & 0.005635\\
8 & 33 & 0.001036 & 0.025257 & 0.041014\\
16 & 65 & 0.001688 & 0.023026 & 0.073328\\
\bottomrule
\end{tabular}
\end{center}
The ratio distinguishes orders in exact arithmetic. Its values accumulate, so the same calculation gives no uniform separation under noise.
\leaf{crossings}{06 \quad / \quad A SHARPER COMPARISON}{When many scales cost only a few derivatives}

Suppose both networks carry hundreds of scales. The order in E2 can still be seven, five or even three. What matters is how the weights change when we move along the ordered list of inverse squared radii. Put
\[
             w_i(u)=\nu_i\{u\}-\mu_i\{u\},
\]
where \(\mu_i\) belongs to the reference and \(\nu_i\) to the rival. Use zero for an absent weight. Only the union of the two finite supports is needed.

\result{Theorem E4}{A polynomial test with sharp order \(2n+3\)}
Assume the pair tests and schedule of E2. Suppose each pair admits a monic polynomial \(p_i\) of degree \(n\ge0\) with real roots, counted with multiplicity, such that
\begin{equation}
                 w_i(u)p_i(u)\ge0 \quad\text{at every node.} \label{eq:signpoly}
\end{equation}
Then equality of reports is equivalent to equality of \(\mathcal J_{2n+3}\) at every sampled absolute duration. The order is sharp for each \(n\ge1\).

\pf The proof of E2 recovers all moments of index less than \(n\). In degree \(n\) the rival excess is \(\sum_u w_i(u)p_i(u)\ge0\). The radial test \eqref{eq:radial} at degree \(2n+3\) makes every excess zero. Thus nonzero weights are confined to the roots of \(p_i\). At most \(n\) nodes remain, and the lower moments annihilate their weights by Vandermonde inversion. For \(n=0\) no nodes remain. The linear and spectral steps of E2 apply without alteration.

For \(n=2r\), the rings on page \pageref{family} have at most \(n\) combined nodes on each edge. Make each one a root and pad with zeros. For \(n=2r-1\) put \(E\) on every edge of one square and \(O\) on every edge of the other, so the last node belongs to the rival. Use all but this node as roots. The forces agree below degree \(2n+3\), hence so do their phase maps. Their reports differ by E2. This proves both lower bounds. \hfill\(\square\)

\sub{Reading the bound from a list of weights}
Delete zero differences. If \(s\) changes of sign remain on a nonempty list, the \emph{least} degree in \eqref{eq:signpoly} is
\[
                   s+\mathbf1_{\{\text{last sign negative}\}} .
\]
Put a root in every gap where the sign changes and, if needed, one above the last node. For necessity choose one node from each run, dropping the last run if positive. The remaining signs alternate and end negative. If there were \(d+1\) such nodes for a degree \(d\) test, take the last \(d+1\). The order-\(d\) divided difference of the monic polynomial is one. Its weights alternate and end positive, so every summand is nonpositive, even allowing zeros. This is impossible.

An empty list costs zero. Take the maximum across edges, padding with roots at zero. The two models may be exchanged globally. A change from losses to gains just once on each pair costs order five. Alternatively, double roots at all nodes where the reference is heavier show that \(r\) such nodes suffice for order \(4r+3\) regardless of the total support.
\leaf{response}{06 \quad / \quad TESTING TWO MODES}{A second mode can read the first}

The examples attaining \(4r+3\) exploit opposite changes on different edges. Can we separate them before their signs matter? Launch along one normal mode and vary the launch in another. The linear spectrum may be completely resonant.

\result{Lemma 9}{A mixed response at a single time}
Assume a common linearization \(P\) and agreement of the forces below degree \(m+1\), where \(m\ge2\) is even. Write \(E=[G-F]_{m+1}\), with brackets denoting an ordinary Taylor coefficient. Let \(a,b\) be unit eigenvectors of \(P\) with eigenvalues \(\lambda,\gamma\). For a scalar eigenvalue \(\xi\), write \(S_\xi''=\xi S_\xi\), \(S_\xi(0)=0\), \(S_\xi'(0)=1\) and \(C_\xi=S_\xi'\). For \(h>0\) put
\[
 v_b=(S_\gamma(h)b,-C_\gamma(h)b), \qquad
 I_{ab}=\int_0^h S_\gamma(h-t)^2 C_\lambda(t)^m\dd t .
\]
Then
\begin{equation}
 \boxed{\ [s^m]\ip b{D(Q_h^G-Q_h^F)(sa,0)v_b}
               =I_{ab}\ip b{DE(a)b},\qquad I_{ab}>0.\ } \label{eq:twomode}
\end{equation}
Here \(D\) acts on both initial variables. The other \(m\) inputs vary only position.

\pf Use the operators \(S(t),C(t)\) obtained by applying the scalar functions to \(P\). Subtract the equations in degree \(m+1\). The position difference in that degree is
\[
            \int_0^h S(h-t)E(C(t)x+S(t)p)\dd t.
\]
At \((a,0)\) the linear trajectory is \(C_\lambda(t)a\). Its variation in direction \(v_b\) is exactly \(S_\gamma(h-t)b\), the impulse traced backwards from time \(h\). Projecting the output onto \(b\) inserts a second copy of the same factor. Homogeneity of \(DE\) gives \eqref{eq:twomode}. The two scalar solutions have only isolated zeros, and \(m\) is even. For \(a=b\), Euler's identity gives \((m+1)\ip a{E(a)}\) in the last pairing. \hfill\(\square\)

\sub{A lower bound that includes full returns}
If \(P\ge-\Omega^2 I\), \(\Omega>0\), put \(l=\min(h,1/(\Omega\sqrt m))\). On \([0,l]\) we have \(C_\lambda^m\ge(1-1/(2m))^m\ge1/2\). For \(\gamma\ge0\), the integral of \(S_\gamma^2\) over \([h-l,h]\) is at least \(l^3/3\). For \(\gamma=-\omega^2<0\), minimize over the phase of the squared sine to get at least
\[
 \frac{l}{2\omega^2}\left(1-\frac{\sin(\omega l)}{\omega l}\right)
 \ge \frac{19l^3}{240}.
\]
The last inequality uses the fifth-degree Taylor upper bound on \([0,1]\). Thus \(I_{ab}\ge19l^3/480\), uniformly in the phase of the return.

\leaf{rankjets}{06 \quad / \quad TESTING TWO MODES}{When two fewer derivatives suffice}

For a reference eigenbasis \(\mathcal B\) and even \(m\ge2\) define a matrix with one row per ordered pair of basis vectors and one column per tested edge,
\begin{equation}
 H_m[(a,b),e]=\norm{J_e a}^m\norm{J_e b}^2+
       m\norm{J_e a}^{m-2}\ip{J_e a}{J_e b}^2 .\label{eq:rankmode}
\end{equation}
The exponent zero denotes the constant one. The entries are independent of the sampling duration.

\result{Theorem E5}{One velocity input at full column rank}
Assume the setting of E2, now with at most \(r\ge1\) scales per pair \emph{on both sides}. Suppose some reference eigenbasis gives full column rank for \(H_2,H_4,\ldots,H_{4r}\). On every common schedule containing a nonzero time, agreement of positions through degree \(4r+1\) with at most one velocity input is equivalent to equality of reports. With a nonempty dictionary and arbitrary symmetric backgrounds this degree is sharp.

\pf Fix \(h>0\) in the absolute schedule. The \(j=1\) step of \hyperref[sup-inputs]{Supplementary Theorem S1} uses pure position orders through five and one velocity input through three. It applies unchanged to parallel springs because their quartic Hessians add. It gives common \(W_h\), equal linear time maps and \(\im(P_F-P_G)\subset W_h\). Both systems split orthogonally there. Change the rival's background on \(W_h\) to give it the reference linearization. The entire time-\(h\) map is unchanged since the dynamics on this summand are linear and already have the same time map.

Now use Lemma 9 by induction for \(m=2,4,\ldots,4r\). Put \(j=m/2-1\). The first possible force difference is
\[
 E(x)=\sum_e c_e\norm{J_ex}^m J_e^*J_ex,\qquad
 c_e=\binom{-1/2}{j+1}(M^G_{ej}-M^F_{ej}).
\]
Differentiating this expression gives precisely \(H_m c\) in the pairings of \eqref{eq:twomode}. Full rank forces \(c=0\) without a sign assumption. Thus the first \(2r\) moments agree. The combined support has at most \(2r\) points on each edge, so the Vandermonde system identifies every mass. The fields after the background change coincide. Repeat for each lag and apply B1 in both directions.

For sharpness, put \(E,O\) from page \pageref{family} on a single edge and use identical remaining profiles. Adjust the backgrounds to the prescribed common \(P\). The phase maps agree through \(4r\) at all times. The differing moment at index \(2r-1\) gives a nonzero column contribution at order \(4r+1\). \hfill\(\square\)

\sub{Any prescribed spectrum}
For simple site pairs this rank condition holds for almost every orientation of the eigenbasis under Haar measure. In site coordinates, choose row \((i,j)\) along a fixed spatial unit axis for edge \(ij\). Only its own column contributes, with entry \((m+1)m_i^{-m/2}m_j^{-1}>0\). This minor is polynomial in the basis entries and unchanged by reversing one basis vector. Its zero set is null on both components by the real analytic zero-set theorem \cite{mityagin}. Countably many even orders may be imposed together.
\leaf{modalgraph}{06 \quad / \quad TESTING A SPRING GRAPH}{One matrix for every number of scales}

Can the modes in E5 come from the springs themselves? Fix a connected simple graph on \(n\ge2\) sites with given positive masses in positive spatial dimension. Use its edges as the dictionary. The reference has no external background. On one spatial axis its linearization is \(-\mathsf K\), where
\[
 v_{ij}=\frac{e_i}{\sqrt{m_i}}-\frac{e_j}{\sqrt{m_j}},\qquad
 \mathsf K=\sum_e w_e v_e v_e^\top,\qquad
 w_e=k_e-\sum_\alpha b_{e\alpha}/a_{e\alpha}
\]
with total stiffness \(k_e\). Write \(u=(\sqrt{m_i})_i\). For orthonormal modes \(f_i\) of \(\mathsf K\) on \(u^\perp\), put
\begin{equation}
 z_{ie}=(f_i^\top v_e)^2,\qquad B_{(i,j),e}=z_{ie}z_{je}
 \quad(1\le i\le j<n). \label{eq:graphmode}
\end{equation}

\result{Theorem E5a}{The graph test}
Suppose \(B\) has full column rank in some such basis. Then E5 holds with this single rank hypothesis for every \(r\ge1\). With only the reference cap, the same one-velocity test works through \(4r+3\). The rival may have an arbitrary symmetric background.

For every graph and masses as above the rank condition holds outside a proper algebraic subset of the effective weights \(w\), hence almost surely for independent atomless weights. For any prescribed \(h>0\) it also holds for some positive weights with a complete linear return on \(u^\perp\) at \(h\). Both orders are sharp even at such a return, with neither model using an external background.

\pf At each tested \(h>0\) make the linear correction of E5. Fix one spatial unit direction for all inputs and the output pairing. The first possible force difference in degree \(2q+1\), \(q\ge1\), takes the form \(\sum_e c_e(v_e^\top x)^{2q+1}v_e\) on this axis. Use Lemma 9 with varying launch \((\sum_i x_i f_i,0)\), increment \(v_{f_j}\) and output mode \(f_j\). For \(\alpha\in\nat^{n-1}\) with \(|\alpha|=q\), the coefficient of \(x^{2\alpha}\) in the paired differential difference is
\[
 \frac{(2q+1)!}{\prod_i(2\alpha_i)!}
 \left(\int_0^h S_j(h-t)^2\prod_i C_i(t)^{2\alpha_i}\dd t\right)
 \sum_e c_e z_{je}\prod_i z_{ie}^{\alpha_i}.
\]
Here the propagators use the eigenvalues of \(-\mathsf K\). The multinomial expansion gives the formula and the integral is positive. Thus the last sum vanishes. By linearity replace the monomial \(Z^\alpha\) by \(Z_i(\sum_k Z_k)^{q-1}\). Since \(v_e\perp u\), this gives
\[
                  \sum_e B_{(i,j),e}\norm{v_e}^{2q-2}c_e=0 .
\]
Every \(c_e\) vanishes. Induction now gives moments through \(2r-1\) or \(2r\), respectively. Finish as in E5 using Vandermonde inversion or, for a single cap, \eqref{eq:oneway}.

\sub{Two position modes suffice for the nonlinear readings}
There is a shorter list. Retain only \(x_a^{2q-2}x_i^2\), interpreting coincident indices as a pure power. With \(a\) fixed, divide out the positive factors. The column of readings indexed by \((i,j)\) becomes
\[
                         B\,\big(z_{ae}^{q-1}c_e\big)_e .
\]
Full column rank recovers these products. Each edge has \(z_{ae}>0\) for some \(a\), since \(\sum_a z_{ae}=\|v_e\|^2\). This argument works with errors too, as shown on page \pageref{stability}.

\leaf{modalcontract}{06 \quad / \quad TESTING A SPRING GRAPH}{A rank test without choosing modes}

Write \(a_i=e_i/\sqrt{m_i}\). On a connected induced set \(S\), form \(K=\mathsf K_S\) from the edges in \(S\), keeping all \(n\) coordinates. Put
\[
 R_p(x)=x^\top K^p x,\qquad r(x)=(R_p(x))_{p=0}^n .
\]
We prove generic independence of \(r(v_e)r(v_e)^\top\) over the edges of \(S\). For the whole graph \(R_p(v_e)=\sum_i\lambda_i^p z_{ie}\), since \(v_e\) is orthogonal to translation. Hence a relation in \(B\) gives the same relation among these matrices, even at repeated eigenvalues.

Each rank test has polynomial entries. One witness makes its Gram determinant a nonzero polynomial. Products of finitely many such determinants are nonzero somewhere in the positive orthant. Thus a witness may use zero or signed weights. The exceptional set is null for any product of independent atomless \(\sigma\)-finite laws. Starting from a nonzero evaluation, vary the coordinates successively. At each step only finitely many values can turn a nonzero evaluation into zero. Apply Fubini.

\sub{A site test with a specified root}
For \(M=\sum_{i\in S}m_i\), test the columns indexed by \(i\in S\) with rows
\[
 R_p(a_i)\quad(1\le p\le n),\qquad b_i=m_i^{-1}-M^{-1},\qquad g_i .
\]
At positive weights the positive powers span the \(b\)-row. Indeed the kernel consists of translations on \(S\) and arbitrary coordinates off \(S\). Its projector \(P\) is the product of \(I-K/\lambda\) over the distinct nonzero eigenvalues. Thus \(b_i=a_i^\top(I-P)a_i\).

Take \(g_i=\mathbf1_{\{i=a\}}\) for any root \(a\). Grow a connected set from \(a\). At a positive old witness, attach \(d\) with new weights zero. Any relation on the larger set annihilates the old positive powers and \(g\) on the old sites, hence also the old \(b\). Induction kills all old coefficients. The new \(b_d>0\) kills the last. Return to positive weights after each step.

\sub{When the last row is constant}
On an unequal-mass clique take \(g_i=1\). Start at a heaviest vertex, add a lighter one, then add the rest. At each step \(m_d\ne M\). A relation \(c\) has \(\sum_{i\in S}c_i=-c_d\). Subtract the old \(b\)-equation from the new one to get \(c_d(m_d^{-1}-M^{-1})=0\). Induction finishes the proof from the singleton.

\leaf{modalextend}{06 \quad / \quad TESTING A SPRING GRAPH}{Adding a site at zero stiffness}

Choose old positive weights passing both tests. Attach \(d\) at zero new weights, keeping every new edge column in the test. Contract a relation among edge matrices in one factor with the coefficients of the kernel projector polynomial. Old edges give zero. For each new edge \(id\), \(v_{id}^\top P v_{id}=M^{-1}+m_d^{-1}\). Thus
\[
                       \sum_{i\sim d} c_{id} r(v_{id})=0 .
\]
For \(p>0\), \(R_p(v_{id})=R_p(a_i)\). Extend the coefficients by zero to nonneighbors. They annihilate the old positive powers and \(b\). The zeroth component \(m_i^{-1}+m_d^{-1}\) therefore gives zero coefficient sum. If a site is missed by \(d\), use it as root. On an unequal-mass clique or a singleton use the constant row. The site test kills the new coefficients, then the old edge test kills the rest.

Every connected nonclique has a removable vertex missing a site. With a universal vertex, remove an endpoint of a missing edge. Otherwise remove a spanning tree leaf. On an unequal-mass clique of size at least three, remove a vertex outside an unequal pair. One edge is immediate.

\sub{An explicit basis for an equal-mass clique}
Label the sites \(0,\ldots,k\). Extend vectors by zero elsewhere. With \(\mathbf1\) the clique indicator, set
\[
 t=(1+\sqrt{k+1})^{-1},\qquad
 f_i=e_i-te_0+\frac{t-1}{k+1}\mathbf1\quad(1\le i\le k).
\]
These zero-sum vectors are orthonormal since \(kt^2+2t=1\). Give them distinct positive eigenvalues, setting \(K=\sum_i\lambda_i f_if_i^\top\). The weights \(w_{ij}=-mK_{ij}\) realize \(K\) by its zero row sums. Powers \(1,\ldots,k\) recover the squared modal columns by Vandermonde inversion.

Suppress the common factor \(1/m\). The columns \(z\) are \(e_i+e_j\) away from site zero. On \(0j\), \(z_j=(1+t)^2\) and \(z_i=t^2\) otherwise. As \(\sum z_i=2\), each \(z_i(z_i-1)\) is linear in \(zz^\top\). These tests annihilate the first group. On the second they give diagonal \(D=(1+t)^2((1+t)^2-1)\) and off-diagonal \(C=t^2(t^2-1)\). Now \(D>C\) and
\[
 D+(k-1)C=(1+t)(2t^2+5t-1)\ne0.
\]
Indeed equality would give \(k^2-19k+16=0\), of nonsquare discriminant \(297\). This kills the \(0j\) coefficients. Entry \(ij\) isolates each remaining edge.

\leaf{modalreturn}{06 \quad / \quad TESTING A SPRING GRAPH}{A complete return on any graph}

The rank test makes no demand on the frequencies. To arrange an exact return we must still show that varying the actual springs moves all the internal frequencies independently.

\sub{Moving the spectrum}
Use \(T_p(w)=\operatorname{tr}(\mathsf K^p)/p\), \(1\le p<n\). Cyclicity of the trace gives
\[
                    \partial_{w_e}T_p=v_e^\top\mathsf K^{p-1}v_e .
\]
The minor on a spanning tree is a nonzero polynomial. Indeed its \(n-1\) edge vectors are independent by leaf removal. Add them one at a time, leaving unused weights zero. At step \(k\) choose positive old weights with the first \(k-1\) rows independent on the old edges. Set the new weight to zero. The kernel projector has degree at most \(k-1\) in \(\mathsf K\). It gives a combination of the first \(k\) rows vanishing on the old edges and strictly positive on the new edge, which lies outside their span. This also starts the induction at \(k=1\).

Choose positive weights passing both the trace and edge tests. The trace minor forces \(n-1\) distinct positive internal eigenvalues since its rows factor through their powers. Keep both tests valid on a neighborhood. The inverse function theorem on the tree weights puts a neighborhood of \(T(w)\) in the image.

Approximate the positive frequencies by distinct rationals \(a_i/d\) with a common denominator. The resulting traces lie in that image for a close enough approximation. The translation eigenvalue is zero, so Newton's identities recover all \(n-1\) internal eigenvalues from these traces. Finally scale every weight by \((2\pi d/h)^2\). The modes stay fixed, the internal phase returns exactly at \(h\), and the center of mass drifts freely.

\sub{Sharpness with these same modes}
Fix the effective weights just obtained. Set \(s=2r-1\) for two caps and \(s=2r\) for one. On a single edge take the even and odd parts of the binomial assignment on page \pageref{family}, now using weights \(2^{1-s}\binom sj\) on \(s+1\) equally spaced positive nodes. Take the indices with \((-1)^{s-j}<0\) for the reference, giving \(r\) atoms. Copy its profile to every other edge in both models.

For each atom of mass \(c\) at \(a^{-2}\) set \(k=c(w_e+a^2)\) and \(\ell=ca^3/k\). Then \(0<\ell<a\) and \(k-k\ell/a=cw_e\). Both profiles on each edge have unit mass, so these springs alone realize the required linearization.

The first differing moment is \(s\) by the forward difference formula. The force difference is therefore \(O(\|x\|^{2s+3})\) near zero. On a fixed finite time interval the trajectories stay within a constant times the initial norm. Grönwall's inequality transfers the same order to their difference. Thus all phase derivatives through \(2s+2\) agree at every nonnegative duration.

At the prescribed return the input \(v_{f_j}\) is simply \((0,-f_j)\). The test on page \pageref{modalgraph} detects the single differing edge at \(2s+3\), so B1 separates even the singleton reports. The effective weights were chosen before the cap and the marked edge. The same weights therefore work for every \(r\) and every choice of edge. \hfill\(\square\)
\leaf{isofrequency}{06 \quad / \quad AN EXACT COMPARISON}{Same frequencies, different sharp orders}

Take the four unit masses used on page \pageref{exchange}. Give both competitors at most \(r\) active scales per pair. The rings of E2 require degree \(4r+3\) at \(2\pi\). Can the same complete linear return occur when degree \(4r+1\) suffices?

\begin{center}
\includegraphics{isofrequency.pdf}
\end{center}
\vspace{-6pt}
\captionline{Figure 5.}{The edge labels are effective stiffnesses. Both systems return every internal linear state and translate the center of mass by the same free drift. The crossing on the right is not a site. The two orders are worst cases at the indicated reference linearizations.}

\sub{An explicit pair of linearizations}
On the right take three orthonormal columns \(b_i\), \(0\le i\le2\), whose first three entries form the vector \(e_i-\tfrac16\mathbf1\) and whose last entry is \(-1/2\). They are perpendicular to translation. The matrix
\[
                K=9 b_0 b_0^\top+16 b_1 b_1^\top+25 b_2 b_2^\top
\]
has zero row sums and the negatives of the displayed edge weights off the diagonal. Thus the graph realizes the desired frequencies with no added background.

For one spatial axis and each edge \(e\) put \(z_i=(b_i^\top v_e)^2\). The column in the matrix of E5a is the upper triangle of \(zz^\top\). On edges joining two of the first three sites, \(z=e_i+e_j\). On edge \(i3\) its entries are \(16/9\) at \(i\) and \(1/9\) elsewhere. To test independence, apply the three linear functionals
\[
                   M\longmapsto M_{ii}-\sum_{j\ne i}M_{ij}.
\]
They annihilate the first three columns. On the remaining three they give a matrix with diagonal \(224/81\) and off-diagonal \(-16/81\), which is strictly diagonally dominant. The original three columns are independent by their off-diagonal entries. Hence the rank is six.

This proves the lower order on the right by E5a, including its sharpness construction with these weights fixed. On the left the squared mode differences of opposite edges coincide, and E2 realizes the resulting cancellation. The full linear phase maps at the sampling time cannot distinguish even these two different rank behaviors.
\leaf{transport}{06 \quad / \quad STABILITY OF THE PROFILES}{How far can the mass move?}

A scale may split into two nearby ones. We measure the cost of moving the masses along the axis \(u=a^{-2}\) of \eqref{eq:scales}. For probability measures let
\[
 \mathsf W_n(\mu,\nu)^n=\inf_{\pi\in\Pi(\mu,\nu)}
          \int |u-v|^n\dd\pi(u,v),
\]
where \(\Pi\) denotes couplings with the prescribed marginals. Wu and Yang give optimal moment exponents for \(\mathsf W_1\) and use a polynomial tracking the cumulative difference \cite{wu}. When both measures have at most \(r\) atoms, Wei, Mukherjee and Nguyen give a bound in \(\mathsf W_{2r-1}\) on compact sets in arbitrary dimension \cite{wei}. In one dimension, integrating along each transport segment gives a sharp constant.

\result{Theorem E6}{Moment errors and transport}
Let \(\mu,\nu\) be finitely supported probabilities on \([0,R]\), \(R>0\). Suppose \(\mu\) has at most \(r\ge1\) atoms. Take \(n=2r\), or \(n=2r-1\) if \(\nu\) also has at most \(r\) atoms. Put \(\Delta_j=\int t^j\dd(\nu-\mu)(t)\) and \(B_n=\binom{n-1}{\lfloor(n-1)/2\rfloor}\). Then
\begin{equation}
  \boxed{\quad\mathsf W_n(\mu,\nu)^n
     \le B_n\sum_{j=1}^n\binom nj R^{n-j}|\Delta_j|.\quad}
  \label{eq:transport}
\end{equation}
When the lower moments agree this gives \(B_n|\Delta_n|\), with best possible constant for both parities, even on any fixed positive interval of nonzero length.

\pf Match the leftmost remaining nodes, subtracting the smaller mass from both and deleting exhausted nodes. This produces segments \((a,b)\) with nondecreasing sources \(a\) and destinations \(b\). Count \(a\le b\) as rightward. Let \(k\) be the number of runs of one direction. A right-to-left switch requires a strictly new source, and a left-to-right switch requires a strictly new destination. Thus, with \(s,t\) the two support sizes,
\[
        k\le\min(2s,2t,s+t-1).
\]
Indeed the two kinds of switch alternate and their counts are at most \(s-1,t-1\). The same plan will prove the bound for \emph{every} \(n\ge k\).

At a switch put a root at the larger endpoint of the preceding segment. Both endpoints of every later segment lie at or beyond this root, and all earlier endpoints lie at or before it. Pad with zeros to degree \(n-1\). Give the resulting polynomial \(p\) leading sign \(+1\) or \(-1\) so that \(\int_a^b p\ge0\) on every directed segment. For \(u=\min(a,b), v=\max(a,b)\), with \(j\) roots to the left including \(u\), a nontrivial segment gives
\[
 \int_a^b p(x)\dd x\ge\int_u^v(x-u)^j(v-x)^{n-1-j}\dd x
 =\frac{(v-u)^n}{n\binom{n-1}{j}}\ge\frac{(v-u)^n}{nB_n}.
\]
The identity follows by integration by parts. Multiply by matched masses and sum. For the monomial \(x^{j-1}\) the resulting sum of oriented integrals is exactly \(\Delta_j/j\) by the two marginals. Its coefficient in \(p\) has magnitude at most \(\binom{n-1}{j-1}R^{n-j}\). Multiplication by \(nB_n\) gives \eqref{eq:transport}. \hfill\(\square\)

\claim{For a two-scale reference, agreement through moment three gives \(\mathsf W_4^4\le3|\Delta_4|\). If both sides have at most two scales, agreement through moment two already gives \(\mathsf W_3^3\le2|\Delta_3|\).}

\leaf{transportsharp}{06 \quad / \quad STABILITY OF THE PROFILES}{Two clusters give the optimal constant}

\sub{A finite lower bound for every coupling}
Let \(d=n-1\) and \(0\le k\le d\). Take any \(n+1\) increasing nodes \(t_0,\ldots,t_n\) in an interval of width \(W\). Write \(g=t_{k+1}-t_k\). The divided difference
\[
  [t_0,\ldots,t_n]f=\sum_j w_j f(t_j),\qquad
  w_j=\prod_{i\ne j}(t_j-t_i)^{-1},
\]
kills lower powers and takes \(x^n\) to one. Its signs alternate and end positive. Normalize the negative and positive parts by their common mass \(M\) to get \(\mu,\nu\). Their sizes are \(r,r\) for odd \(n\) and \(r,r+1\) for even \(n\). Then \(\Delta_n=1/M\).

Take \(f(t_j)=\mathbf1_{\{j>k\}}\). Every coupling pays at least \(g^n\) per unit of mass crossing this cut. The net crossing is the divided difference divided by \(M\), up to sign. We obtain
\[
 \frac{\mathsf W_n^n}{|\Delta_n|}\ge g^n |[t_0,\ldots,t_n]f|
                       \ge \binom{d}{k}(g/W)^n .
\]
Indeed expand by subtracting the two shorter differences and dividing by the current span. Constant blocks of positive order vanish. Each surviving path ends at the pair \(t_k,t_{k+1}\), deleting \(k\) left and \(d-k\) right endpoints in any order. All paths have sign \((-1)^{d-k}\), and each of their \(n\) denominators is at most \(W\). This proves the bound without differentiating at coalescing nodes. Choose \(k=\lfloor d/2\rfloor\) and take the two groups as close as desired to the opposite ends of the fixed interval. Then \(g/W\to1\), proving sharpness. \hfill\(\square\)

\sub{One measurement per mode when lower terms agree}
In E2 fix a positive lag \(h\). Suppose \(P\) is common and the forces agree below \(d=4r+3\). On each edge the first \(2r\) moments agree by the pair tests. Write \(M_e\) for the common total mass, \(\eta_e\) for the rival excess at index \(2r\), and \(\widehat\mu_e,\widehat\nu_e\) for the normalized measures when \(M_e>0\). Put \(m=d-1\), \(c=|\binom{-1/2}{2r+1}|\). Let \(A\) be the largest absolute reading in \eqref{eq:twomode} with \(b=a\) in any fixed orthonormal eigenbasis of \(P\). With \(l\) from page \pageref{response} and \(\rho_e=\max_a\norm{J_ea}>0\),
\[
 \mathsf W_{2r}(\widehat\mu_e,\widehat\nu_e)^{2r}
 \le \frac{B_{2r}\eta_e}{M_e}
 \le \frac{480B_{2r}A}{19l^3 d c M_e\rho_e^{d+1}}.
\]
Indeed \(\eta_e\ge0\) by \eqref{eq:oneway}. The absolute diagonal reading is \(I_{aa}dc\sum_e\eta_e\norm{J_ea}^{d+1}\), so each summand is controlled separately. This estimate needs no rank condition on \(H_m\) and no lower bound on the spacing of the nodes.

By the power-mean inequality the same bound holds for \(\mathsf W_1^{2r}\). Even for a single edge, the exponent \(1/(2r)\) on the measured discrepancy cannot be increased. The example on page \pageref{stability} gives both this conclusion and its counterpart when errors occur at several orders.

\leaf{stability}{06 \quad / \quad STABILITY OF THE PROFILES}{Errors at several orders at once}

\result{Theorem E7}{Stability at fixed linearization}
In the setting of E2 fix a common \(P\), a lag \(h>0\) and an orthonormal eigenbasis \(\mathcal B\) for which \(H_2,H_4,\ldots,H_{4r}\) in \eqref{eq:rankmode} have full column rank. Bound the nodes above by \(R\) and the total masses above on all edges. On the edge \(e\) of interest bound both masses away from zero. Use \(n=2r\) for a cap of \(r\) scales on the reference alone, or \(n=2r-1\) for that cap on both models.

Let \(\epsilon\) be the largest absolute difference between corresponding entries
\[
  [s^m]\ip b{DQ_h(sa,0)v_b},\qquad
  a,b\in\mathcal B,\quad m=2,4,\ldots,2n+2 .
\]
In the one-sided case at \(m=4r+2\), retain only \(b=a\). Then
\begin{equation}
 \boxed{\quad\mathsf W_n(\widehat\mu_e,\widehat\nu_e)
                    \le C\epsilon^{1/n}.\quad} \label{eq:stability}
\end{equation}
The constant depends only on the stated bounds, dictionary, \(r,P,\mathcal B,h\). The lower nonlinear terms may all differ. Both exponents are optimal even for \(\mathsf W_1\).

\pf Let \(M_j\) collect the raw moments of index \(j\) over the edges. For \(m=2j+2\) group the readings in a column \(\mathcal R_j\). The trajectory equations give
\[
 \mathcal R_j=\binom{-1/2}{j+1}\operatorname{diag}(I_{ab})H_m M_j
                  +\Psi_j(M_0,\ldots,M_{j-1}) .
\]
Here the matrices use the retained rows. Lower trajectory terms solve linear equations with forcing polynomial in earlier terms and moments. Integration against the fixed propagator preserves polynomial dependence. The newest moment enters linearly with precisely the response of Lemma 9. Thus \(\Psi_j\) is polynomial and Lipschitz on the bounded moment box. Through \(j=2r-1\) the displayed matrices have bounded left inverses. Induction gives \(D_{ej}:=M^G_{ej}-M^F_{ej}=O(\epsilon)\) on every edge.

For the remaining one-sided step, square a monic polynomial of degree \(r\) vanishing on the reference nodes of each edge, padding with zeros. Its coefficients are uniformly bounded. Integration against the rival minus the reference therefore gives \(D_{e,2r}\ge-C_0\epsilon\). Subtracting lower terms in the diagonal readings yields
\[
              \sum_e \norm{J_e a}^{4r+4}D_{e,2r}=O(\epsilon).
\]
Each weight is nonnegative and each edge has a positive weight for some \(a\). Hence \(D_{e,2r}=O(\epsilon)\) too. Since \(D_{e0}=O(\epsilon)\) and both masses on the chosen edge are bounded below, normalization preserves the error order. Now E6 gives \eqref{eq:stability}.

For sharpness take the normalized negative and positive parts of \((-1)^{n-j}\binom nj\) on \(n+1\) consecutive nodes spaced by \(\delta\) on one edge, keeping all others fixed. Keep both backgrounds equal to \(P\). Realize mass \(w\) at node \(a^{-2}\) by taking \(\ell=a,\ k=wa^2\). The bond contributes zero to the linearization. The first differing moment has index \(n\) and gap \(2^{1-n}n!\delta^n\) by finite differences. Thus \(\epsilon\) is a positive constant times \(\delta^n\), while the two supports are at least \(\delta\) apart. \hfill\(\square\)

\textbf{Graph version.} Under E5a with full column rank, use the two position modes on page \pageref{modalgraph} with \(q=j+1\). The lower terms are still Lipschitz. Each fixed \(a\) gives \(B\) applied to \((z_{ae}^j D_{ej})_e\) after correction and division by known factors. A left inverse and a choice of \(a\) for each edge give the same induction. Only diagonal readings are needed in the last one-sided step. The estimate concerns coefficient errors at fixed \(P\). Noise in raw reports is a separate problem.

\leaf{stabilityconstants}{06 \quad / \quad STABILITY OF THE PROFILES}{Explicit constants for the triangular system}

The bounds in E7 can be calculated once the response matrices and lower-order errors are controlled. Here is a finite version that separates the mechanical estimates from the inversion. Write \(n\) for the highest moment index and \(D_j\) for the vector of raw moment differences at order \(j\). At each ordinary step suppose
\[
 \|\mathcal M_jD_j+F_j\|_\infty\le\epsilon,\quad
 \mathcal B_j\mathcal M_j=I,\quad \|\mathcal B_j\|_\infty\le L,\quad
 \|F_j\|_\infty\le K\max_{k<j}\|D_k\|_\infty .
\]
The maximum over an empty set is zero. Use the maximum row-sum norm on matrices. Put \(g_0=0,\ g_{j+1}=g_j+L(1+Kg_j)\). Induction gives \(\|D_k\|_\infty\le g_j\epsilon\) for \(k<j\). With caps on both sides take \(C=g_{n+1}\) below.

\sub{One cap and only one last row}
Use ordinary steps through \(n-1\). Suppose the remaining corrected reading is bounded above by \(A\epsilon\), with weights \(w_f\ge0\) and \(w_e>0\) for the chosen edge. Put
\[
    b=((1+R)^n-1)g_n,\qquad
    C=\max\left\{g_n,b,\frac{A+b\sum_f w_f}{w_e}-b\right\}.
\]
The sum of absolute nonleading coefficients of the squared polynomial in E7 is at most \((1+R)^n-1\) by multiplying out its \(n\) factors. Thus \(D_{f,n}\ge-b\epsilon\) on every edge. Bound the single nonnegative contribution \(w_e(D_{e,n}+b\epsilon)\) by the entire shifted row. This gives \(|D_{e,j}|\le C\epsilon\) for all \(j\le n\).

\sub{After mass normalization}
Assume the reference mass is positive and the rival mass is at least \(m_*>0\) on edge \(e\). Subtracting the normalized moments gives the bound \((1+R^j)C\epsilon/m_*\) at index \(j\), since the normalized reference moment is at most \(R^j\). Inserting this in E6 yields
\[
 \boxed{\quad \mathsf W_n^n\le
    \frac{B_n C\epsilon}{m_*}
       \sum_{j=1}^{n}\binom nj R^{n-j}(1+R^j).\quad}
\]
The left inverse and Lipschitz estimates enter as hypotheses of this calculation. They do not follow from the moment problem itself.
\leaf{triangle}{07 \quad / \quad WHERE CYCLE RECOVERY FAILS}{A triangle with a zero linear response}

\result{Example 2}{A change of spring law inside the graph}
For three scalar unit masses in their center-of-mass frame put
\[
   (q_1,q_2,q_3)=\frac{u}{\sqrt 2}(1,-1,0)+\frac{v}{\sqrt 6}(1,1,-2).
\]
These coordinates preserve the kinetic metric. Place the active spring on \(12\) with \(a_{12}=1\), and harmonic springs on \(13,23\). Compare the following assignments.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
 & \(k_{12}\)&\(\ell_{12}\)& \(k_{13}=k_{23}\)& \(\nu\)\\
\midrule
First & \(4\)&\(5/4\)&\(3\)&3\\
Second & \(4/3\)&\(15/4\)&\(25/3\)&5\\
\bottomrule
\end{tabular}
\end{center}

Expanding \eqref{eq:spring} gives, up to an additive constant,
\[
          U_\nu(u,v)=\tfrac{11}{2}u^2+\tfrac{\nu^2}{2}v^2
                                          -5\sqrt{1+2u^2}.
\]
The nonlinear motion is identical in the two systems. In the \(v\) coordinate both phase maps act at \(\pi\) by \((v,\dot v)\mapsto(-v,-\dot v)\). Thus every launch has the same time-\(\pi\) phase output. The force difference is \((0,16v)\) and ranges over all of \(W\), precisely the \(v\)-axis. In this example a rival on the \emph{same} graph already realizes every allowed direction. There is no disjoint edge to isolate \(12\) in \eqref{eq:two}.

\sub{What the linearization misses}
The linear frequencies at the origin are \(1,\nu\). In both systems \(D_pQ_\pi(0,0)=0\). Yet a pure \(u\)-velocity \(s\) yields
\begin{equation}
            u(\pi)=s^3 g(s),\qquad g(0)=-15\pi/4 ,
            \label{eq:tri}
\end{equation}
where \(g\) extends continuously through zero. Indeed \(u''=-u-10u^3+O(u^5)\). In \eqref{eq:quartic} use \(w(t)=\sin t\) and \(w'(\pi)=-1\). The right side is \(10\int_0^\pi\sin^4t\dd t=15\pi/4\).

Within either system, \(v(\pi)\) is independent of the launch velocity. The cubic test distinguishes the \(u\) direction from the \(v\) direction. It gives identical results for the two spring assignments.

\leaf{harmonic}{07 \quad / \quad WHERE CYCLE RECOVERY FAILS}{One invisible stiffness change}

\result{Example 3}{An exact schedule threshold}
Take a four-cycle of unit masses with zero rest parameters. Compare the two stiffness vectors
\[
       k=(1/2,12,1/2,12),\qquad
       \widehat k=(33/2,12,1/2,12).
\]
Only edge \(0\) changes. The full phase maps agree at \(\pi\) and every integer multiple of \(\pi\). More generally the first network determines \emph{all} its edge laws among all rivals on the same graph with \(g_i(0)=0\) and conservative assembled force, allowing any rival schedule, exactly when
\begin{equation}
                        L\not\subseteq\pi\zz .
                        \label{eq:square}
\end{equation}
Take \(Y\ne0\) as in D1.

\pf For weights \((a,b,c,b)\) the translation is free and the mode \((1,1,-1,-1)\) has squared frequency \(2b\). On the remaining sector \((r,-r,s,-s)\) the positive stiffness matrix is
\[
                 \begin{pmatrix}2a+b& b\\ b&2c+b\end{pmatrix}.
\]
Its eigenvalues are \(1,25\) for \(k\), and \(9,49\) for \(\widehat k\). At \(\pi\) the whole sector changes sign in both systems. The other two sectors are unchanged between systems. This proves failure whenever the schedule lies in \(\pi\zz\).

For the converse take \(t\in L\) with \(\sin t\ne0\). The reference mode \((1,-1,-1,1)\) of frequency 1 is perpendicular to \(W\). Its differences across edges are \((2,0,-2,0)\). Projecting the total discrepancy onto this mode gives zero by Theorem A. Vary edge 0 while compensating on edge 1 by \eqref{eq:arc}. This isolates the discrepancy on edge 0, which must vanish. The same argument settles edge 2.

At least one of \(\sin(5t)\) and \(\sin(\sqrt{24}\,t)\) is nonzero, since their frequencies have irrational ratio and \(t\ne0\). The corresponding reference mode is \((1,-1,1,-1)\) or \((1,1,-1,-1)\). Either has nonzero difference on each remaining edge. Vary each separately, compensating on the now known edge 0. Projection recovers its law as well. All the sign vectors can be multiplied by arbitrary vectors in \(Y\). \hfill\(\square\)

Thus a positive-rest edge in D2 removes an obstruction that survives positivity of every stiffness and full knowledge of the incidence graph.

\leaf{branch}{07 \quad / \quad WHERE CYCLE RECOVERY FAILS}{A connected graph of overlapping rings}

\result{Example 4}{Four changes away from the active bond}
Take the complete bipartite graph \(K_{3,3}\) on unit masses, with site sets \(u,r,s\) and \(v,p,q\). Every site has degree three. There are no triangles. Start with stiffness \(k=1369/3\) on all nine edges. Only \(uv\) has positive rest parameter, with \(\ell_{uv}=2,\ a_{uv}=1\). The rival retains that bond unchanged and adds the following matrix of stiffness increments.
\begin{equation}
          \begin{array}{c|rrr}
                   &v&p&q\\\hline
               u&0&0&0\\
               r&0&420&-420\\
               s&0&-420&420
          \end{array}
          \label{eq:remote}
\end{equation}
The altered stiffnesses are \(2629/3\) and \(109/3\), both positive. The change is confined to a four-cycle disjoint from \(uv\). All edge laws vanish at zero.

\pf Denote the magnitude of the change by \(\delta\). Define the pair differences \(d_L=x_r-x_s,\ d_R=x_p-x_q\) and the combinations \(P_\pm=(d_L\pm d_R)/2\). The row and column sums in \eqref{eq:remote} vanish. The forces on the two averages \((x_r+x_s)/2,(x_p+x_q)/2\) and on \(x_u,x_v\) are independent of both differences and are identical between models. Direct subtraction of the site equations gives
\[
   d_L''=-3k\,d_L+2\delta\,d_R,\qquad
   d_R''=-3k\,d_R+2\delta\,d_L,\qquad
   P_\pm''=-(3k\mp2\delta)P_\pm .
\]
In the first network the frequencies are \(37,37\). In the second they are \(23,47\). Every internal difference thus has the same position and velocity sign at every integer multiple of \(\pi\). These differences and the common coordinates reconstruct all sites.

Conversely the stiffness change has nonzero components in both altered sectors. Theorem A applied to the altered reference forces \(\sin(23t)=\sin(47t)=0\) at each sampled time if the surveys agree on a common schedule. Since \(47-2\cdot23=1\), this means \(t\in\pi\zz\). \hfill\(\square\)

For any prescribed nonzero lag \(h\), multiply the off-anchor \(k\) and \(\delta\) by \((\pi/h)^2\). The same calculation works with any fixed active anchor and gives exact agreement precisely for common schedules in \(h\zz\). The pair depends on \(h\). Being connected, triangle-free and incident to one active edge somewhere in the graph does not extend D2 to arbitrary ring systems.

\leaf{refresh}{08 \quad / \quad REPEATED LAUNCHES}{The same space controls accessibility}

Suppose one can choose a new velocity after each leg of fixed duration \(h>0\), retaining the previous endpoint as the next initial position. Here velocities are unconstrained. This deterministic question is distinct from sampling a velocity with some prescribed probability.

\result{Theorem F}{Finite routes}
For the analytic network \eqref{eq:split} the following are equivalent.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item The survey at the single time \(h\) determines the total force against unrestricted differentiable rival potentials and schedules.
\item \(W_{\{h\}}=0\).
\item From any specified position one can reach every position in finitely many legs.
\end{enumerate}
If \(W_{\{h\}}\ne0\), even the closure of the reachable set from a fixed point has empty interior. Otherwise every sufficiently large number of legs works uniformly for the pairs in any fixed compact subset of \(X\times X\).

\pf The first equivalence is Theorem A. A surviving mode with unit direction \(d\) confines every route from \(x\) to the closed set \(\ip d y=\pm\ip d x\). For the converse write \(\Phi_h=(Q,V)\) and \(B=D_pQ\). At a fixed \(x\) the spaces \(\im B(x,p)^*\), even with \(p\) restricted to any open ball, together span \(X\). Otherwise a nonzero common normal \(d\) satisfies \(B(x,p)d=0\) there. Analyticity extends this to all \(p\). The endpoint is constant along the corresponding velocity lines, contradicting Theorem A's linear tests and Lemma 3.

Consider a two-leg return with a correction \(a\) to the reversed velocity,
\[
                   T_{p,a}(y)=Q\big(Q(y,p),-V(y,p)+a\big).
\]
For \(a=0\) it is the identity. Its \(a\) derivative at \((x,0)\) is \(B(Q(x,p),-V(x,p))=B(x,p)^*\) by symplecticity and reversal. Choose at most \(\dim X\) velocities spanning by these images. In the composition of the returns at zero corrections, each correction contributes its own columns unchanged. The derivative is onto, so a neighborhood of \(x\) is reachable by a fixed even number of legs.

Finite even reachability is an equivalence relation by reversal. Its classes are open, hence there is just one by connectedness. To obtain an odd length, reach a predecessor of the target by an even route. Reversing a single leg supplies such a predecessor. Out-and-back pairs pad either parity. Local even routes at both ends extend a length threshold to a neighborhood of each endpoint pair. A finite subcover gives uniformity on compact sets. \hfill\(\square\)
\leaf{compression}{08 \quad / \quad THE DATA OF THE INVERSE PROBLEM}{The whole survey from two sets}

Can a survey be reconstructed after discarding the cost of every individual trip? We give a reduction using only operations on the closed reports. A link \(x\to y\) means that the budget section at \((x,y)\) is nonempty. Use finite chains of links, allowing a chain of length zero. Form
\[
 \begin{aligned}
 \mathcal P &=
  \left\{\left(x_m,\sum_{j=1}^m[c(x_{j-1},x_j)-c(x_j,x_{j-1})]\right)
                 :0=x_0\to\cdots\to x_m\right\},\\
 \mathcal A &=\{x:\text{there is a chain from }x\text{ to }-x\}.
 \end{aligned}
\]
No common budget constrains a chain. Each \(c\) is the section infimum of Lemma 1.

\result{Theorem G}{A complete invariant from routes}
For two analytic systems of the form \eqref{eq:split} on the same schedule containing a nonzero time,
\[
 \boxed{\quad\obs_L(F)=\obs_L(G)
    \quad\Longleftrightarrow\quad
    \mathcal P_F=\mathcal P_G\ \text{ and }\ \mathcal A_F=\mathcal A_G.\quad}
\]
More precisely, writing \(Z=W^\perp\),
\[
   \mathcal P=\{(z,U(z)-U(0)):z\in Z\},\qquad
   \mathcal A= Z\oplus W_- .
\]

\pf The variable-duration route theorem in \hyperref[sup-routes]{Section S3} gives the exact set reachable by actual trips,
\[
   \mathcal R(x)=(x+Z)\ \cup\ (x-2\Pi_{W_-}x+Z).
\]
This relation is closed in the \emph{joint} pair of endpoints. Thus every link from the closed reports still satisfies it. Conversely actual trips are links. Since actual routes concatenate, the two definitions give identical reachable sets.

From zero we reach precisely \(Z\). By Lemma 1 each summand in \(\mathcal P\) is a difference of potential values, so the sum is independent of the route. The formula for \(\mathcal R(x)\) also gives \(-x\in\mathcal R(x)\) exactly when \(\Pi_{W_+}x=0\). These observations prove the two identities.

The domain of \(\mathcal P\) determines \(Z\), hence \(W\). We recover \(W_-=\mathcal A\cap W\). The negative gradient on \(Z\) of the recorded function is \(F|_Z\), and decoupling gives \(\Pi_ZF(x)=F(\Pi_Zx)\). We now have all three entries in \eqref{eq:triple}. The converse is immediate since both sets were constructed from the survey. \hfill\(\square\)

\claim{Only routes from zero require cost differences. All that remains of the other components is the answer to a reachability question about antipodes.}

\sub{Both sets carry information}
At time \(\pi\), frequencies \(1\) and \(2\) have the same origin record \(\{(0,0)\}\). Only the first can send a nonzero \(x\) to \(-x\). At the same time free motion and frequency \(1/2\) both reach every antipode. Their origin graphs are \(c=0\) and \(c=x^2/8\), respectively. If the common schedule is removed, two different free-flight durations give identical \(\mathcal P,\mathcal A\) but different budgets.

\leaf{finiteSigns}{08 \quad / \quad THE DATA OF THE INVERSE PROBLEM}{How many starts reveal the sign?}

The origin record already determines \(Z\) and \(W\). To finish the experiment one could ask about routes to all antipodes. There is a finite alternative. For a chosen start \(x\) let
\[
 D(x)=\{\Pi_W(x-y):(x,y,0)\in\obs_L(F)\}.
\]
This is one section of the \emph{closed} survey. A launch from rest contributes because it satisfies every strictly positive budget. Write \(P_-=\Pi_{W_-}\).

\result{Theorem G1}{An optimal test for the missing sign}
Under the hypotheses of G, every \(x\) satisfies
\[
          \{2P_-x\}\ \subseteq\ D(x)\ \subseteq\ \{0,2P_-x\}.
\]
For any set \(B\) whose span contains \(W\),
\[
    \boxed{\quad W_-=\operatorname{span}\bigcup_{x\in B}D(x).\quad}
\]
In particular, after recording \(\mathcal P\), a basis of \(W\) suffices. In the worst case \(W=X\) every nonspanning set fails, even if the unprojected zero-budget sections are supplied.

\pf A zero-budget report is a link. Project the route formula on page \pageref{compression} onto \(W\) to obtain the upper inclusion, including all joint limit points. If a sampled time reverses any invisible mode it reverses the whole sign-changing block. Use that time from rest. The resulting ticket belongs to the closed survey by decreasing strictly positive budgets to zero. It gives \(2P_-x\). When there is no such time any sampled time from rest gives zero. Now take spans and use \(P_-W=W_-\).

For the lower bound use the single time \(\pi\). Let \(d\) be a unit vector perpendicular to every queried start. Take frequency \(2\) throughout in the first system. Give the second system frequency \(1\) on the line through \(d\) and \(2\) on its orthogonal complement. The only destination in the first system is \(x\), and in the second it is
\[
                        x-2\ip d x d .
\]
Every launch gives these continuous endpoint maps. They agree on all the queried starts, and both origin records are \(\{(0,0)\}\). Their reports differ at \(d\). \hfill\(\square\)

\sub{What a single section tells us}
Keep the vector of largest norm in each \(D(x)\) and divide it by two. The result is exactly \(P_-x\), even when the only vector is zero. Thus a basis gives the matrix of an orthogonal projection column by column. The same lower bound holds for deterministic adaptive queries. Run them on the first system and choose \(d\) perpendicular to the resulting list. Every answer, and hence each subsequent choice, is unchanged.

\claim{The count applies to the second stage. Forming the origin record can require infinitely many observations. Each start returns a whole section of possible endpoints.}

\leaf{finitetimes}{08 \quad / \quad THE DATA OF THE INVERSE PROBLEM}{A finite set of times decides the whole schedule}

Fix the reference \(F\). Say that \(S\subseteq L\) \emph{decides} \(L\) if the following equivalence holds for every complete \(C^1\) conservative rival \(G\),
\[
 \obs_S(F)=\obs_S(G)\quad\Longleftrightarrow\quad\obs_L(F)=\obs_L(G).
\]
The test uses the smaller schedule on both sides. Its choice may depend on the reference, never on the rival. Write \(W(S)\) for the invisible space with times \(S\), taking \(W(\varnothing)=X\) and \(W(\{0\})=X\).

\result{Theorem G2}{Finite determination and its two regimes}
Some finite subset decides \(L\) and may be chosen to contain any prescribed nonzero \(h\in L\).
\begin{itemize}
\setlength{\itemsep}{2pt}
\item If \(W(L)=0\), at most \(\dim X\) lags suffice without prescribing \(h\). Starting with \(h\), at most \(\dim W(\{h\})\) further lags suffice.
\item If \(W(L)\ne0\), finitely many lags generate the whole time group. There is no uniform bound on the number needed, even for a fixed one-dimensional reference.
\end{itemize}

\pf The implication from the larger survey to any subset follows from B1. For the converse first suppose \(W(L)=0\). Starting from the empty set or \(\{h\}\), add a lag whenever \(W(S)\ne0\) at which some current invisible direction fails its test. Such a lag exists. By uniqueness of the linear impulse response the joint kernel is the intersection of the individual kernels. Each addition therefore lowers dimension. Once the space is zero, A forces equality of the fields.

If an invisible mode survives, all sampled times lie in \((\pi/\omega)\mathbb Z\) for its frequency \(\omega\). The additive group generated by \(L\) is cyclic and closed. A generator is an integer combination of a finite subset, which decides by B1. Including \(h\) preserves this property.

For any \(m\ge1\) take distinct odd primes \(p_1,\dots,p_m\) and use the times
\[
                  t_i=2\pi\prod_{j\ne i}p_j .
\]
The unit oscillator has identity phase at all of them. Frequency \(1/p_i\) matches every time except \(t_i\), where its sine is nonzero. Thus every lag is essential. \hfill\(\square\)

\result{Corollary G3}{Only one nonlinear measurement time}
In E2 choose any such finite deciding set containing \(h\). Compare \(\mathcal J_{4r+3}\) only at \(|h|\) and the full first position differential at the other selected absolute times. This is equivalent to equality of the entire reports. The same reduction holds in E4 with order \(2n+3\). This test uses labelled derivatives. Extracting them from finitely many unlabelled tickets is a different problem.

\pf At \(|h|\) the derivative test gives the singleton survey. By B2 the two systems agree on the visible factor for that time and have the same complementary space. On that complement both flows are linear at \emph{all} times. Thus equality of the remaining first differentials gives equality of the position maps for every selected time. Use reversal for negative times and G2 to finish. The converse follows from B1. \hfill\(\square\)

\leaf{architecture}{08 \quad / \quad THE DATA OF THE INVERSE PROBLEM}{How timing, geometry and moments fit together}

\begin{center}
\includegraphics{architecture.pdf}
\end{center}
\captionline{Figure 6.}{Each arrow means equivalence of equality tests for analytic split systems on a common schedule with a nonzero time. Here \(Z=W^\perp\). The lower and right descriptions use the underlying fields. The upper right description is obtained directly from the reports.}

\sub{What the three subspaces remember}
On \(Z=W^\perp\) the data specify the entire continuous force. On \(W_+\) every sampled phase map is the identity. On \(W_-\) the only extra motion is simultaneous reversal. A change of oscillator frequency inside a sign block can leave all observations fixed. If the clock is unknown, B5 recovers the absolute duration set under its activity, compactness and empty-interior assumptions. For general unknown schedules the equivalences in the figure need not hold.

\sub{Why edge and scale information behave differently}
The graph fixes which changes of force are physically available. The projected points on page \pageref{forest} turn this question into equilibrium equations. Even a large \(W\) can leave the graph without any admissible stress. Conversely a surviving stress must still respect the signs and frequencies.

Positive scale profiles create a second constraint. The moment of index \(j\) first enters the force at degree \(2j+3\). A reversed impulse squares the response kernel and prevents a complete linear return from erasing a discrepancy of one sign. A reference with \(r\) nodes provides that sign at \(j=2r\). A rank test can instead separate signed edge changes at \(j=2r-1\) when both sides have the cap. This accounts for the two orders in E2 and E5.

\sub{What the extremizers measure}
On the square, opposite edges cancel a signed disagreement at the lower order. The coefficient pair on page \pageref{envelope} retains its order even after removal of an unknown common amplitude. For transport, the same alternating weights that obstruct a lower-degree sign test concentrate across one empty gap and produce the binomial constant. These statements concern exact derivatives or moment errors, with no inference of a noise rate for raw reports.
\leaf{precedent}{09 \quad / \quad PRIOR WORK}{The mechanical and inverse precedents}

\sub{The role of a rest parameter}
The distinction between zero initial spring length and a finite rest length predates modern inverse problems. LaCoste describes the zero-length limit in seismograph design \cite{lacoste}. Mickens' stretched-wire oscillator \cite{mickens} already has the scalar law \eqref{eq:spring} in tension. For half-spacing \(d\) and unstretched half-length \(l\), its transverse force is \(-2kx(1-l/\sqrt{d^2+x^2})\). Two symmetric inclined springs that also allow compression give Cao and coauthors' smooth oscillator \cite{cao}. With their transverse offset as \(a\) and the factor of two included in \(k\), the variable effective length is exactly \(\sqrt{a^2+z^2}\).

Elastic network models of molecular motion often use a different choice. Tirion's distance springs have their minima at native interatomic distances \cite{tirion}. Choosing \(\ell>0\) in \eqref{eq:spring} alone supplies no comparable geometric guarantee. The present work concerns the role of that parameter in an inverse experiment. It supplies a bounded residual with a definite sign at high speeds and a quartic form with a definite sign at low speeds.

\sub{Endpoints, reversibility and aliasing}
Sets reachable at a prescribed launch speed are classical objects in mechanics \cite{richard}. For quadratic systems a singular block from initial velocity to final position restricts possible endpoints at a fixed time. Horie, Miyazaki and Tsutsui describe this geometry in their treatment of caustics \cite{horie}. Cancellations at particular integration times also occur in Hamiltonian sampling \cite{mack,bourabee}.

The algebra of \eqref{eq:cost} has close predecessors. Cirillo, Nardi and Spitoni derive the same difference relation for directed transition costs from low-temperature reversibility \cite{cirillo}. Mönkkönen recovers differences of a primitive from antisymmetric boundary distances \cite{monk}. The shear in \eqref{eq:shear} is the equivariance of a Hamiltonian vector field under a symplectic transformation preserving its Hamiltonian \cite{marsden}. The argument here begins with the closed epigraph of an initial kinetic cost. It uses equality of that epigraph to constrain a proposed field difference at every launch.

Sampling ambiguity for generators is well established. Kalman discusses observability loss under periodic sampling \cite{kalman}, and Zeng and coauthors give nonlinear sampling criteria via Koopman operators \cite{zeng}. Ni, Zhao and Hu construct different Hamiltonians for a discrete symplectic update \cite{ni}. Our unknowns have the same velocity law \(\dot q=p\) and a fixed kinetic metric. Time labels have been pooled. Recovering the sampled phase maps under these restrictions is a separate question from choosing a continuous generator for an already known map.

\leaf{range}{09 \quad / \quad PRIOR WORK}{How far a 1978 theorem already reaches}

The closest overlap with the geometric part of Theorem A comes from nonlinear boundary value problems at resonance. Lazer and Leach gave an early periodic oscillator criterion \cite{leach}. Amster's shooting proof uses initial slopes of both signs, a bounded correction to a sinusoid and a terminal projection \cite{amster}. Those ingredients of Lemma 3 have clear precedent.

\sub{An independent route through the unrestricted endpoint set}
The systems result of Brézis and Nirenberg \cite{bn}, §III.4, equations (3.40)–(3.42), has a strong consequence for our model. We outline the reduction to locate the overlap. This comparison uses an external theorem. The Lean proof of A uses the direct estimate on page \pageref{probe}.

Fix \(h>0\), \(K=\ker S(h)\) for the linear impulse response in Lemma 3 and \(W_h=W_{\{h\}}\). For \(d\in K\) set
\[
 \lambda(d)=\ip d x-\ip{C(h)d}y,\qquad
 \rho(d)=\int_0^h\sum_e b_e\norm{J_e S(t)d}\dd t .
\]
Then \(\ker(\rho|_K)=W_h\). A genuine arrival at \(y\) from \(x\), with no speed cap, implies \(\lambda=0\) on \(W_h\) and \(|\lambda(d)|<\rho(d)\) for nonzero \(d\in K\cap W_h^\perp\). The Wronskian in Lemma 3 gives this directly, since each normalized bond vector has norm strictly less than one.

For sufficiency remove the decoupled \(W_h\) coordinates. On the complement lift the endpoint conditions by the affine path \(z\) and write \(q=z+u\). The Dirichlet equation is
\[
            (-\partial_t^2+A)u+R(z+u)=z''-Az,\qquad u(0)=u(h)=0 .
\]
The sine basis gives the self-adjoint linear part finite kernel and compact inverse on its range. The kernel functions are \(S(t)d\) for \(d\in K\cap W_h^\perp\). Boundedness supplies (3.40). The recession pairing in (3.41) at \(\xi\) equals \(\sum_e b_e\norm{J_e\xi}\). Integration by parts gives \(\lambda(d)\) for the right-hand side pairing. The strict interior test (3.42) gives solvability.

Thus the uncapped destinations contain a relative neighborhood of each arrival along \(W_h^\perp\). Every position is an arrival for some start. By \eqref{eq:potential} the potential offset is constant along those neighborhoods, forcing \(F-G\in W_h\). This recovers the inverse inclusion after intersecting over lags. The theorem of 1978 supplies the solvability step. The reduction leaves the shape of a finite-budget slice undetermined.

\leaf{networkhistory}{09 \quad / \quad PRIOR WORK}{The graph and the number of observations}

\sub{What standard network theory supplies}
The largest invariant subspace annihilated by a family of linear outputs is familiar in observability theory. Koerts and coauthors use related spectral tests for mass–spring systems with damped and undamped nodes \cite{koerts}. Here the outputs \(J_e\) arise from the nonlinear terms, although no edge displacement is supplied as a separate measurement.

Draper and coauthors study inverse problems on graphs with known masses using boundary response at an operating frequency \cite{draper}. Anwer, Riess and Hale explicitly identify nonuniqueness from a constant force in the kernel of the adjoint incidence operator for nonlinear diffusion \cite{anwer}. This is the same circulation ambiguity that requires centering in D2.

The static calculation in Lemma 4 has a short alternative in electrical network theory \cite{ronell}. For \(D=-A=J^*\operatorname{diag}(k_i)J\) on a single cycle, the transfer formula for \(i\ne a\), with \(r_i=1/k_i\), reads
\[
             J_a D^\dagger J_i^*=
                      -\frac{r_a r_i}{\sum_j r_j} I .
\]
Indeed the edge currents for \(Dw=J_i^*z\) consist of \(z\) on edge \(i\) plus a common circulation. The sum of the voltage drops is zero, fixing that circulation. If \(J_i^*z\in W\), invariance under \(D\) and hence under its pseudoinverse puts \(D^\dagger J_i^*z\in W\). The left side must annihilate \(z\), which forces \(z=0\). The graph step is therefore a short deduction once the dynamical restriction from A is available.

\sub{Why the finite bound is qualified}
Sontag's theorem for analytic experiments \cite{sontag} gives an especially relevant comparison. For one connected analytic input family with displacement \(y(u)-x\) spanning an \(r\)-dimensional space, consider
\[
       \ip d{y(u)-x}\left(\ip d{y(u)-x}-a\right).
\]
After projecting \(d\) onto the span, normalize the pair \((d,a)\) to the unit sphere of dimension \(r\). A fixed zero response is achieved by \((0,1)\). Sontag's fixed-target result gives \(r+1\) generic inputs for this comparison. There can be a sharper bound in that setting. In C2 there may be arbitrarily many disconnected launch families. A pattern can vanish identically on some families while failing on others. The isolated axes in C3 exploit precisely that possibility.

\leaf{jetprior}{09 \quad / \quad PRIOR WORK}{What is distinctive about order seven?}

\sub{A delayed difference has a history}
Zhang writes the embedding equation for a time map and its generating field \cite{zhang}. Cima, Gasull and Mañosa \cite{cima} study a finite-order embedding problem for planar time maps and show how coefficients left free by resonance can enter equations at higher degrees. The use of Taylor coefficients of a sampled map in mechanical identification also has precedent in the work of Szalai, Ehrhardt and Haller \cite{szalai}.

Ribón's analysis of weak resonances \cite{ribon} gives a particularly important check on priority. A nonzero bracket of homogeneous vector fields of degrees \(r,s\) has degree \(r+s-1\). Ribón gives a degree-seven example involving two quartic fields. The same count gives \(5+3-1=7\) for a quintic discrepancy and a cubic correction. Both estimates in \eqref{eq:cancel} realize the latter count, as \(2+5\) and \(4+3\). A cancellation through degree six is plausible on general grounds. That count cannot guarantee survival of the seventh term.

The frequency pattern also has a precedent. Bruggeman and Verhulst \cite{bruggeman} obtain squared frequencies \(2(1+a),2,2a,0\) in a periodic four-particle chain with alternating masses. At \(a=9/16\), multiplying by eight gives \(25,16,9,0\). Our examples use equal masses and alternating linear stiffnesses. In E2 only the leading force difference needs to change sign under the half step.

\sub{The inverse step}
A change of variables in an embedding problem need not preserve the kinetic law, the common site coordinates or the pair potentials. Here the force difference enters a fixed symplectic identity through a vertical field. Its own leading coefficient supplies the test direction. The quartic sign in \eqref{eq:quartic} makes the test decisive even at a singular return. We obtain a uniform upper bound in this family and a labelled cycle attaining it in the final position. No logarithm of the time map is chosen.

The phrase “position only” also occurs in statistical learning. For example Cheng \cite{cheng} differentiates splines fitted to time series to train a potential model. Our input in E consists of exact derivatives of final position with respect to controlled launches at fixed durations. We require no time series. Conversely the theorem supplies no method for estimating those derivatives from an uncontrolled record.

\sub{Returning to accessibility}
Schütte \cite{schutte} proposes a rank test after several momentum refreshments. Cancès, Legoll and Stoltz \cite{cances} give an oscillator obstruction and a prescribed-endpoint argument under other potential hypotheses. Chotard and Auger \cite{chotard} develop rank criteria for deterministic controls underlying Markov chains.

The 1978 reduction on page \pageref{range} already gives local reachability in two legs when \(W_h=0\). Reverse a trip ending at \(x\), then launch from its start to any point near \(x\). Theorem F links reachability to force identification and constructs a full-rank composition directly. It makes no ergodicity claim.
\leaf{discussion}{10 \quad / \quad DISCUSSION}{Which distinctions affect an answer?}

Consider two quantities in this inverse problem. One is a motion at specified times. The other is the law that generated it. In the present model the closed kinetic-budget reports, with the launch velocities and individual sampling times discarded, determine the first quantity on a common schedule. A residual ambiguity in the second quantity has to survive three different restrictions.

\begin{enumerate}
\setlength{\itemsep}{3pt}
\item \textbf{Timing.} The mode must return with zero sine at every sampled time. The half-period parities constrain which return another system can substitute.
\item \textbf{Bond response.} Its entire linear path must leave every active displacement fixed. The large-launch and small-launch arguments detect the same failure of this condition, through a bounded force correction and a positive quartic form respectively.
\item \textbf{Incidence.} The proposed force change must be produced by the permitted bonds. An unrestricted conservative rival can change a frequency in \(W\). A competitor on a single cycle can be unable to do so even when \(W\ne0\).
\end{enumerate}

B2 and D1 give equivalences on a common schedule. B5 recovers an unknown closed duration set under its gap and boundedness hypotheses. For arbitrary schedules the containment in A is necessary. It need not suffice to accept a particular rival.

\sub{Force recovery and prediction}
If the observation determines only the sampled phase maps, a question about an intermediate crossing can still have different answers. The unit and triple-frequency oscillators at \(\pi\) provide the simplest illustration. From \(x=1,p=0\), their first zeros occur at \(\pi/2\) and \(\pi/6\). Conversely determining the force does not reconstruct the individual launch velocity behind one observed trip. One still has to specify an initial state or a probability law to predict an individual trajectory or an ensemble.

\sub{Why identical linear returns need different orders}
In E2 a squared polynomial gives the last moment discrepancy a common sign on every bond. It then suffices to test one mode at a time. In E5a pairs of modes separate signed discrepancies through a matrix of squared edge extensions. Figure 5 shows why the frequencies alone cannot predict the order. The two networks have identical internal frequencies and the same full linear time map. Their modes distribute motion differently across the edges.

The distinction survives at arbitrary profile counts. On a generic graph with both supports bounded it costs \(4r+1\) derivatives to separate all profiles. With one bound only, a single edge can already require \(4r+3\). The four-cycle achieves that greater cost even with both supports bounded. Without any restriction on the profiles or their changes of sign there is no uniform finite order.

\leaf{limits}{10 \quad / \quad DISCUSSION}{Chemical scope and limitations}

\sub{Where the model is faithful}
The incidence and mass formulas are exact Newtonian mechanics for the stated springs. The model retains all spatial components of every bond. Assignments can differ across labels, and observation of the whole labelled configuration makes those differences meaningful. Reflection identifies the first two assignments on page \pageref{exchange}. The examples on page \pageref{family} have distinct multisets of scales and survive relabelling. Our measurements still retain site labels.

A stiffness, a rest parameter, a preferred separation of one isolated bond and an equilibrium separation in the complete network are different quantities. The equilibrium on page \pageref{localring} separates all four notions. At large speed a positive-rest edge contributes to \eqref{eq:signal} when \(J_e w\not\equiv0\). At small amplitude its strength in \eqref{eq:quartic} scales as \(k\ell/(2a^3)\). The mathematical distinction at \(\ell=0\) is exact even when a weak signal would be undetectable experimentally.

\sub{Where an extrapolation would fail}
The origin used in Theorem E places all sites at coincidence. Ordinary molecular force fields can have singular repulsions there. A network with a positive preferred bond separation can also have an unstable origin. The germ results do permit a different stationary geometry. The uniform derivative bound was proved specifically at the coincident origin. No stable molecular geometry, saddle height or reaction rate follows from the extremal example.

The local Lean sources include a separate result for finite sums of Lennard–Jones terms with positive parameters on the full domain \(\{x:J_i x\ne0\text{ for every included term }i\}\). On this domain equality of domain-restricted reports, with a positive reference time in the closure, identifies the total force there against gradient rivals on that domain. This result presupposes a common domain and is vacuous if the domain is empty. It gives no decomposition by bonds or extension of Theorem E to a collision singularity.

\sub{What an experiment would still need}
Theorems C and E use exact sets and derivatives. E7 allows errors in the derivatives with a fixed linearization and a rank condition. It does not estimate those derivatives from individual reports. A noisy finite collection of proton contacts, an average over an unknown preparation and a set of admissible triples of the form \eqref{eq:survey} are different data. Neither observability of all labelled positions nor velocity control is automatic in spectroscopy. Solvent, angular forces, constraints, dissipation, stochastic refresh and errors in numerical integration can change the inverse problem.

\hyperref[sup-inputs]{Theorem S1} in the supplement uses one velocity input through degree seven and pure position terms through nine. Even the whole map from rest can fail. Whether one or two inputs suffice uniformly at order seven without a rank condition remains open. D5 classifies two graph families. \hyperref[sup-rigidity]{Section S2} proves analytic rigidity at unequal frequencies under separate eigenspace reflections. General anisotropic rigidity and a classification of active patterns on arbitrary graphs remain open here.
\leaf{ledger}{11 \quad / \quad REPRODUCIBILITY}{Where to inspect the formal statements}

The local proof package contains 609 study modules and 82 additional local dependencies. The table abbreviates the common path \code{TetraStereo/Engine/RingRotorRef} and the extension \code{.lean}. Search within each file for the indicated declaration. Many proofs use a more general analytic or spectral hypothesis and specialize it to the present springs.

\smallskip
{\small
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.16\linewidth}>{\raggedright\arraybackslash}p{.338\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Result & Module suffix & Declaration or search key\\
\midrule
A & \code{ModeRange} & \code{Split.missed\_eq}, \code{Split.saturate}\\
 & \code{ModeSpectrum} & \code{quiet\_eq\_span}\\
B1 & \code{ModePhase} & \code{Split.generated\_iff}\\
B2 & \code{MatchSigns} & \code{Split.spectralData\_iff}\\
B3 & \code{GermPhase} & \code{Split.germ\_iff}\\
B4, B4a & \code{OrderPointBound}, \code{OrderPointSimultaneous} & \code{missedAt\_span}, \code{boundedAt\_iff}, \code{simultaneous\_probes}\\
Example 1 & \code{TransferSharp} & \code{sharp}\\
C1 & \code{Binary}, \code{Interval}, \code{Patch} & \code{binary\_iff}, \code{cloud\_interval}, \code{germ\_span}\\
C2, C3 & \code{FiniteCloud}, \code{LowerSharp} & \code{finite\_cloud}, \code{all\_budgets}, \code{sharp}\\
D1 & \code{Classification}, \code{PairSurvey} & \code{PairTests.classification}, \code{survey}, \code{germ}\\
D2 & \code{RingLaw}, \code{Ring} & \code{SingleLoop.centered}, \code{parameters}\\
D3 & \code{VecRing}, \code{RingGerm} & \code{germ\_law\_near}, \code{germ\_parameters}\\
Equilibrium & \code{FourWitness} & \code{unrestricted}, \code{in\_graph}\\
Lemma 5 & \code{SmoothTest}, \code{JetVertical} & \code{Cubic.quiet\_derivatives}, \code{Split.quiet\_vertical}\\
Lemma 6 & \code{FormDiff} & \code{form\_comparison}\\
Lemma 7 & \code{PositionCoefficient} & \code{Cubic.position\_coefficient}\\
E, upper & \code{PositionResult}, \code{Seventh} & \code{PairTests.positions}, \code{PairTests.seventh}\\
E, lower & \code{PositionSharp} & \code{position\_sharp}\\
E1 & \code{Still} & \code{velocity\_necessary}\\
E2, upper & \code{MultiResult} & \code{Multi.positions}, \code{Multi.identify}\\
E2, lower & \code{SharpResult} & \code{Sharp.sharpness}\\
E4 & \code{MultiCrossing}, \code{MultiDegrees} & \code{positions\_signed}, \code{signed\_sharp}\\
Lemma 9 & \code{RadialExtra} & \code{Radial.cross\_limit}\\
Examples 2–4 & \code{TriGraph}, \code{SquareSharp}, \code{BranchTimes} & \code{same\_graph}, \code{sharp}, \code{reports\_iff}\\
F & \code{ReachableObstruction}, \code{ReachableCompact} & \code{accessible\_iff\_unique}, \code{compact\_refresh}\\
Lennard–Jones & \code{CentralNetwork} & \code{LJ.identify}\\
\bottomrule
\end{tabularx}\par}

The namespace begins with \code{TetraStereo.Engine.RingSaddle.Passage}. The proof guide gives the dependency list, build controls and replay procedure.

\leaf{extendedledger}{11 \quad / \quad REPRODUCIBILITY}{Further proofs and their hypotheses}

The suffix convention continues from the preceding page. The last column gives a search key and, where essential, the input to the checked implication.

{\small
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.118\linewidth}>{\raggedright\arraybackslash}p{.336\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Result & Module suffix & Declaration or search key\\
\midrule
B4 & \code{RouteSpring} & \code{mixed\_grid}, \code{split\_grid}\\
B5 & \code{ClockRecovery}, \code{SupportFourth}, \code{CyclesTickets} & \code{mixed\_durations}, \code{fourth}, \code{interval}, \code{integers}\\
D4 & \code{StressSurvey} & \code{centered}, \code{patch}, \code{germ} for free projected incidence rows\\
D5 & \code{GraphClassify} & \code{Network.classification}, \code{Twin.classification}\\
D6 & \code{GraphResults}, \code{GraphPolynomial} & \code{duration}, \code{finite\_product}\\
D7 & \code{GraphGeneric}, \code{GraphResults} & \code{separated}, \code{active}, \code{noncomplete}\\
D8 & \code{StressForest}, \code{StressRankCount}, \code{StressRankCycle} & \code{global\_laws}, \code{patch\_laws}, \code{cycle\_rank} with cuts and paths, \code{pruned\_rank}\\
E3 & \code{FourierExact}, \code{FourierNinth} & \code{exact\_family}, \code{ninth\_values}, \code{shifted\_values}\\
& \code{FourierRatios}, \code{FourierEnvelope} & \code{projective}, \code{sharp\_relative}\\
E4 & \code{StabilityCount} & \code{degree\_iff}, \code{E4\_counted}\\
E5 & \code{ModalResult}, \code{ModalQuantitative} & \code{two\_sided}, \code{one\_sided} with rank, \code{quantitative} for Lemma 9\\
E5a & \code{WitnessDense}, \code{WitnessSpatial}, \code{RigidityOptimal} & \code{robust}, \code{prescribed}, \code{optimal}\\
E6 & \code{Transport}, \code{TransportSharp} & \code{adaptive}, \code{equal\_lower}, \code{sharp}\\
E7 & \code{StabilityRate}, \code{MixedRateGraph}, \code{MixedRateNetwork} & \code{E7\_two}, \code{E7\_one}, \code{E7\_sharp}, \code{quantitative\_return}\\
G & \code{SurveyRoutes}, \code{SurveyCompression} & \code{closed\_routes}, \code{origin}, \code{compression}\\
G1 & \code{SurveyFinite}, \code{SurveySharp} & \code{zero\_span}, \code{finite\_signs}, \code{nonspanning}\\
G2 & \code{SurveySchedule}, \code{SurveyPrime} & \code{visible}, \code{finite}, \code{all\_needed}\\
G3 & \code{RouteExtrapolate}, \code{SurveyJets} & \code{single\_iff}, \code{finite\_jets}\\
S1 & \code{SupportListed}, \code{StabilityCounter} & \code{selected\_iff}, \code{S1\_counterexample}\\
S2 & \code{CyclesReversing}, \code{CyclesLine}, \code{RigidityReports}, \code{RigidityEllipsoid} & \code{reversing\_line}, \code{line\_iff}, \code{from\_reports}, \code{unequal\_reports}\\
S2a & \code{ModalAverageGlobal} & \code{analytic\_rigidity}\\
S3 & \code{RouteExact} & \code{attainable\_eq}\\
\bottomrule
\end{tabularx}\par}

\sub{Three different finite counts}
C3 counts individual destinations for the anchored test. G1 counts entire zero-budget sections after the origin record is known. G2 counts times, and G3 specifies the derivatives to measure at those times. The lower bounds for these experiments are specific to their respective data.

\leaf{audit}{11 \quad / \quad REPRODUCIBILITY}{Verification and scope of the evidence}

\sub{Formal method}
We used Lean 4.28.0 with pinned Mathlib dependencies. All 691 selected local modules passed replay by the Lean distribution's \code{leanchecker}. We replayed 94 additions and checked 597 prior sources against their replay manifest. The builds reused compiled dependencies. The 609 study modules contain 2,447 invocations of \code{assert\_kernel\_only}, including checks of definitions. The local archive records hashes, the selected modules and the replay log. This is local verification using Lean's kernel and standard axioms.

\sub{Where the two directions meet}
In E2 each pair has a finite set of distinct inverse squared scales. Positive active springs are indexed by their pair and scale. Combine identical profiles before using this representation. The declaration \code{SamePositionsOrder} takes an index \(m\) and compares derivatives through \(m+3\). It compares the full third jet, then the first three differentials on \((x,0)\) through position orders \(m+2,m+1,m\).

\textbf{Upper bound.} For \(t\ge0\) set \(y=(1+t)^{-1/2}\), \(g=(1+\sqrt{1+t})^{-1}\). The identities \(y=1-tyg\) and \(g=1/2-tg^2/2\) show that positive sums and products of these functions are closed under the extended difference \((f(0)-f(t))/t\). This gives smooth remainders and nonzero coefficients at every order. The formal argument then removes the lower terms, tests the final one by a reversed impulse and invokes spectral equivalence. E4 uses a general sign polynomial in place of a squared support polynomial.

\textbf{Lower bound.} The code constructs the two grids on nodes \(1,\ldots,2r\) and their translates by \(2r\). A flow estimate and half-step composition give agreement of the full phase jet through \(4r+2\). The upper bound forces separation of positions at \(4r+3\). Reversal gives agreement from rest through \(4r+4\). The explicit Fourier calculation proves separation at \(4r+5\).

\textbf{Scope.} S2 covers scalar reversal with a differentiable potential and, for a complete \(C^1\) force, the volume law, isotropic rigidity and sufficient conditions at unequal frequencies. S2a uses analyticity and independent reflections. E5a constructs positive weights on every connected simple graph with both sharp orders at a prescribed return. The mixed E7 estimates there use at most two position modes per reading and one velocity derivative. They assume fixed linearization and bounds on profile mass and support. The verification guide details the hypotheses and the limits of the formalization.

\sub{Research materials and AI disclosure}
The manuscript source includes the article, supplementary proofs and six vector diagrams. The local Lean project, verification records and literature search are separate materials. No experimental data were collected.

Michael Reale, Ph.D., directed this research at Graviterra. ChatGPT Astra and collaborating AI agents developed mathematical arguments, wrote Lean proofs, compared prior work and drafted the manuscript. OpenAI Codex agents assisted with checking, editing and typesetting. The automated reviews used shared tools and working files. They do not constitute independent peer review.

\makeatletter
\renewenvironment{thebibliography}[1]{%
\small\raggedright
\list{\@biblabel{\@arabic\c@enumiv}}{\setlength{\labelwidth}{21pt}%
\setlength{\leftmargin}{29pt}\setlength{\labelsep}{8pt}\setlength{\itemsep}{9pt}%
\setlength{\parsep}{0pt}\usecounter{enumiv}}\setcounter{enumiv}{#1}}{\endlist}
\makeatother
\leaf{sources}{12 \quad / \quad REFERENCES}{Springs, mechanics and resonance}
\captionline{Sources.}{The titles link to the publications or to accessible records. Equation numbers for a preprint apply to the linked version. See page \pageref{precedent} for the comparison with prior work.}

\leaf{sources2}{12 \quad / \quad REFERENCES}{Inverse problems and network structure}

\leaf{sources3}{12 \quad / \quad REFERENCES}{Jet reconstruction and molecular sampling}

\leaf{momentrefs}{12 \quad / \quad REFERENCES}{Moment bounds and genericity}

\sub{Which parts of the comparison depend on these results?}
The moment exponents in the first two references concern observations of distributions or moments. In E7 we start with derivatives of the final position at a controlled launch. The inversion of the mechanical response is a separate step. The use of a polynomial tracking sign changes in E6 has precedent in Wu and Yang. The argument using individual transport segments gives the explicit binomial factor, and the two clusters test the constant when the lower moments coincide.

The orientation claim in E5 uses the real analytic zero-set result in local charts on the orthogonal group, where Haar measure has smooth density. E5a instead works with polynomial minors in the edge weights. The distinction matters because a graph without an external background restricts which eigenvectors can occur.

\sub{How to inspect the extremes}
For the obstruction at a complete return, start with the construction on page \pageref{family} and the cancellation across opposite edges. For the same frequencies with all edges distinguishable, use the six columns on page \pageref{isofrequency}. For a stability obstruction, let two clusters approach their separate limiting points on page \pageref{transportsharp}. These three calculations concern different questions about the data.

\newgeometry{margin=1in,headheight=15pt,headsep=14pt,footskip=29pt}
\phantomsection\pdfbookmark[0]{Supplementary proofs}{supplement-root}\label{supplement}
\lhead{\small\sffamily\color{teal} GRAVITERRA\qquad / \qquad MECHANICAL REFOCUSING}
\rhead{\small\sffamily\color{ink} SUPPLEMENTARY PROOFS}
\setlength{\parskip}{5pt plus 1pt}
\setlength{\emergencystretch}{2em}
\renewcommand{\sub}[1]{\subsection{#1}}
\renewcommand{\thesection}{S\arabic{section}}
\widowpenalty=10000
\clubpenalty=10000
{\sffamily\bfseries\small\color{teal} \hyperref[sup-inputs]{S1 \quad VELOCITY INPUTS}\qquad \hyperref[sup-rigidity]{S2 \quad RIGIDITY}\qquad \hyperref[sup-routes]{S3 \quad ROUTES}\par}
\medskip
{\raggedright\fontsize{20.74}{26}\selectfont\bfseries Velocity inputs and the rigidity\\of reversing modes\par}
\medskip

These supplementary proofs use the notation of the article. Section S1 reduces velocity inputs at order nine. Its linear argument through \eqref{eq:supp5} also underlies Theorems E5 and E5a for parallel profiles. Section S2 includes a rigidity theorem for a single return to rest. Section S3 gives the routes used in Theorem G.

\section{One launch-velocity input through order nine}\label{sup-inputs}
\textbf{Theorem S1.} Fix a common schedule containing a nonzero time, symmetric backgrounds, and a common dictionary admitting the pair tests with one profile per label and nonzero displacement space. Put \(Q=Q_h\) for the final-position map at one sampled absolute duration \(h\). Equality of the closed reports is equivalent to equality at every such duration of the following derivatives.
\[
       D_x^i Q(0,0)\quad(i=1,3,5,7,9),\qquad
       D_x^iD_p Q(0,0)\quad(i=0,2,4,6).
       \tag{S.1}\label{eq:supp1}
\]
All directions in each tensor are retained. Thus one initial-velocity input suffices if the total order may reach nine. The proof does not decide whether one or two suffice at order seven. As in G3, knowing these derivatives at one nonzero lag gives equality of the singleton surveys. Only first derivatives are then needed at the other selected times.

A shorter proof, allowing one additional velocity input only in total degrees three and five, appears below. In either proof, the new step is the use of \textbf{two successive orders of the reversal identity at rest}. In the fully refocusing case, with \(D_p Q(0,0)=0\), the one-input result already follows from the short proof.

\subsection{Linear data and a positive form}

Work at a fixed \(h>0\) first. Write \(P=DF(0)\), and let
\[
 L_t=\begin{pmatrix}C_t&S_t\\ P S_t&C_t\end{pmatrix},
 \qquad C_t=S_t',\qquad S_t''=P S_t,\quad S_0=0,\quad S_0'=I
\]
be the linearized flow. Use subscripts \(F,G\) only where needed and put \(C=C_h, S=S_h\). The measured first derivatives give common \(C,S\). These operators are commuting self-adjoint functions of either linearization. Since \(C^2-P S^2=I\), the difference \(P_F-P_G\) kills \(\operatorname{im} S^2=\operatorname{im} S\). Hence the two full linear time maps agree. Self-adjointness gives
\[
   \operatorname{im}(P_F-P_G)\subset K:=\ker S .
\]
On \(K\) the common \(C\) is an orthogonal involution. Both \(P_F,P_G\) preserve \(K\), and both are strictly negative there, since only positive oscillator frequencies with \(\omega h\in\pi\mathbb Z\) can give a zero of \(S_h\). No commutation of \(P_F\) with \(P_G\) has been used.

For homogeneous Taylor terms including their factorial denominators use brackets with a degree subscript. The operator-valued quadratic polynomial
\[
 B(x)=[D_pQ(x,0)]_2
\]
is common by \eqref{eq:supp1}. Mechanical reversibility and symplecticity give
\(D_pQ(\mathcal R\Phi_h z)=D_pQ(z)^*\) with \(\mathcal R(x,p)=(x,-p)\). Indeed conjugating the inverse differential by \(\mathcal R\) cancels the minus sign in the upper right block of the symplectic inverse. At \(z=(x,0)\) with \(x\in K\), the linearized reversed image is \((Cx,0)\). Comparing the quadratic terms gives
\[
                       B(Cx)=B(x)^*\quad (x\in K).                 \tag{S.2}\label{eq:supp2}
\]

For one of the two systems write \(U_4=\sum_e b_e\|J_e x\|^4/(8a_e^3)\) for its quartic potential. Variation of constants for the cubic position term gives
\[
 B(x)d=-\int_0^h S_{h-t}\,D^2 U_4(C_t x)S_t d\,dt .
\]
Here a Hessian denotes its self-adjoint operator or bilinear form as appropriate. If \(d\in K\), then \(S_{h-t}Cd=(S C_t-C S_t)Cd=-S_t d\). Consequently
\[
 \langle Cd,B(x)d\rangle
    =\int_0^h D^2 U_4(C_t x)[S_t d,S_t d]\,dt\ \ge 0.            \tag{S.3}\label{eq:supp3}
\]
At \(x=d\), vanishing is equivalent to \(d\in W_{\{h\}}\). In fact each active edge contributes at least
\(b_e\|J_e C_t d\|^2\|J_e S_t d\|^2/(2a_e^3)\).
If \(g(t)=J_e S_t d\), then \(g'=J_e C_t d\). Zero integral gives \(\|g\|\|g'\|=0\) everywhere, so \((\|g\|^2)'=0\) and \(g(0)=0\) forces \(g=0\). These linear paths solve the large-amplitude linear equation too, because \(P=A\) on the common kernel of that system's active edges. Their vanishing displacement at \(h\) is exactly the single-lag silent-mode criterion of Theorem A. The converse follows by decoupling. Thus \(W_{\{h\}}\) is common to the two systems. Denote it here by \(W_h\).

\subsection{Two orders of reversal at a resting launch}

Let \(j\in\{1,3,5\}\), write \(d(x)=[F-G]_j(x)\), and make two assumptions on the space under consideration.

\begin{itemize}
\item The lower force coefficients agree, and \(d(x)\in K\) for every \(x\).
\item The full phase maps agree through degree \(j+1\).
\end{itemize}

Both properties have already been proved for \(j=1\). All Taylor series used here are odd for the fields and the phase maps. For \(x\in K\) write
\[
 (V^F_h-V^G_h)(sx,0)=s^{j+2}a+s^{j+4}b+O(s^{j+6}).
\]
The embedding identity at rest is \(V_h(x,0)=D_p Q_h(x,0)F(x)\). The common derivatives through degree \(j+2\) with one velocity input imply
\[
                 a=S[F-G]_{j+2}(x)+B(x)d(x).                   \tag{S.4}\label{eq:supp4}
\]
Put \(y_i=\mathcal R\Phi_h^i(sx,0)=(sCx+O(s^3),O(s^3))\) for \(i=F,G\). The position components of \(y_F-y_G\) are \(O(s^{j+6})\) by the pure position data through degree \(j+4\). Also
\[
                  (Q_h^F-Q_h^G)(y_G)=O(s^{j+6}).
\]
Indeed, the first possible term of degree \(j+2\) contains at least two velocity inputs. Each costs two extra powers on this curve. The term of degree \(j+4\) contains at least one velocity input. Lower terms vanish by hypothesis.

Subtract \(Q_h^F(y_F)=Q_h^G(y_G)=sx\). Uniformly on the segment between the two arguments, \(D_p Q_h^F=S+s^2 B(Cx)+O(s^4)\). The two coefficients of the difference give, successively,
\[
              Sa=0,\qquad Sb+B(Cx)a=0 .
\]
Write \(\Pi\) for orthogonal projection onto \(K\). By \eqref{eq:supp4} and \eqref{eq:supp2},
\[
         a=\Pi B(x)d(x),\qquad \Pi B(x)^*a=0 .
\]
Pair the latter identity with \(d(x)\in K\) to get \(\|a\|^2=0\). In particular
\[
                  \Pi B(x)d(x)=0\quad(x\in K).                 \tag{S.5}\label{eq:supp5}
\]

For \(j=1\), choose for \(x\) any eigenvector of the self-adjoint difference \(P_F-P_G\) with nonzero eigenvalue. It lies in \(K\), and \eqref{eq:supp5} implies \(\langle Cx,B(x)x\rangle=0\). By \eqref{eq:supp3}, \(x\in W_h\). Thus the range of the entire linear difference lies in \(W_h\). This argument diagonalizes only the difference. It makes no simultaneous diagonalization assumption.

Both systems split orthogonally over \(W_h\) and \(W_h^\perp\). Their time maps on \(W_h\) are already the same, with positions and velocities both multiplied by \(C|_{W_h}\). Restrict the rest of the proof to \(W_h^\perp\), where the linearizations are identical and the silent space is zero. Use \(K\) now for the restricted kernel. Nonlinear force coefficients annihilate the discarded coordinates and have image in the remaining space.

\subsection{Removing the cubic and quintic differences}

Suppose \(j=3\) or \(5\) and that lower force terms agree. Put \(n=j+1\). For the degree-\(n\) potential difference \(U\) we have \(d=-\nabla U\). With the common linear flow, the first possible phase difference is
\[
 [\Phi^F_h-\Phi^G_h]_j = L_h \mathbb J\nabla H,\qquad
 H(z)=\int_0^h U(\pi_x L_t z)\,dt,\qquad
 \mathbb J=\begin{pmatrix}0&I\\-I&0\end{pmatrix}.              \tag{S.6}\label{eq:supp6}
\]
Indeed the difference equation at degree \(j\) has only the common linear term on the unknown difference and the discrepancy \((0,d(\pi_x L_t z))\) evaluated on the linear motion. Variation of constants and \(L_{-t}\mathbb J=\mathbb J L_t^*\) give \eqref{eq:supp6}.

\textbf{A reversal estimate before the support step.}
For \(x\in K\) we claim directly that \(d(x)\in K\) and \eqref{eq:supp5} holds at this \(x\). No information about \(d\) outside \(K\) is needed. This order of proof matters when just one velocity input is available.

For either system put \(z=(sx,0)\), \((q,v)=\Phi_h z\), and \(D(z)=D_p Q_h(z)\). Then \(q=O(s)\) and \(v=O(s^3)\). Apply the trapezoidal rule on the segment from \((q,0)\) to \((q,-v)\). Reversibility gives \(Q_h(q,-v)=sx\) and symplecticity gives \(D(q,-v)=D(z)^*\). Thus
\[
 Q_h(q,0)-sx=\tfrac12\{D(z)^*+D(q,0)\}v+R .
\]
Here \(R\) integrates the third velocity derivative applied to three copies of \(v\), with a bounded weight. The two phase maps differ by \(O(\|z\|^j)\) since the force terms below \(j\) agree. Consequently \(R_F-R_G=O(s^{j+6})\). Indeed, replacing one velocity contributes \(O(s^{j+6})\). At the same argument the third derivative difference is \(O(s^{j-3})\), while moving its argument costs \(O(s^j)\), both multiplied by \(O(s^9)\).

The two left sides differ by \(O(s^{j+6})\) by the pure derivatives through \(j+4\) and oddness. The braces differ by \(O(s^{j+3})\) by the one-input derivatives through degree \(j+2\) and the close positions. Use \eqref{eq:supp2} to obtain
\[
       \big(S+s^2 B(x)^*+O(s^4)\big)(v_F-v_G)=O(s^{j+6}).
\]
The leading velocity difference is \(s^j S d(x)\) by the embedding identity. Hence \(S^2 d(x)=0\), so \(d(x)\in K\). The next two coefficients now give exactly \eqref{eq:supp4} and \eqref{eq:supp5} at this \(x\).

If \(U\) is nonzero on \(K\), maximize \(|U|\) on its unit sphere. Because \(d(K)\subset K\), stationarity gives the full equation \(d(x)=-nU(x)x\ne0\). Equations \eqref{eq:supp5} and \eqref{eq:supp3} force \(x\) into the zero silent space. Thus \(U|_K=0\), so the tangential derivatives vanish there. The normal derivatives vanish by \(d(K)\subset K\). In particular
\[
                       d(x)=0\qquad(x\in K).
\]

\textbf{Elimination.} For a short alternative proof allow \(D_x^{j-2}D_p^2 Q(0,0)\) as well. Use the undifferentiated symplectic identity of Lemmas 6 and 7 with horizontal \(u=(u_x,0)\) and vertical \(v=(0,v_p)\). At the rest ray, the expression uses at most two velocity inputs. The coefficient of \(s^{j-1}\) of the difference gives
\(\langle S v_p,S Dd(x)u_x\rangle=0\).
Indeed the terms containing \(D^2Q\) times the force discrepancy have order at least \(j\), and the vertical derivative of \(d\) is zero. Taking \(v_p=Dd(x)u_x\) and integrating on the position ray gives \(S d(x)=0\). Since \(d=-\nabla U\), this proves the asserted dependence. As \(U\) vanishes on \(K\), it vanishes everywhere. With just one velocity input the calculation below rules out each surviving monomial directly. Apply the argument first to \(j=3\) and then to \(j=5\).

Returning to the original space, the cubic and quintic force terms agree there as well. The pair tests and the ratio of the two coefficients in Theorem E identify every active profile. The remaining linear difference has range in \(W_h\), on which the signs already agree. Consequently the full time maps coincide at \(h\). Applying the proof separately at all nonzero absolute durations gives equal reports. The reverse implication of \eqref{eq:supp1} follows from Theorem B1. This also completes the short proof with two velocity inputs.

\textbf{More than one profile.} The short proof extends to any odd target force degree \(d\ge5\). Retain the pure position derivatives through \(d+4\), the terms with one velocity input through total degree \(d+2\), and those with two through total degree \(d\). The same induction gives agreement of force terms of degrees \(3,5,\ldots,d\), with linear difference confined to \(W_h\). The calculation below removes the second velocity input at degrees three and five. If \(S=0\), the support step is automatic at every degree and a second velocity input is unnecessary throughout. In particular, for up to \(r\) active scales on each label, \(d=4r+1\) determines the merged profiles. After the pair tests and division by the nonzero binomial coefficients, the \(2r\) nonlinear coefficients on a label give the moments of orders \(0,\ldots,2r-1\) of \(\sum_e(b_e/a_e^3)\delta_{1/a_e^2}\) on that label. The difference measure has at most \(2r\) support points, so the Vandermonde matrix gives uniqueness.

\subsection{The support step with a single velocity input}

Here \(n\in\{4,6\}\). The new input to this step is the vanishing of the entire gradient on \(K\). Every surviving monomial must contain at least two occurrences outside \(K\). Indeed a monomial supported on \(K\) would survive restriction, and one with only a single outside occurrence would survive differentiation in that direction followed by restriction. No sign assumption on \(U\) is needed.

Choose an orthonormal eigenbasis of the \textbf{common reduced} \(P\). Consider a nonzero monomial of \(U\). List its \(n\) coordinate occurrences separately, including repetitions, with eigenvalues \(\lambda_i\). In each occurrence let \(s_i(t)\) solve \(s_i''=\lambda_i s_i,\ s_i(0)=0,\ s_i'(0)=1\), and set \(c_i(t)=s_i'(t)\). Abbreviate \(c_i=c_i(h),s_i=s_i(h)\). For subsets of occurrences define
\[
 M_I=\int_0^h \prod_{i\in I}s_i(t)\prod_{i\notin I}c_i(t)\,dt,\qquad
 A=M_\varnothing,\quad b_i=M_{\{i\}},\quad d_{ij}=M_{\{i,j\}}.
\]
Coefficients with prescribed output and velocity input coordinates and remaining position exponents arise from this monomial alone. Repeated occurrences give identical factors and a common positive multiplicity. From \(C\partial_p H-S\partial_x H\) in \eqref{eq:supp6}, the hypotheses give
\[
    c_i b_i=s_i A,\qquad c_i d_{ij}=s_i b_j\quad (i\ne j).       \tag{S.7}\label{eq:supp7}
\]
Differentiating the corresponding products in time gives
\[
 \sum_{i\in I} M_{I\setminus\{i\}}
  +\sum_{j\notin I}\lambda_j M_{I\cup\{j\}}
 =\prod_{i\in I}s_i\prod_{j\notin I}c_j-\mathbf{1}_{I=\varnothing}.
                                                                    \tag{S.8}\label{eq:supp8}
\]

\subsubsection{The common scalar}

For each \(i\) with \(c_i\ne0\), combine \eqref{eq:supp8} for \(I=\{i\}\) and \(I=\varnothing\) using \eqref{eq:supp7}. With \(T=\prod c_i\), this gives
\[
 (s_i/c_i)T=A+(s_i/c_i)(T-1-\lambda_i b_i).
\]
Since \(c_i^2-\lambda_i s_i^2=1\), we get \(A=c_i s_i\) and \(b_i=s_i^2\). If \(c_i=0\), \eqref{eq:supp7} implies \(A=0\). Hence \(A=c_i s_i\) for every occurrence.

Suppose \(A=0\). At least two occurrences are outside \(K\), hence have nonzero \(s_i\). Both must have zero cosine. For each such occurrence \eqref{eq:supp7} forces \(b_j=0\) for every other index. Together they give \(b_j=0\) for all \(j\). Equation \eqref{eq:supp8} for the empty set now reads \(0=-1\).

\subsubsection{Exclusion of a nonzero common scalar}

Suppose \(A\ne0\). If any \(\lambda_i\ge0\) then \(A\ge h\), since \(c_i s_i\) is \(h\) for zero eigenvalue and \(\sinh(2h\sqrt{\lambda_i})/(2\sqrt{\lambda_i})\) for positive eigenvalue. A negative eigenvalue gives \(|c_i s_i|<h\), so all would have to be nonnegative. But then
\(s_i A-c_i b_i=\int_0^h s_i(h-t)\prod_{j\ne i}c_j(t)\,dt>0\),
contradicting \eqref{eq:supp7}.

All eigenvalues are therefore negative. Write
\[
    z_i=-\lambda_i s_i^2=1-c_i^2\in(0,1),\qquad r_i=s_i/c_i .
\]
Define real numbers \(u_I\) by
\[
             M_I=A\Big(\prod_{i\in I}r_i\Big)(1+u_I).
\]
Equations \eqref{eq:supp7} give \(u_I=0\) for \(|I|\le2\). Equation \eqref{eq:supp8} with empty set gives \(T=1-\sum z_i\). For every nonempty \(I\), divide \eqref{eq:supp8} by \(\prod_{i\in I}r_i\) and use \(A/r_i=1-z_i\) and \(A\lambda_i r_i=-z_i\) to get
\[
 \boxed{\displaystyle
 \sum_{i\in I}(1-z_i)u_{I\setminus\{i\}}
   -\sum_{j\notin I}z_j u_{I\cup\{j\}}=1-|I|.}                \tag{S.9}\label{eq:supp9}
\]
We finish by showing these linear equations are inconsistent for \(n=4,6\).

\textbf{Four occurrences.} For \(|I|=3\), \eqref{eq:supp9} gives \(z_j u_{[4]}=2\) for the complementary index \(j\). Thus all \(z_i\) coincide. Average the solution over permutations. For \(|I|=2\) the common triple value is positive, contradicting \eqref{eq:supp9} with \(|I|=4\).

\textbf{Six occurrences.} First at least four of the \(z_i\) coincide. Indeed, set
\(w_{ij}=u_{[6]\setminus\{i,j\}}/(2z_i z_j)\).
For each triple \(J\), \eqref{eq:supp9} on its complement says
\[
                  \sum_{\{i,j\}\subset J}w_{ij}=\prod_{i\in J}z_i^{-1}.
\]
If three disjoint pairs each had distinct values within the pair, take the alternating sum over triples choosing one member of each pair. The left side vanishes and the right side is a product of three nonzero differences. If every multiplicity were at most three, sorting the six values and pairing positions \(i,i+3\) would give just such pairs.

Write the list as \((a,a,a,a,b,c)\). Average over permutations of the first four occurrences. Subscripts on \(u\) now denote the listed values, with \(b,c\) treated as distinguished occurrences even when equal. If all six values coincide, average over all permutations. The equations of sizes two and four successively force positive triple and quintuple values, contradicting size six.

For completeness the elimination when values differ is given explicitly. Put
\[
 X=u_{abc},\quad Y=u_{aab},\quad Z=u_{aac},\quad D=u_{aaa}.
\]
Size two gives
\[
 X=\frac1{4a},\quad Y=\frac{1-cX}{3a},\quad
 Z=\frac{1-bX}{3a},\quad D=\frac{1-bY-cZ}{2a}.
\]
With \(v=u_{aaabc},w=u_{aaaab},u=u_{aaaac}\), three of the size-four equations give
\[
 \begin{aligned}
  2a v&=3+2(1-a)X+(1-b)Z+(1-c)Y,\\
  a w&=3+3(1-a)Y+(1-b)D-cv,\\
  a u&=3+3(1-a)Z+(1-c)D-bv .
 \end{aligned}
\]
The remaining equation reduces to
\[
  0=3+4(1-a)D-bw-cu
   =\frac{(a-b)(a-c)}{6a^4}
     \left[6a^2-2a(b+c)+12a-b(1-b)-c(1-c)\right].            \tag{S.10}\label{eq:supp10}
\]
For the even-cardinality unknowns, size three gives
\[
  R=u_{aabc}=\frac{2}{3a},\quad
  M=u_{aaab}=\frac{2-cR}{2a},\quad
  N=u_{aaac}=\frac{2-bR}{2a},\quad
  D'=u_{aaaa}=\frac{2-bM-cN}{a}.
\]
Size five gives three expressions for the full-set value.
\[
 \begin{aligned}
 E_a&=[4+3(1-a)R+(1-b)N+(1-c)M]/a,\\
 E_b&=[4+4(1-a)N+(1-c)D']/b,\\
 E_c&=[4+4(1-a)M+(1-b)D']/c .
 \end{aligned}
\]
Subtracting gives
\[
 0=3a^3 b(E_a-E_b)
    =(a-b)\left[2ab+6ac-18a+b(1-b)+3c(1-c)\right],           \tag{S.11}\label{eq:supp11}
\]
and the exchanged equation with \(b,c\) interchanged.

If both \(b,c\) differ from \(a\), adding the two bracket equations from \eqref{eq:supp11} gives
\(b(1-b)+c(1-c)=9a-2a(b+c)\).
The bracket in \eqref{eq:supp10} is now \(6a^2+3a>0\), a contradiction.

Otherwise relabel so that \(b=a\), \(c\ne a\). The exchanged \eqref{eq:supp11} gives
\[
                   a(15-3a-2c)=c(1-c).
\]
Thus \(5a<(1-c)/2\). But \(s=\sum z_i\) must exceed one. Indeed \(T=1-s\) and \(T^2=\prod(1-z_i)\). If \(0<s\le1\), the strict product inequality for at least two positive terms gives \(\prod(1-z_i)>1-s\ge(1-s)^2\). This contradicts \(s=5a+c<1\). This eliminates every surviving monomial and proves the one-input theorem. \hfill\(\square\)

\sub{Why no number of derivatives from rest suffices}
Use the two assignments of Example 2 at \(h=\pi/4\). The \(u\)-motions coincide. In the other coordinate \(\cos(3h)=\cos(5h)=-\sqrt2/2\). Thus the entire position maps from rest agree globally, although the velocity multipliers \(\sin(3h)/3=\sqrt2/6\) and \(\sin(5h)/5=-\sqrt2/10\) give different reachable intervals at any positive budget from zero. The free translation agrees if restored. This proves necessity of one velocity input in the general class even if every pure position derivative is available.

\clearpage
\section{Rigidity of reversing modes}\label{sup-rigidity}
Let \(F\) be the smoothed spring model with symmetric background, let \(L\) contain a nonzero lag, and suppose a differentiable potential for \(G\) gives the same closed reports, possibly with another schedule \(M\). Theorem A implies \(F-G\in W\) at every point. Hence the potential difference is constant on each affine space parallel to \(W^\perp\). The reference already separates, so the rival also separates into the same system on \(W^\perp\) and a conservative system on \(W\). Every entire scalar or vector solution of the latter lifts by adjoining an entire solution of the former.

Here take \(W=W_-\ne0\). Some reference lag reverses all of \(W\), and every lag acts there by one sign. Applying the potential identity from Lemma 1 at a reversing lag shows that the rival potential on \(W\) is even. Denote this potential by \(V\), normalized by \(V(0)=0\).

The following two results allow rivals outside the split class of Corollary B4.

\begin{itemize}
\item In dimension one every matching differentiable rival must be harmonic on \(W\), even with a different schedule.
\item In any dimension a complete \(C^1\) gradient force on a common schedule must be harmonic on \(W\) if its Hessian of potential at zero is isotropic. A curvature bound at that one point also suffices.
\end{itemize}

\subsection{One reversing direction, including rough rivals}

\textbf{Claim.} If \(\dim W=1\), then \(V(r)=\Omega^2 r^2/2\) for some \(\Omega>0\). On a common schedule with \(\Gamma_L=\tau\mathbb Z\), the possible \(\Omega\)'s are exactly the positive odd multiples of \(\pi/\tau\).

\textbf{Proof.} Every reference pair satisfies \(|r_{\rm end}|=|r_{\rm start}|\) in a unit coordinate \(r\) on \(W\), including closed limits. Thus each entire rival motion satisfies

\[
                         |r(u+s)|=|r(u)|\qquad(u\in\mathbb R,\ s\in M).
\]

Use a fixed nonzero \(s\in M\), which exists because the reference can flip a nonzero start. Set \(h=|s|\). The modulus has period \(h\).

Fix \(a>0\). The reference can start at rest at scalar coordinate \(a\) and end at \(-a\) with reported budget zero. Joint closure therefore gives entire rival motions starting at \(a_n\to a\), with scalar speeds tending to zero and endpoints tending to \(-a\). For large \(n\) each such motion crosses zero. By periodicity of the modulus a crossing occurs in \([0,h]\). Energy at the crossing and along the way gives \(V(b)\le V(a)\) for \(0\le b<a\), so \(V\) is nondecreasing. In fact
\[
                 (a-b)^2 \le 2h^2\{V(a)-V(b)\}.
\]
Up to the first hit of \(b\) the speed is at most \(\sqrt{2(E_n-V(b))}\). Apply the mean value theorem, use the bound \(h\) on this travel time, and pass to the limit \(E_n\to V(a)\). This gives strict increase and coercivity at once.

For \(E>0\) let \(a=V^{-1}(E)\) on the positive half-line. Invert

\[
       t=\int_0^r\frac{du}{\sqrt{2(E-V(u))}},\qquad 0\le r<a,
\]

to obtain a trajectory starting at zero. Differentiating gives the required equations on the open arc. The first arrival time \(T(E)\) at \(a\) is finite. Otherwise odd time reflection across zero gives an entire trajectory with \(r(h)>0\), contradicting the modulus identity. To check the join at the turning point, as \(t\uparrow T=T(E)\) we have

\[
 \frac{d}{dt}\sqrt{a-r(t)}
   =-\sqrt{\frac{V(a)-V(r(t))}{2(a-r(t))}}
       \longrightarrow-\sqrt{V'(a)/2}.
\]

The mean value theorem then gives \(r'(t)/(T-t)\to V'(a)\). Reflection in time at \(T\) gives a twice differentiable trajectory. If \(V'(a)=0\), one can instead remain at \(a\) from \(T\) onward. Odd extension to negative times then gives an entire motion violating the modulus identity. Thus \(V'(a)>0\) for every \(a>0\). These constructions use existence by quadrature and require no uniqueness assumption.

Reflection gives a periodic entire motion with zeros exactly at \(2T(E)\mathbb Z\). Hence \(T(E)\in\{h/(2j):j\ge1\}\). Even without continuity of \(V'\), the quarter time has the intermediate value property because it is a derivative,

\[
       T(E)=\frac{d}{dE}\int_0^\infty \sqrt{2(E-V(r))_+}\,dr .
\]

For a fixed truncation beyond \(a\), the difference quotients are bounded on both sides of the turn by \(2/\sqrt{|2(E-V(r))|}\), away from the single point \(a\). This follows by rationalizing the square roots, including when one positive part vanishes. The positive divided difference \((V(r)-V(a))/(r-a)\) extends continuously at \(a\) with value \(V'(a)>0\). Thus a constant times \(|r-a|^{-1/2}\) dominates on the compact interval. Dominated convergence gives the identity. Darboux's theorem now implies \(T(E)\equiv T\).

To invert this formula without a singular integral, fix \(r>0\) and set \(A=V(r)\). For \(0\le E\le A\) the action truncated at \(r\) equals \(TE\) by continuity and its derivative on the interior. Substitute \(E=A-t^2\) and integrate over \(|t|\le\sqrt A\). Exchanging the integrals and evaluating the semicircle areas gives
\[
 \tfrac43 T A^{3/2}
   =\int_0^r\int_{-\sqrt A}^{\sqrt A}\sqrt{2(A-V(u)-t^2)_+}\,dt\,du
   =\frac{\pi}{\sqrt2}\left(rA-\int_0^rV(u)\,du\right).
\]
Differentiate in \(r\) and cancel \(V'(r)>0\). This yields \(2T\sqrt{V(r)}=\pi r/\sqrt2\).

Therefore \(V(r)=\pi^2r^2/(8T^2)\). This rival is complete and smooth. Theorem B1 on a common schedule forces \(\Omega\tau/\pi\) to be odd, and every such choice works. This proves the claim.

\textbf{Interpretation.} For common schedules and a unit vector \(d\) spanning \(W\) with reference frequency \(\omega\), the exact pointwise set among all differentiable rivals is

\[
 \left\{\left(\frac{(2j+1)^2\pi^2}{\tau^2}-\omega^2\right)
                     \langle d,x\rangle d:j=0,1,\ldots\right\}.
\]

When \(X=W\) and schedules may vary, every \(\Omega>0\) works by replacing \(L\) with \((\omega/\Omega)L\). A visible subsystem can prevent that rescaling. Even isochronous scalar potentials have a classical inverse theory. See \href{https://arxiv.org/abs/nlin/0003065}{Robnik and Romanovski, \emph{On Urabe's criteria of isochronicity}}. The additional issue here is passing from joint report closure and whole possibly nonunique solutions to a constant quarter time.

For a convention requiring continuous accelerations, the approximating flip motions first show that the scalar force is continuous. Each bounded interval is traversed in its interior at nonzero speed by a motion starting sufficiently far out, by strict monotonicity and the crossing argument. Composing that trajectory's continuous acceleration with the local inverse of position gives the force. The reflected trajectories above then have continuous accelerations as well.

\subsection{Several reversing directions with isotropic linearization}

Assume the schedule is common and the rival force is complete and \(C^1\). Let \(n=\dim W\) and \(\omega=\pi/\tau\), where \(\Gamma_L=\tau\mathbb Z\). The force difference is constant along \(W^\perp\), so the rival projects to a complete system on \(W\). Every reversing mode flips at the generator, or it would be fixed at every multiple. By B1 the projected flow has \(\Phi_\tau=-I\). The origin is an equilibrium by evenness of \(V\). The linearized flow there gives eigenvalues \((k_i\omega)^2\) of \(D^2V(0)\) with all \(k_i\) positive odd integers. In particular an upper bound strictly below \(9\omega^2 I\) forces \(D^2V(0)=\omega^2 I\).

\textbf{Claim.} If \(D^2V(0)=\nu^2 I\) for \(\nu>0\), then \(V(q)=\nu^2\|q\|^2/2\) globally.

Write \(\mathcal H(q,p)=\|p\|^2/2+V(q)\), \(A=D^2V(0)\), and let \(\mathcal H_A\) be its quadratic part. On \([0,\tau]\) the action has zero differential in the initial data. Its boundary term is \(p(\tau)\cdot dq(\tau)-p(0)\cdot dq(0)=0\). The zero solution has zero action, so every solution does. Energy conservation gives
\[
             \int_0^\tau \|p(t)\|^2\,dt=\tau\mathcal H(q(0),p(0)).
\]
From rest, Cauchy--Schwarz applied to the displacement \(-2q\) gives \(4\|q\|^2\le\tau^2V(q)\).

\textbf{A volume law valid at unequal frequencies.}
For \(E>0\) put \(D_E=\{\mathcal H<E\}\), \(D_E^A=\{\mathcal H_A<E\}\), \(M(E)=|D_E|\) and \(J(E)=\int(E-\mathcal H)_+\,dq\,dp\). Coercivity bounds the sublevels. The flow preserves volume by Liouville's theorem and preserves \(D_E\). Integrating the action identity gives
\[
 K(E):=\int_{D_E}\|p\|^2=\int_{D_E}\mathcal H=EM(E)-J(E).
\]
For \(s>0\), the integral of \((E-\mathcal H(q,sp))_+\) dominates that of \(E-\mathcal H(q,sp)\) over \(D_E\). A change of momentum variables gives
\[
             s^{-n}J(E)\ge J(E)+(1-s^2)K(E)/2 .
\]
The two sides touch at \(s=1\), so their derivatives agree there. Thus \(K=nJ\) and \(M(E)=(n+1)J(E)/E\). Likewise \(J(D)\ge J(E)+(D-E)M(E)\). The finite convex function \(J\) is continuous, hence so is \(M\). Interchanging \(D,E\) traps the secant slope between \(M(D)\) and \(M(E)\). Thus \(J'=M\) and \(J(E)=CE^{n+1}\).

For \(V_s(x)=V(sx)/s^2\), scaling both variables gives \(J_{V_s}(E)=s^{-2n-2}J(s^2E)=J(E)\). As \(s\downarrow0\), \(V_s(x)\to Q(x)=x^\top A x/2\). The integrands are bounded by \(E\) and vanish outside one fixed ball since \(\tau^2V_s(x)\ge4\|x\|^2\). Dominated convergence gives \(J_Q=J\). The supporting line for \(J_Q\) has slope \(|D_E^A|\), necessarily \(J'(E)\). Consequently
\[
             |D_E|=|D_E^A|,\qquad
             \int_{D_E}\mathcal H=\int_{D_E^A}\mathcal H_A .
\]

\textbf{Proof of isotropic rigidity.} First take \(\nu=\omega\). Subtract \(y(t)=\cos(\nu t)q(0)\) from the antipodal arc. The integral of \(\|\dot q\|^2-\nu^2\|q\|^2\) changes by \([\langle\dot y,2q-y\rangle]_0^\tau=0\). Put \(u=q-y\), which vanishes at both ends. For \(0<b<\nu\) use \(a(t)=-b\tan(b(t-\tau/2))\). Then
\[
 \|\dot u\|^2-b^2\|u\|^2=\|\dot u-au\|^2+(a\|u\|^2)' .
\]
Integrate and let \(b\uparrow\nu\). Integrating over \(D_E\) and using invariance gives \(\nu^2\int_{D_E}\|q\|^2\le\int_{D_E}\|p\|^2\). Hence
\[
  0\ge \int_{D_E}\mathcal H_A-\int_{D_E^A}\mathcal H_A
        =\int_{D_E\,\triangle\,D_E^A}|\mathcal H_A-E|\ge0 .
\]
For the equality subtract \(E\) on the two sets of equal volume. If \(V(x)\ne Q(x)\), take \(E=(V(x)+Q(x))/2>0\). A neighborhood of \((x,0)\) contributes strictly positive cost, a contradiction.

For \(\nu=k\omega\) with \(k\) odd, the map \(R=\Phi_{2\tau/k}\) has \(R^k=I\) and derivative \(I\) at the origin. Any fixed point with derivative \(I\) has a neighborhood of fixed points. Indeed \(k^{-1}\sum_{j=0}^{k-1}R^j\) is locally invertible there and invariant under \(R\). The fixed points with derivative \(I\) thus form a nonempty open and closed set in phase space. Consequently \(R=I\). Now \(\Phi_{\tau/k}\) squares to \(I\), and raising it to the odd power \(k\) gives \(-I\). Replacing \(\tau\) by \(\tau/k\) in the proof completes the argument.

\subsection{A criterion at unequal frequencies}

\textbf{A signed energy discrepancy.} Reverse the roles of the two Hamiltonians in the volume argument. With no isotropy assumption,
\[
 \boxed{\displaystyle
 \int_{D_E^A}\!\left(V(q)-\tfrac12 q^\top A q\right)dq\,dp
       =\int_{D_E\,\triangle\,D_E^A}|\mathcal H-E|\,dq\,dp .}
\]
This identity tests the nonlinear potential on known ellipsoids. In particular it is enough that \(V(q)-q^\top A q/2\) have nonpositive mean on every ellipsoid \(q^\top A q=r^2\), using the image of uniform spherical measure by \(u\mapsto rA^{-1/2}u\). Indeed the available momentum volume at \(q\) in \(D_E^A\) depends only on \(r\). Integrating in polar coordinates after this change of variables makes the left side nonpositive. As above, equality at all energies forces the potential to be quadratic. A sufficient differential inequality at all positions is \(\operatorname{tr}(A^{-1}D^2V)\le n\). Indeed \(f(x)=V(A^{-1/2}x)-\|x\|^2/2\) satisfies \(\Delta f\le0\). For a continuous \(w\ge0\) vanishing above \(B>0\), put \(\phi(x)=\int_{\|x\|^2}^B w(t)\,dt\). Integration by parts gives
\[
  2\int w(\|x\|^2)\langle x,\nabla f(x)\rangle\,dx
       =\int\phi\,\Delta f\,dx\le0 .
\]
By polar integration and continuity, the spherical mean of the radial derivative is nonpositive at every positive radius. Integrate from \(f(0)=0\).

\subsection{A single return to rest forces linearity}

\textbf{Theorem S2a.} Let \(F=-\nabla V\) be complete and real analytic on a finite-dimensional Euclidean space. Suppose \(V\) is invariant under negating each whole eigenspace of \(DF(0)\) separately and fixing its orthogonal complement. If for some \(h>0\) every launch from rest has zero velocity at \(h\), then
\[
     F(x)=DF(0)x,\qquad V(x)=V(0)-\tfrac12\langle DF(0)x,x\rangle .
\]
The final positions are unrestricted. No period or commensurability is postulated.

\textbf{Proof.} The derivative \(DF(0)\) is symmetric. Composing the reflections gives central evenness and hence \(F(0)=0\). Set \(A=-DF(0)\). The linear trajectory \(y\) starting at \((x,0)\) solves \(y''=-Ay\). Differentiating the zero terminal velocity in \(x\) at the origin gives \(y'(h)=0\). Thus the scalar components have no negative eigenvalues of \(A\), since a hyperbolic cosine has nonzero derivative at positive times. Write \(y(t)=\sum_j \cos(\nu_jt)x_j\), allowing \(\nu_j=0\), where \(x_j\) are the orthogonal components of \(x\) by distinct eigenvalues \(\nu_j^2\).

Suppose \(P_d\) is the first nonzero homogeneous term of \(V\) beyond its quadratic part. Such an expansion follows by integrating the analytic force along radii. Write \(q_s\) for the actual trajectory from rest at \(sx\). Both endpoint velocities vanish for both curves, giving
\[
 0=\left[\langle y,q_s'\rangle-\langle y',q_s\rangle\right]_0^h
   =-\int_0^h\langle y,\nabla V(q_s)-Aq_s\rangle\,dt .
\]
Divide by \(s^{d-1}\). Since \(q_s/s\to y\) uniformly on the compact time interval, Euler's identity gives \(d\int_0^h P_d(y(t))\,dt=0\).

Replace \(x_j\) by \(a_jx_j\) with independent parameters \(a_j\). The reflection hypothesis makes the polynomial \(P_d(\sum_j a_jx_j)\) even in each variable. Integration multiplies its coefficient of \(a^\alpha\) by
\[
                   \int_0^h\prod_j\cos(\nu_jt)^{\alpha_j}\,dt>0.
\]
The integrand is nonnegative and equals one at zero. Every coefficient must vanish. Taking all \(a_j=1\) contradicts the choice of \(P_d\). Analytic continuation gives the result globally. \hfill\(\square\)

\textbf{Where do the symmetries come from?} For a scalar linearization central evenness suffices. For two eigenspaces, suppose \(V\) is even and all launches from rest at \(u+v\) end at rest at \(u-v\), where \(u,v\) lie in the respective spaces. Conservation of energy gives \(V(u-v)=V(u+v)\), and evenness supplies the other reflection. S2a applies. If both signs are negative, central evenness alone does not supply the separate reflections. Unrestricted anisotropic rigidity remains open.

\section{Exact routes with variable durations}\label{sup-routes}

Let a route use any finite sequence of absolute durations from \(L\), with an unrestricted velocity choice after every leg. Its exact reachable set from \(x\) is

\[
    (x+W^\perp)\ \cup\ (x-2\Pi_{W_-}x+W^\perp).
\]

Every leg acts on \(W\) by identity or the common sign involution, proving containment. To see attainment, at each \(y\) the images of \(D_pQ_h(y,p)^*\) together span \(W^\perp\) as \(p,h\) vary. A normal to these images gives a constant endpoint along each velocity line in that direction for every lag. Lemma 3 and the proof of Theorem A place it in \(W\), and the converse follows by decoupling. At most \(\dim W^\perp\) such images suffice. Use the corresponding corrected out-and-back pairs of Theorem F with each pair taking its own duration twice. The composition fixes the \(W\)-coordinate and has derivative onto \(W^\perp\) in the corrections. It reaches a relative neighborhood of \(y\) in \(y+W^\perp\). Reachability by such pairs is symmetric by reversal, so its classes are open in each connected affine space and fill it. One additional reversing leg gives the other affine space if distinct.
\end{document}